\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{longtable,booktabs,array}
\usepackage[margin=2.4cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\ifdefined\annotated\newcommand{\steps}[1]{\hspace*{\fill}{\footnotesize[\,S: \texttt{#1}\,]}}\else\newcommand{\steps}[1]{\ignorespaces}\fi
\usepackage{graphicx}

\ifdefined\annotated\newcommand{\annot}[1]{#1}\else\newcommand{\annot}[1]{}\fi

\newcommand{\TI}{T_c^{\mathrm{I}}}

\space%

\title{\Large The ordering transition of the $q$-state cosine clock model on $\Z^2$ lies at temperatures of order $q^{-2}$: explicit two-sided bounds}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{Version 1, 29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We show that the $q$-state cosine clock model on $\Z^2$ leaves its ordered phase at a temperature of order $q^{-2}$, with explicit constants. Let $T_1(q)$ be the supremum
of the temperatures at which the state with boundary condition $0$ is magnetised. Then $T_1(q)\ge16.5/q^2$ for every $q\ge5$. For every $q\ge12$ and $T\ge65/q^2$ every one-site
marginal of every Gibbs state is uniform, so that no Gibbs state is magnetised, in any harmonic; hence $16.5\le q^2T_1(q)\le65$. With earlier results this gives, for every $q\ge12$, a
massless regime $65/q^2\le T\le0.485857$: there the correlations tend to zero in every Gibbs state, while in the states with boundary condition $0$ and with free boundary condition
the two-point function $\langle\cos(\theta_0-\theta_x)\rangle$ is at least $1/(8|x|_\infty)$ for every $x\ne0$. For even $q$ a stronger lower bound on the ordering temperature is in print. We do not locate $T_1(q)$, do not show that
the Gibbs state is unique, and give no power-law upper bound. The bound from above compares the model with integer-valued heights; it is computer-assisted. The work was produced with extensive use of AI
systems; Appendix~\ref{sec:howchecked} says how.
\end{abstract}
\space%
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The model and the question}
Let $q\ge2$ be an integer. In the $q$-state cosine clock model on the square lattice every site $x\in\Z^2$ carries a spin $n_x\in\Z_q$, which we picture as the direction
$\theta_x=2\pi n_x/q$ of the hand of a clock with $q$ hours. Neighbouring hands prefer to be parallel: a configuration on a finite graph has the weight
$\prod_{xy}\exp\bigl(K\cos(\theta_x-\theta_y)\bigr)$, the product running over the edges, where $K>0$ is the coupling and $T=1/K$ the temperature. We write
$\langle\cdot\rangle^0$ for the infinite-volume limit of the model in boxes with all spins outside the box fixed to $0$, and $\langle\cdot\rangle^{\mathrm{free}}$ for the limit without
boundary condition. A Gibbs state is a probability measure on $\Z_q^{\Z^2}$ that satisfies the DLR equations of the model.

For $q=2$ this is the Ising model. As $q\to\infty$ it approaches the plane rotator, or XY model, whose hands can point in every direction. The rotator is never magnetised in two dimensions; at low temperature its
correlations decay slowly, at high temperature exponentially, and between the two lies the transition of Berezinskii, Kosterlitz and Thouless~\cite{Ber71,KT73}. A clock with finitely many hours is different at very low
temperature. Turning one hand by a single hour costs the energy $1-\cos(2\pi/q)$ per bond, which is about $2\pi^2/q^2$. When $T$ is small compared with this cost the hands are locked, and the model is ordered; when $T$ is
large compared with it, one expects the clock not to notice its hours. The question of this paper is whether the ordered phase of the clock model does end at a temperature of order $q^{-2}$, and with which constants.

To state it precisely, let $m(K)=\langle\cos\theta_0\rangle^0$ be the magnetisation. It does not decrease when $K$ increases, by Ginibre's inequalities~\cite{Gin70} (see~\cite[Proposition~E.4]{Q17}). Let
\begin{equation}\label{int:T1}
 K_{\mathrm{mag}}(q)=\inf\{K>0:m(K)>0\},\qquad T_1(q)=\frac1{K_{\mathrm{mag}}(q)} .
\end{equation}
So $T_1(q)$ is the supremum of the temperatures at which the state with boundary condition $0$ is magnetised. We call it the ordering temperature.

\subsection{Before this paper}
\paragraph{What is expected.} For $q\ge5$ the model is expected to have three phases: an ordered one for $T<T_1$, a disordered one for $T>T_2$, and between them a massless phase without
magnetisation, whose correlations decay like a power of the distance. In the physics literature this goes back to Jos\'e, Kadanoff, Kirkpatrick and Nelson~\cite{JKKN77}, Elitzur, Pearson
and Shigemitsu~\cite{EPS79} and Cardy~\cite{Car80}. Much of this work is about the weight introduced by Villain~\cite{Vil75}, a periodised Gaussian, for which the clock model is self-dual.
For the Villain weight, and if there are exactly three phases, duality gives $T_1=4\pi^2/(q^2T_2)$~\cite[(2.18)]{EPS79}, and a comparison with the rotator gives $T_1\le4\pi^2/(q^2T_{\mathrm{XY}})$, where
$T_{\mathrm{XY}}$ is the transition temperature of the Villain rotator~\cite[(2.20)]{EPS79}. With the estimate $T_{\mathrm{XY}}=1.35$ used there, the right side is about $29.2/q^2$. In~\cite[p.~1235]{JKKN77} the transition of the Villain clock model is
expected, for large $q$, at $K\simeq1.7\,q^2/(2\pi)^2$, that is, at $q^2T_1\simeq23.2$. (The two sources use different estimates for the rotator.)
For the cosine weight there are simulations. The values of $1/T_1$ collected in~\cite[Table~X]{Bor12}, among them those of~\cite{TO02}, give $q^2T_1\approx28.5$ both at $q=12$ and at $q=17$, and a fit there gives
$q^2T_1\to25.89(115)$ as $q\to\infty$, which the authors compare with $8\pi\approx25.13$.

\paragraph{What is proved.} \emph{On the ordered side} explicit bounds of order $q^{-2}$ are in print. Patrascioiu, Richard and Seiler~\cite[(12)]{PRS90} showed, by comparison with the Ising model, that for even $q$ there is long-range
order for $T<\TI\sin^2(\pi/q)$, where $\TI=2/\ln(1+\sqrt2)$ is the critical temperature of the Ising model. For every $q$, Armend\'ariz, Ferrari and Soprano-Loto~\cite[Theorem~1.1 and~(42)]{AFS15} gave a condition for the existence of at least $q$ Gibbs
states; by our evaluation it holds for $q^2T$ up to a bound that tends to $14.16\ldots$ as $q\to\infty$.
Without a constant, order for couplings above a multiple of $q^2$ is stated by van Enter, K\"ulske and Opoku~\cite{vEKO11}, who refer to a Pirogov--Sinai argument.

\emph{On the other side} the basic result is that of Fr\"ohlich and Spencer~\cite[Theorem~E and Theorem~7.1]{FS81}: at every coupling above the critical one of the rotator the clock model is in a massless intermediate phase if $q$ is large
enough. Their theorem names neither the value of $q$ nor a rate. It states that the required $q$ tends to infinity with the coupling, and the estimates printed in its proof~\cite[(7.11)--(7.14)]{FS81} are, as we read them, of the form
$c_1q-c_2K$ with unspecified constants, so that they reach couplings $K$ of order $q$ and not $q^2$. For the Villain weight one can do better by combining printed results: the duality and the correlation inequalities of~\cite[(2.13)--(2.21)]{EPS79}, which
were conditional on the massless phase of the Villain rotator, together with the proof of that phase in~\cite[Theorem~C]{FS81}, give a massless range up to couplings of order $q^2$, with unspecified constants (see also~\cite[(3.6)]{Car80} and, for an upper bound on the correlations,~\cite[Section~6.5]{Rot}). This argument uses
the self-duality of the Villain weight and does not apply as it stands to the cosine weight.

\paragraph{Earlier preprints of the author.} At explicit $q$ and explicit couplings a massless phase was shown in~\cite{Q17} for $q\ge17$ and in~\cite{Q11} for $q\ge11$. The second paper contains the result of the first, on longer intervals: for
every $q\ge11$ and every $K\in[\kappa,K_{\mathrm{hi}}(q)]$, where $\kappa=2.0582154$, no Gibbs state is magnetised and the two-point functions with $0$ and with free boundary condition are at least $1/(8|x|_\infty)$ at every $x\ne0$. (For the rotator the lower bound holds at and above a critical coupling, by a theorem of van Engelenburg and Lis~\cite[Theorem~1]{vEL}, who do not evaluate this coupling; it is at most $\kappa$ by~\cite[Corollary~14.16(c)]{Convex}, see also~\cite[Proposition~5.1]{Q11}.) Here $K_{\mathrm{hi}}(q)$ increases from $2.1808$ at $q=11$ to $12.5917$ at $q=30$, but
$K_{\mathrm{hi}}(q)=4.2$ for all $q\ge31$. So in terms of $T_1$ these papers show $T_1(q)\le1/4.2$ for large $q$, while $T_1(q)$ is expected to be of order $q^{-2}$. To widen the interval towards couplings of order $q^2$ is named as an open problem in~\cite[Section~8]{Q17}.

In short: before this paper the ordered phase was known to extend to temperatures of order $q^{-2}$; that it does not extend further was expected, but in the works that we read we found no proof of it for the cosine weight.

\subsection{The result}

\begin{theorem}[Main result]\label{thm:main}
Let $\kappa=2.0582154$. For the $q$-state cosine clock model on $\Z^2$ the following holds.
\begin{itemize}
\item[\textup{(a)}] \textup{(Order.)} For every $q\ge5$ and every $T\le16.5/q^2$ the state $\langle\cdot\rangle^0$ is magnetised: $m(1/T)>0$.
\item[\textup{(b)}] \textup{(Slow decay; from~\cite[Theorem~1.1(ii)]{Q11}.)} For every $q\ge2$, every $T\le1/\kappa$ and every $x\ne0$,
\begin{equation}\label{int:lower}
\langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac1{8|x|_\infty}.
\end{equation}
\item[\textup{(c)}] \textup{(No magnetisation.)} For every $q\ge12$, every $T\ge65/q^2$, every Gibbs state $\mu$, every site $x$ and every integer $l\notin q\Z$,
\[
 \mu\bigl(e^{il\theta_x}\bigr)=0 .
\]
For $12\le q\le62$ this holds for $T\ge1/K_{\mathrm{row}}(q)$, where $K_{\mathrm{row}}(q)\ge q^2/59.4993$ is the number in the column $NK_1$ of Table~\ref{row:tab-rows}.
\item[\textup{(d)}] \textup{(Consequences.)} Put $K_{\mathrm{row}}(q)=q^2/65$ for $q\ge63$, and let $K_{\mathrm{top}}(q)$ be the larger of $K_{\mathrm{row}}(q)$ and the number $K_{\mathrm{hi}}(q)$ of~\cite[Theorem~1.1]{Q11}, with
$K_{\mathrm{top}}(11)=K_{\mathrm{hi}}(11)$. Then for every $q\ge11$
\begin{equation}\label{int:window}
 16.5\ \le\ q^2\,T_1(q)\ \le\ 65 ,
\end{equation}
with $58.46$ in place of $65$ if $q\le62$. Moreover $\kappa<K_{\mathrm{top}}(q)$, and for every $K\in[\kappa,K_{\mathrm{top}}(q)]$ no Gibbs state is magnetised in any harmonic $l\notin q\Z$, the correlations $\mu(e^{il(\theta_x-\theta_y)})$
tend to $0$ as $|x-y|_\infty\to\infty$, uniformly over the Gibbs states $\mu$ at $K$, and the lower bound~\eqref{int:lower} holds; so the model is in an intermediate massless phase in the sense of~\cite{Q11}.
\end{itemize}
\end{theorem}

For even $q$ the bound of Patrascioiu, Richard and Seiler~\cite[(12)]{PRS90} quoted above is stronger than~(a): in terms of $q^2T$ it reaches $20.42$ at $q=6$ and tends to $\pi^2\,\TI=22.39\ldots$. For $q=6$, $8$, $10$ and $12$ the companion paper~\cite{Thresholds} raises it slightly: the model is magnetised for $T\le0.5756930$, $T\le0.3378377$, $T\le0.2204025$ and $T\le0.1546461$, respectively. Part~(a) is a gain for odd $q$, where it goes beyond the condition
of~\cite{AFS15}, and it is a statement with one constant for all $q\ge5$. For large $q$ the constant can be raised: $\liminf_{q\to\infty}q^2T_1(q)\ge t_*=19.4466\ldots$, where $t_*$ is the solution of an explicit equation (Corollary~\ref{ord:cor:limit}). This, too, is a gain for odd $q$ only; the condition of~\cite{AFS15} gives $14.16\ldots$ in the same limit. Part~(b) is not a result of this paper; we repeat it because the picture needs it. Part~(c) is the main point. Part~(a) is Theorem~\ref{thm:order}, part~(c) is Theorem~\ref{thm:nomag}, and part~(d) follows from these and Theorem~\ref{br:thm:window}.

The theorem says that the ordering temperature is of order $q^{-2}$ in both directions, at every $q\ge11$ and with explicit constants. The bracket~\eqref{int:window}, which holds with the same two constants at each single $q\ge11$, is to be distinguished from the asymptotic one, $t_*\le\liminf_{q\to\infty}q^2T_1(q)\le\limsup_{q\to\infty}q^2T_1(q)\le65$, whose lower end is a statement about large $q$ only. The simulated value $q^2T_1\approx28.5$ quoted above lies between $16.5$ and $65$, and one can see how
much is lost on either side. The length of the massless interval of couplings is at least $q^2/65-\kappa$, so it grows like $q^2$, as expected.
The absence of magnetisation can also be read as a statement about boundary conditions. For every $q\ge11$ and $0<K\le K_{\mathrm{top}}(q)$ the law of one spin, given all spins outside the box of radius $r$ around it, is uniform up to an error in total
variation that tends to $0$ as $r\to\infty$, uniformly over these couplings and over all configurations outside the box (Corollary~\ref{br:cor:exterior}).
\begin{figure}[ht]
\centering
\includegraphics[width=0.95\textwidth]{fig_window.pdf}
\caption{The bounds on $q^2T_1(q)$ for $5\le q\le62$; the vertical axis is broken. Lower line: the model is magnetised for $T\le16.5/q^2$
(Theorem~\ref{thm:order}). Points: $q^2/K_{\mathrm{top}}(q)$ for $11\le q\le62$, from Table~\ref{br:tab:ktop}; no magnetisation at temperatures from
$1/K_{\mathrm{top}}(q)$ on (Theorem~\ref{br:thm:window}). Open points are the values $K_{\mathrm{hi}}(q)$ of the preprint~\cite{Q11}, filled points come from
the rows of this paper. Upper line: the uniform bound $65$ for $q\ge12$ (Theorem~\ref{thm:nomag}); for $q\ge63$, not shown, it is the value of $q^2/K_{\mathrm{row}}(q)$.
Dotted: the smallest value of $q^2/(NK_1)$ that Proposition~\ref{prop:ceiling} allows, $2q^2(1-\cos(2\pi/q))/\log2$; dashed: its limit
$4\pi^2/\log2=56.955\ldots$. Both limit the method of rows, not the model. Not claimed: that any bound is sharp, where $T_1(q)$ lies between them, or any upper bound for $q\le10$.}
\label{fig:window}
\end{figure}
\space%

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rllllll@{}}
\toprule
 & \multicolumn{2}{c}{lower bounds for $T_1(q)$} & upper bound & \multicolumn{2}{c}{no magnetisation up to} & posted \\
$q$ & $16.5/q^2$ & $\TI\sin^2(\pi/q)$, even $q$ & $1/K_{\mathrm{top}}(q)$ & $K_{\mathrm{row}}(q)$ & $K_{\mathrm{top}}(q)$ & $K_{\mathrm{hi}}(q)$\\
\midrule
$11$ & $0.136363$ & -- & $0.458548$ & -- & $2.1808$ & $2.1808$\\
$12$ & $0.114583$ & $0.152006$ & $0.386833$ & $2.4202$ & $2.5851$ & $2.5851$\\
$17$ & $0.057093$ & -- & $0.195084$ & $4.9160$ & $5.1260$ & $5.1260$\\
$20$ & $0.041250$ & $0.055530$ & $0.146129$ & $6.8433$ & $6.8433$ & $6.7899$\\
$31$ & $0.017169$ & -- & $0.059909$ & $16.6920$ & $16.6920$ & $4.2$\\
$62$ & $0.004292$ & $0.005821$ & $0.014951$ & $66.8892$ & $66.8892$ & $4.2$\\
$63$ & $0.004157$ & -- & $0.016377$ & $61.0615$ & $61.0615$ & $4.2$\\
$100$ & $0.001650$ & $0.002238$ & $0.006500$ & $153.8461$ & $153.8461$ & $4.2$\\
$1000$ & $0.00001650$ & $0.00002239$ & $0.00006500$ & $15384.6153$ & $15384.6153$ & $4.2$\\
\bottomrule
\end{tabular}
\caption{The bounds for some values of $q$. Lower bounds for $T_1$ and all couplings are exact or rounded down, upper bounds for $T_1$ are rounded up. The third column is the printed bound of~\cite{PRS90}, in the form for the magnetisation given
in~\cite{Thresholds}, where it is raised to $0.1546461$ for $q=12$; the last column is the posted value of~\cite{Q11}. For comparison, simulations put $1/T_1$ at $5.0556(128)$ for $q=12$ and at $10.13(12)$ for $q=17$~\cite[Table~X]{Bor12}. The step down from $q=62$ to $q=63$ is due to
the method: up to $62$ the comparison is tuned for each $q$, from $63$ on one formula serves all $q$.}
\label{tab:intro}
\end{table}

\paragraph{What is added to the earlier preprints.} The lower bound~\eqref{int:lower}, the interval $[\kappa,K_{\mathrm{hi}}(q)]$ and the inequality $T_1(q)<1/\kappa$ for $q\ge11$ are in~\cite{Q11}. For $11\le q\le19$ we have $K_{\mathrm{top}}(q)=K_{\mathrm{hi}}(q)$, and
nothing is added on this side. For $20\le q\le30$ the interval becomes longer, by $0.0534$ at $q=20$ and by $3.0135$ at $q=30$. For $q\ge31$ its upper end moves from $4.2$ to a coupling of order $q^2$. This answers in part the question of~\cite[Section~8]{Q17}: in part, because the upper end is not shown to be the
transition point.

\paragraph{The regimes together.} The companion paper~\cite{Thresholds} shows that for every $q\ge5$ the free two-point function decays exponentially at every $T\ge1.334687$ (for even $q$ also at lower temperatures, for example at $T\ge1.0822148$ for $q=12$). It also shows that at these temperatures every Gibbs state is invariant under the common rotations of all spins by multiples of $2\pi/q$, which contains the conclusion of part~(c) there. Let $T_2(q)$ be the infimum of the temperatures at which the free two-point function decays exponentially. (In~\cite{Thresholds} the symbols $T_1$ and $T_2$ are not defined in this way; they name the two expected transitions, and they agree with ours if the expected picture is correct.) For every $q\ge11$, then,
\[
 \frac{16.5}{q^2}\ \le\ T_1(q)\ \le\ \frac{65}{q^2}\ ,\qquad\quad 0.485857\ <\ \frac1\kappa\ \le\ T_2(q)\ \le\ 1.334687 ,
\]
and $T_1(q)<T_2(q)$; here $0.485857$ is $1/\kappa=0.4858577\ldots$ rounded down. As $q$ grows, the first transition moves to zero temperature like $q^{-2}$, while the second stays in a fixed interval; simulations put $T_2$ near $0.9$ for $q\ge6$~\cite[Table~X]{Bor12}. The behaviour between $16.5/q^2$ and $1/K_{\mathrm{top}}(q)$, and between $1/\kappa$ and $1.334687$, is not decided here.

\paragraph{What is not claimed.} The constants $16.5$ and $65$ are not claimed to be sharp, and $T_1$ is not located. Nothing is said about how the magnetisation vanishes. We give no upper bound of power-law type on correlations, and we
do not speak of a phase of Berezinskii--Kosterlitz--Thouless type. For $5\le q\le10$ we have part~(a) and part~(b), but no statement on the absence of magnetisation at couplings where~(b) holds.
For $q=5$ the preprint~\cite[Theorem~7.9]{Five} shows more on the side of~(b): there is no exponential decay at any $T<0.929093$. The absence of magnetisation is open there too.

\subsection{Three ideas}

\paragraph{Order from percolation, checked by hand.} We attach to each bond a random level, as Edwards and Sokal~\cite{ES88} do, in the form given to this construction for clock models in~\cite{AFS15}. In~\cite{AFS15} the bonds of the highest level are compared with independent percolation; we compare them with a random-cluster model whose cluster weight is a real number fitted to the clock weight, and whose critical point is known by the theorem of Beffara and Duminil-Copin~\cite{BDC12}. The result is
one inequality between two explicit functions of $q$ and $K$ (Lemma~\ref{lem:criterion}). At $K=q^2/16.5$ it is verified for all $q\ge5$ at once with a few pages of rational arithmetic, without a computer.

\paragraph{Many parallel copies of each edge.} As in~\cite{Q17,Q11}, the clock model is compared with a random integer-valued \emph{height function}, and it is not magnetised if the heights fluctuate without bound. By~\cite[Theorem~1.1]{Convex} the heights on the triangular lattice are
unbounded, in the sense that the mean of $|h(x)|$ has no bound uniform in the finite volume, if their potential is convex and has no second difference above $\log2$ (the hypotheses are listed in full in Section~\ref{br:sub-proof}). In~\cite{Q11} each clock weight is compared with a reference weight chosen for that $q$. Here we first write the bond of coupling $K$ as $N$ parallel bonds of coupling $K/N$, with $N$ about $q/8$, and compare each of them with the same simple reference
$e^{b\cos\varphi}$, whose Fourier coefficients are the Bessel functions $I_k(b)$. The $N$ copies of an edge add up to the height potential $-N\log I_k(b)$, up to a constant. With $b$ close to $N/\log2$ all its second differences are at most $\log2$, by a theorem of Hartman and Watson~\cite{HartmanWatson1974} on Bessel functions (Lemma~\ref{lem:secdiff}).
That $N$ grows in proportion to $q$ is forced: with this reference, couplings of order $q^2$ cannot be reached with a number of copies of any other order (Proposition~\ref{prop:growth}).

\paragraph{One positivity statement for all large $q$.} The comparison is permitted if about $q/2$ explicit trigonometric sums are non-negative. Most of these sums are far smaller than their largest terms, so it does not help to bound the terms one by one, and there are infinitely many $q$. For $q\ge6000$ a contour integral with a single peak
represents all of them, and four inequalities between elementary functions on compact sets suffice (see Section~\ref{sec:overview}). For
$63\le q\le5999$ the sums are evaluated one $q$ at a time, and for $12\le q\le62$ a table of tuned parameters gives a slightly better constant (Theorem~\ref{thm:row}).

\subsection{What is computer-assisted}\label{int:computer}
Part~(a) needs no computer; its proof is by hand, from the printed results that it cites. (The digits of the number $t_*$ of Corollary~\ref{ord:cor:limit} and the larger constants in Remark~\ref{ord:rem:constant} are evaluated in ball arithmetic; the theorem does not use them.) Part~(c) uses a computer at three places: the four inequalities for $q\ge6000$ (Proposition~\ref{row:four}), the $5937$ values $63\le q\le5999$, and the $51$ rows of the table (Proposition~\ref{row:finite}). All
of these are certified in ball arithmetic, that is, with rigorous error bounds, by means of Arb~\cite{Arb}, a part of the library FLINT~\cite{Flint}, through its Python interface~\cite{PythonFlint}. The data are exact: the parameters are given by the formula~\eqref{row:choice} or are the decimals printed in Tables~\ref{row:tab-rows} and~\ref{row:tab-harm}, and
Appendix~\ref{row:app} states each inequality, the domain on which it is checked and the working precision. So the computation can be repeated from the paper alone; the programs are provided as supplementary material (doi:\,10.5281/zenodo.25775494). %
Through the results quoted from~\cite{Q11}, part~(b), and with it the lower bound in part~(d), also rests on the certificates of that paper; for $11\le q\le19$ so does the upper end $K_{\mathrm{top}}(q)$.

\subsection{Organisation of the paper}
Section~\ref{sec:overview} explains the proof in plain words; a reader who wants the idea only can stop there. Section~\ref{ord:sec} treats the ordered side, Section~\ref{row:sec} constructs the comparison data, and Section~\ref{br:sec} passes from them to the absence of magnetisation and assembles the theorem. Section~\ref{sec:literature} lists the nearest printed results.
Appendix~\ref{sec:howchecked} says how the computations can be verified and how the work was produced, including the use of AI systems; the other appendices contain the longer proofs and the tables.
\space%
\section{Overview of the proof}\label{sec:overview}

This section describes the whole argument without proving anything. Figure~\ref{fig:proof} shows what is used for what. The two sides of the bound $16.5\le q^2T_1(q)\le65$ have independent proofs.

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.92\textwidth]{fig_proof.pdf}
\caption{What is used for what in the proof of Theorem~\ref{thm:main}. Each box is a statement or a source, and an arrow means ``is used in''.
Left of the dotted line, above the dashed box: order up to $T=16.5/q^2$, without a computer. Right of it: the absence of a magnetisation; a thick blue frame marks a statement
that is itself a certified computation, so that whatever follows it rests on a computer too. Grey boxes are quoted from other works; shaded boxes are main statements.
The dashed box, Proposition~\ref{prop:ceiling}, is not used in the proof: it limits what rows can reach, not what the model does.
The diagram shows the main dependencies only; printed lemmas quoted inside a proof are not listed.}\label{fig:proof}
\end{figure}
\space%

\paragraph{The ordered side.} Give each bond a random level such that a bond of the highest level forces its two spins to agree. A spin connected to the boundary by such bonds has the boundary value $0$, and a spin that is not connected contributes a non-negative amount to the magnetisation, because values
closer to $0$ are at least as likely (Lemma~\ref{ord:lem:inj}, after~\cite{AFS15}). So the magnetisation is at least a connection probability. The highest-level bonds dominate a random-cluster model on $\Z^2$ with a real cluster weight $Q$, and this model percolates above $\sqrt Q/(1+\sqrt Q)$, by~\cite{BDC12}. What comes out is the criterion
$\gamma(q,K)>W_1(q,K)$ of Lemma~\ref{lem:criterion}. Here $W_1$ is the weight of a bond whose hands differ by one hour, relative to an aligned one, and $\gamma$ is the function~\eqref{ord:eq:gamma} of~\cite{AFS15}. At $K=q^2/16.5$ both sides tend to positive limits as $q\to\infty$, which is why a bound of order $q^{-2}$ results. The constant $16.5$ is a convenient number just below
the threshold $16.5728\ldots$ of the criterion at $q=5$, the tightest case; for large $q$ any constant below $t_*=19.4466\ldots$ will do (Corollary~\ref{ord:cor:limit}).

\paragraph{The other side: why heights.} To show that a model is \emph{not} magnetised one needs an upper bound on its order, and a comparison with the rotator goes the wrong way, since the clock model is more ordered than the rotator. The way out, which goes back to~\cite{EPS79} for the Villain weight and was carried out for the cosine weight in~\cite{Q17,Q11}, is a comparison with a random
integer-valued height function: the magnetisation is at most a constant, depending on $q$, divided by the mean of $|h(0)|$, where $h$ is a height function that vanishes outside a finite set $D$. The magnetisation in infinite volume does not depend on $D$. So it is zero if the mean can be made arbitrarily large, that is, if the heights are \emph{delocalised}. By~\cite[Theorem~1.1]{Convex} this is so on the triangular
lattice when the potential of the heights is even and convex and none of its second differences exceeds $\log2$ (the full hypotheses are in Section~\ref{br:sub-proof}). The triangular lattice is $\Z^2$ with one diagonal added in each square, and the additional bonds can only raise the magnetisation.

\paragraph{The two conditions and where $q^2$ comes from.} The comparison needs a reference function on the circle, here $e^{b\cos\varphi}$, and two conditions. The \emph{convolution condition} says that the clock weight is a mixture of shifted copies of the periodised reference weight; the \emph{second-difference condition} says that the potential of the heights is nowhere sharply curved. The first asks for a
narrow reference weight, that is, for small $b$, the second for large $b$. We replace each edge by $N$ parallel edges with the coupling $K/N$, whose weight is wider. The price is that the second-difference condition is now asked of $N$ copies of the potential, so that $b$ has to be at least about $N/\log2$. In a rough picture that treats
all weights as Gaussian, the two conditions together allow couplings up to $q^2\log2/(4\pi^2)=q^2/56.95\ldots$; a bound with this growth is shown for one copy in~\cite[Proposition~6.4]{Q11} and for $N$ copies in Proposition~\ref{prop:ceiling}. The choice $q^2/65$ stays below this value and leaves room for the errors of a proof that covers all $q\ge63$.
The number of copies is $N=\lceil q/8\rceil$, and with this reference no other order of growth reaches couplings of order $q^2$: with too few copies the first condition fails at opposite hours, with too many it fails at the highest frequency (Proposition~\ref{prop:growth}).

\paragraph{Checking the two conditions.} The second-difference condition reduces to one inequality for $I_1(b)/I_0(b)$, because the potential is a concave function of $k^2$, by a theorem of~\cite{HartmanWatson1974}; for $q\ge63$ this inequality is shown by hand (Lemma~\ref{lem:secdiff}). The convolution condition is the hard part. It asks for the positivity of a function $\mathcal G$ on
$[0,\pi]$, given by an oscillating sum. An exact contour identity (Proposition~\ref{row:identity}) turns this sum into an integral with one peak and small remainders. The Gaussian integral over the peak is positive and does not depend on $K$, and every error bound decreases in $K$. It is therefore enough to bound the errors at one value of $K$, a lower bound for all those that occur for $q\ge6000$, and this
is the content of four inequalities certified in ball arithmetic (Proposition~\ref{row:four}). The values $q\le5999$ are finite computations (Proposition~\ref{row:finite}).

\paragraph{Back to the clock model.} Proposition~\ref{prop:bridge} says that the two conditions, with $N$ copies at the coupling $K_1$, exclude a magnetisation at every coupling up to $NK_1$, for all harmonics and all Gibbs states. Its proof follows the chain of comparisons of~\cite{Q11} on a graph with parallel edges. One step is added, an approximation of $e^{b\cos\varphi}$ in a finite volume; Section~\ref{br:sec} says why it is needed. With Theorem~\ref{thm:row} this gives part~(c) of Theorem~\ref{thm:main}, and the lower bound on correlations quoted from~\cite{Q11} completes the interval in part~(d).
\space%
\section{The ordered side: magnetisation at temperatures up to \texorpdfstring{$16.5/q^2$}{16.5/q\textasciicircum 2}}\label{ord:sec}

This section shows that the clock model is magnetised at every temperature $T \le 16.5/q^2$, for every $q \ge 5$. The idea, a comparison of
the spins with a random-cluster model whose cluster weight $Q$ is a real number, is sketched in Section~\ref{sec:overview} and explained after Lemma~\ref{lem:criterion}. The difficulty is the comparison. A clock spin has more ways than an Ising or Potts spin to be nearly aligned
with its neighbour, and one has to show that the resulting partial freedom does not favour a misaligned value.

We recall the notation. The spins are $n_x \in \Z_q$ with angles $\theta_x = 2\pi n_x/q$, the weight of a bond $xy$ is $\exp(K\cos(\theta_x - \theta_y))$, and
$T = 1/K$. For $\Lambda_n = \{-n, \dots, n\}^2$ let $\langle\,\cdot\,\rangle^0_{\Lambda_n}$ be the measure on $\Lambda_n$ with every spin outside $\Lambda_n$ fixed to $0$. The
magnetisation is $m(K) = \lim_n \langle\cos\theta_0\rangle^0_{\Lambda_n}$, where the sequence is non-increasing and convergent by Ginibre's inequality
\cite[Proposition~E.4(d)]{Q17}, and $K_{\mathrm{mag}}(q) = \inf\{K > 0 : m(K) > 0\}$.

\begin{theorem}[order up to $T = 16.5/q^2$]\label{thm:order}
Let $q \ge 5$. Then $m(K) > 0$ for every $K \ge q^2/16.5$. Hence $K_{\mathrm{mag}}(q) \le q^2/16.5$, and the model is magnetised for every
$T \le 16.5/q^2$.
\end{theorem}
\steps{}

\paragraph{Comparison with bounds in print.}
For even $q$ a stronger bound is in print. Patrascioiu, Richard and Seiler \cite[eq.~(12)]{PRS90} show, by comparison with the Ising
model, that for even $q$ the clock model has long-range order for
\begin{equation}\label{ord:eq:prs}
  K > \frac{K_c^{\mathrm I}}{\sin^2(\pi/q)}, \qquad K_c^{\mathrm I} = \frac{\ln(1 + \sqrt2)}{2} = \frac{1}{\TI} .
\end{equation}
The companion paper \cite{Thresholds} gives this bound in the form $m(K) > 0$ and, for $q=6$, $8$, $10$ and $12$, raises the temperature by less than two per cent. In terms of $q^2 T$ the bound \eqref{ord:eq:prs} reads
$q^2 T < \TI\, q^2\sin^2(\pi/q)$. The right side is larger than $20.42$ at $q = 6$, and it increases with $q$ to the limit
$\pi^2\,\TI = 22.3959\ldots$, because $q\sin(\pi/q)$ increases (Lemma~\ref{ord:lem:sine}). So Theorem~\ref{thm:order} adds nothing for even $q$. It is a
gain for odd $q$, where the Ising comparison is not available in this form, and it is a statement with one constant for every $q \ge 5$.
For odd $q$ one can still apply \eqref{ord:eq:prs} to the model with $2q$ states, which is less ordered than the one with $q$ states by
a lemma of Pfister \cite[Lemma~5.1]{Pfi82}; but this gives order only for $q^2 T$ below $\pi^2\,\TI/4 < 5.6$.

For every $q \ge 2$, Armend\'ariz, Ferrari and Soprano-Loto \cite[Theorem~1.1 and~(42)]{AFS15} show that there are at least $q$ Gibbs
states once a certain explicit function $\gamma(q, K)$ of the coupling exceeds $1/2$, which is the critical probability of bond percolation (the case $Q=1$ of \cite[Theorem~1]{BDC12}) on
$\Z^2$ (we take their model without dilution). The function is defined in \eqref{ord:eq:gamma} below; it increases with $K$ \cite[after~(42)]{AFS15}. By our
evaluation their condition holds for $q^2 T$ up to $12.04$ at $q = 5$ and $13.09$ at $q = 7$, and the bound on $q^2 T$ tends to $14.1610\ldots$
as $q \to \infty$.
At $K = q^2/16.5$ their condition fails for every $q \ge 5$. Indeed, there $e^{-2K\sin^2(\pi/q)} > e^{-4\pi^2/33} > e^{-1.2} > 1/4$, because
$q\sin(\pi/q) < \pi$ and $\pi^2 < 9.9$; and with $W_1 > 1/4$ the definition \eqref{ord:eq:gamma} gives
$\gamma \le (1 - W_1)/(1 + 2W_1) < 1/2$. So for odd $q$ Theorem~\ref{thm:order} reaches higher temperatures than their condition.
Our proof keeps their representation, their function $\gamma$ and their injection lemma, and replaces the comparison with independent percolation by one with a random-cluster model. The companion paper~\cite{Thresholds} applies the same scheme to the dual weights, to show decay at high temperature. Lemmas~\ref{ord:lem:es} to~\ref{ord:lem:dom} have counterparts there with similar proofs; we give them in full, so that this paper can be read alone.
To compare a graphical representation of a spin model with a random-cluster model whose two real parameters are fitted to the weights is a known device: Alexander and Chayes \cite[Proposition~1]{AC97} use it, for another representation and as a bound from above, to show uniqueness of the Gibbs state. Here the bound is from below.
\steps{}

\subsection{The order criterion}

Dividing the weight of a bond by $e^K$ does not change the model. We therefore use the normalised weights
\[
  w_K(d) := \exp\Bigl(-K\Bigl(1 - \cos\frac{2\pi d}{q}\Bigr)\Bigr) = \exp\Bigl(-2K\sin^2\frac{\pi d}{q}\Bigr), \qquad d \in \Z_q ,
\]
so that $w_K(0) = 1$, and put
\begin{equation}\label{ord:eq:gamma}
  W_1 = W_1(q, K) := w_K(1), \qquad \Sigma = \Sigma(q, K) := \sum_{d \in \Z_q} w_K(d), \qquad
  \gamma = \gamma(q, K) := \frac{1 - W_1}{\Sigma} .
\end{equation}
Here $W_1$ is the largest weight of a bond whose two spins differ, and $\Sigma$ measures how much total weight a bond offers to a spin
when the spin at its other end is given. The function $\gamma$ is that of \cite[(42)]{AFS15}.
The companion paper~\cite{Thresholds} uses the letters $\gamma$, $p$, $Q$ for the corresponding quantities of the dual weights and $\kappa$ for comparison couplings; these are not the quantities of this section, nor the number $\kappa=2.0582154$.

\begin{lemma}[the order criterion]\label{lem:criterion}
Let $q \ge 2$ and $K_0 > 0$ be such that
\begin{equation}\label{ord:eq:crit}
  \gamma(q, K_0) > W_1(q, K_0) .
\end{equation}
Then $m(K) > 0$ for every $K \ge K_0$. More precisely, with $W_1$, $\gamma$ taken at $K_0$, let
\begin{equation}\label{ord:eq:pQ}
  p := 1 - W_1, \qquad Q := \frac{p\,(1 - \gamma)}{\gamma\,(1 - p)} .
\end{equation}
Then $Q \ge 1$ and $p > \sqrt Q/(1 + \sqrt Q)$, and for every $K \ge K_0$ the magnetisation $m(K)$ is at least the probability
$\vartheta(p, Q) > 0$ that the origin lies in an infinite open cluster of the wired random-cluster measure on $\Z^2$ with bond parameter $p$ and cluster
weight $Q$.
\end{lemma}
\steps{}

The mechanism is the following. Following Edwards and Sokal, one attaches to each bond a random level, in such a way that a bond of the
highest level, $1$, forces its two spins to be equal. We call such a bond open. A cluster of open bonds that touches the boundary carries the boundary
value $0$. The question is how likely open bonds are, given all other bonds. If the two ends of a bond are already connected by
open bonds, the answer is exactly $p = 1 - W_1$. If not, the answer depends on the other bonds in a complicated way, but it is never less than
$\gamma$. This is where the injection lemma of \cite{AFS15} enters: among all relative positions of two spins, given the levels, the aligned one is the
most likely. Now a random-cluster model has the same structure: the conditional probability of an open bond is $p$ if its ends are already connected
and $p/(p + Q(1 - p))$ if they are not. The weight $Q$ in \eqref{ord:eq:pQ} is chosen so that the second number equals $\gamma$. The clock model then has at least as many
open connections as the random-cluster model, and the latter percolates when $p$ exceeds its critical value $\sqrt Q/(1 + \sqrt Q)$, by the theorem of Beffara
and Duminil-Copin \cite[Theorem~1]{BDC12}. A line of algebra shows that this last condition is \eqref{ord:eq:crit}.

Multiplied by $\Sigma$, the criterion \eqref{ord:eq:crit} says $1 - W_1 > W_1\Sigma$, that is,
\begin{equation}\label{ord:eq:critW}
  W_1\,(1 + \Sigma) < 1 .
\end{equation}
The left side decreases when $K$ increases, because every weight $w_K(d)$ with $d \ne 0$ does. So if the criterion fails at a coupling, it fails at every smaller one. The cluster weight has the simple form
$Q = 1 + (\Sigma - 1)/W_1$, see \eqref{ord:eq:Qid} below. It lies between $1$ and $q$, and it would be equal to $q$ if all pairs of different spins had the same weight, as in the Potts model.

If $\gamma > 1/2$, then $W_1 = 1 - \gamma\Sigma \le 1 - \gamma < 1/2 < \gamma$, so the criterion \eqref{ord:eq:crit} is weaker than the condition of
\cite{AFS15}.
For $q = 2$ one finds $Q = 2$, and \eqref{ord:eq:crit} says $K > \frac12\ln(1 + \sqrt2)$, which is the exact ordered range of the Ising model. For $q = 5$ and
$K = 25/16.5$ the numbers are, to the digits shown,
\[
  W_1 = 0.3510, \quad \Sigma = 1.8310, \quad \gamma = 0.3544, \quad p = 0.6490, \quad Q = 3.3676, \quad \frac{\sqrt Q}{1 + \sqrt Q} = 0.6473 ,
\]
so the criterion holds, with little room.

The criterion is sufficient, not necessary, and it needs to be checked at one coupling only: Ginibre's inequality \cite[Proposition~E.4(b)]{Q17} carries the conclusion to all larger
couplings. The lemma also gives at least $q$ Gibbs states for every $K \ge K_0$.
As in \cite[Section~3]{AFS15}, rotate the $0$-state by $2\pi b/q$, $b \in \Z_q$. In the $0$-state, which exists as an infinite-volume Gibbs state by \cite[Proposition~E.4(d)]{Q17}, $\langle\sin\theta_0\rangle^0=0$ by the symmetry $\theta\mapsto-\theta$, so the expectation of $e^{i\theta_0}$ is $m(K)$. After the rotation it becomes $e^{2\pi i b/q}\, m(K)$, and these $q$ numbers are different.

The proof has the following stages. The two longer proofs are in Appendix~\ref{ord:app}.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.59\textwidth}@{}}
\toprule
stage & purpose \\
\midrule
bond levels (Lemma~\ref{ord:lem:es}) & couples the spins with levels on the bonds; given the levels, the spins are uniform on the compatible configurations \\
the injection lemma (Lemma~\ref{ord:lem:inj}) & given the levels, a value closer to the boundary value is at least as likely \\
one bond given the others (Lemma~\ref{ord:lem:edge}) & a bond is open with conditional probability exactly $p$, or at least $\gamma$ \\
the comparison (Lemma~\ref{ord:lem:dom}) & the open bonds stochastically dominate those of the random-cluster model with parameters $(p, Q)$ \\
from connection to magnetisation (Lemma~\ref{ord:lem:mag}) & the magnetisation is at least the probability of an open connection to the boundary \\
percolation in the wired model (Lemma~\ref{ord:lem:perc}) & bounds this probability from below, uniformly in the box \\
\bottomrule
\end{longtable}
\addtocounter{table}{-1}

\subsection{Bond levels}

We state the lemmas for a general finite graph, because the proof of the one-bond estimate needs a graph with some bonds added. A \emph{pinned graph} is a triple $G = (V, E, U)$ in which
$(V, E)$ is a finite graph without loops, multiple edges being allowed, and $U \subset V$ is a non-empty set of vertices, at which the spins are fixed to $0$. For $d \in \Z_q$ let $|d|_q$ be the
circular distance from $0$, that is, $\min(d, q - d)$ for the representative $0 \le d < q$. A \emph{monotone weight} is a function $W : \Z_q \to (0, 1]$ with
$W(0) = 1$, $W(-d) = W(d)$, non-increasing in $|d|_q$, and with $W_1 := W(1) < 1$. The weight $w_K$ is of this kind for every $K > 0$ and $q \ge 2$,
because $\sin^2(\pi d/q)$ increases for $0 \le d \le q/2$.

Let $t_0 < t_1 < \dots < t_k = 1$ be the distinct values of $W$, and put $r_0 := t_0$ and $r_i := t_i - t_{i-1}$ for $1 \le i \le k$. Then $r_i > 0$, $\sum_i r_i = 1$,
$t_{k-1} = W_1$ and $r_k = 1 - W_1$. A \emph{level configuration} assigns to every bond $e$ a level $\omega_e \in \{t_0, \dots, t_k\}$. It is \emph{compatible} with a spin
configuration $\sigma \in \Z_q^V$, written $\omega \sim \sigma$, if $\omega_e \le W(\sigma_u - \sigma_v)$ for every bond $e = uv$. Let
\[
  L(\omega) := \{\sigma \in \Z_q^V : \sigma \sim \omega,\ \sigma = 0 \text{ on } U\} ,
\]
and define a joint law of levels and spins by
\begin{equation}\label{ord:eq:joint}
  \PP(\omega, \sigma) := \frac1Z\, \mathbf 1[\sigma \in L(\omega)] \prod_{e \in E} r(\omega_e), \qquad r(t_i) := r_i .
\end{equation}

\begin{lemma}[bond levels]\label{ord:lem:es}
Under $\PP$ the spins have the law $\mu(\sigma) = Z^{-1}\,\mathbf 1[\sigma = 0 \text{ on } U]\prod_{uv \in E} W(\sigma_u - \sigma_v)$. The law $\phi$ of the levels is
$\phi(\omega) = Z^{-1}\,|L(\omega)|\prod_e r(\omega_e)$, and it is positive for every $\omega$. Given $\omega$, the spins are uniformly distributed on $L(\omega)$.
\end{lemma}
\steps{}

For the cosine weight this is Theorem~2.1 of \cite{AFS15}, a case of the representation of Edwards and Sokal \cite{ES88}.

\begin{proof}
Fix $\sigma$ with $\sigma = 0$ on $U$, and a bond $uv$. The number $W(\sigma_u - \sigma_v)$ is one of the levels, say $t_j$, so
$\sum_{i : t_i \le t_j} r_i = t_j = W(\sigma_u - \sigma_v)$. Taking the product over the bonds, we see that the sum of \eqref{ord:eq:joint} over $\omega$ is $\mu(\sigma)$, with $Z$ the normalisation of $\mu$.
The sum over $\sigma$ gives the formula for $\phi$. The configuration $\sigma = 0$ is compatible with every $\omega$, because $W(0) = 1$, so $|L(\omega)| \ge 1$ and $\phi(\omega) > 0$. For fixed $\omega$ the right side of
\eqref{ord:eq:joint} is constant on $L(\omega)$, which is the last claim.
\end{proof}
\steps{}

We call a bond \emph{open} if $\omega_e = 1$. Since $W(d) \le W_1 < 1$ for $d \ne 0$, the two spins of an open bond are equal in every compatible configuration. We write
$x \leftrightarrow U$ if a path of open bonds joins $x$ to a vertex of $U$; in that case $\sigma_x = 0$ for every $\sigma \in L(\omega)$. For the other vertices
we need the following fact about the number of compatible configurations with a prescribed value at $x$.

\begin{lemma}[injection lemma]\label{ord:lem:inj}
Let $G = (V, E, U)$ be a pinned graph, $W$ a monotone weight, $\omega$ a level configuration and $x \in V \setminus U$. For $a \in \Z_q$ let $N(a)$ be the number of $\sigma \in L(\omega)$ with $\sigma_x = a$.
Then $N(a) \le N(b)$ whenever $|b|_q < |a|_q$. Moreover $N(-a) = N(a)$. Hence $N(a)$ is a non-increasing function of $|a|_q$, and $N(a) \le N(0)$ for every $a$.
\end{lemma}
\steps{}

For $b = 0$ and the cosine weight this is \cite[Lemma~2.4]{AFS15}, and the remark after that lemma announces the extension to
weights with suitable reflection symmetries and to pairs $a, b$. The proof, given in Appendix~\ref{ord:app:inj}, is theirs with the axis of the reflection moved. In words: take a compatible configuration with
$\sigma_x = a$ and reflect the spin at $x$ in the axis that exchanges $a$ and $b$. This may create conflicts with the levels at bonds next to $x$; reflect the spins at which there is a conflict, and continue.
The process never reaches $U$, because only spins on the side of $a$ are ever reflected and $0$ lies on the side of $b$. It can be undone, so it is an injection.

\begin{lemma}[one bond given the others]\label{ord:lem:edge}
Let $G = (V, E, U)$ be a pinned graph, $W$ a monotone weight, $e = xy$ a bond and $\omega'$ a level configuration on $E \setminus \{e\}$. Let $\alpha$ be the conditional probability under $\phi$ that $e$ is open,
given that the levels of the other bonds are $\omega'$. Then
\[
  \alpha \ge \gamma_W := \frac{1 - W_1}{\sum_{d \in \Z_q} W(d)} .
\]
If $x$ and $y$ are joined by open bonds of $\omega'$, where all vertices of $U$ count as joined to each other, then $\alpha = 1 - W_1$.
\end{lemma}
\steps{}

The estimate $\alpha \ge \gamma_W$ is the computation \cite[(32)--(42)]{AFS15}. We give it in Appendix~\ref{ord:app:edge}. The idea is that $\alpha$ can be written as a ratio of numbers of compatible configurations, sorted by
the difference $\sigma_x - \sigma_y$. By the injection lemma, applied with $y$ as the pinned vertex, the difference $0$ has the largest number. Replacing the other numbers by this
largest one can only decrease $\alpha$, and gives $\gamma_W$.

\subsection{Comparison with a random-cluster model}

For a pinned graph $G = (V, E, U)$, $p \in (0, 1)$ and real $Q > 0$, let $\Phi_G^{p,Q}$ be the probability measure on $\{0, 1\}^E$ with
\[
  \Phi_G^{p,Q}(\xi) \;\propto\; p^{|\xi|}\,(1 - p)^{|E| - |\xi|}\, Q^{k_U(\xi)} ,
\]
where $|\xi|$ is the number of open bonds of $\xi$ and $k_U(\xi)$ is the number of connected components of $(V, \{e : \xi_e = 1\})$ after all vertices of $U$ have been identified. This is the random-cluster
measure with wired boundary $U$. For a level configuration $\omega$ let $\eta(\omega) \in \{0, 1\}^E$ record which bonds are open, $\eta_e = \mathbf 1[\omega_e = 1]$, and let $\phi_1$ be the law of $\eta(\omega)$ under $\phi$.
We write $\nu \preceq \nu'$ if $\nu(X) \le \nu'(X)$ for every increasing function $X$ on $\{0, 1\}^E$.

\begin{lemma}[the comparison]\label{ord:lem:dom}
Let $W$ be a monotone weight with $\gamma_W > W_1$. Put $p := 1 - W_1$ and $Q := p(1 - \gamma_W)/(\gamma_W(1 - p))$. Then
\begin{equation}\label{ord:eq:window}
  1 \le Q \le q , \qquad Q < \Bigl(\frac{p}{1 - p}\Bigr)^2 ,
\end{equation}
and $\Phi_G^{p,Q} \preceq \phi_1$ for every pinned graph $G$.
\end{lemma}
\steps{}

The last inequality in \eqref{ord:eq:window} is where the criterion is used. It says that $\sqrt Q < p/(1 - p)$, that is, $p > \sqrt Q/(1 + \sqrt Q)$. The comparison itself holds for every monotone weight.

\begin{proof}
Put $\Sigma_W := \sum_{d \in \Z_q} W(d)$, so that $\gamma_W = p/\Sigma_W$. Then $p(1 - \gamma_W)/\gamma_W = \Sigma_W - p$, and since $1 - p = W_1$,
\begin{equation}\label{ord:eq:Qid}
  Q = \frac{\Sigma_W - p}{1 - p} = 1 + \frac{\Sigma_W - 1}{W_1} .
\end{equation}
The number $\Sigma_W - 1$ is the sum of the $q - 1$ weights $W(d)$ with $d \ne 0$, each of which is positive and at most $W_1$. Hence $1 \le Q \le q$. By \eqref{ord:eq:Qid} the inequality $Q < (p/(1-p))^2$ says
$W_1(\Sigma_W - p) < p^2$, that is, $W_1\Sigma_W < p\,(p + W_1) = p$, which is the hypothesis $W_1 < \gamma_W$. Finally $p + Q(1 - p) = \Sigma_W$ gives
\begin{equation}\label{ord:eq:match}
  \frac{p}{p + Q(1 - p)} = \gamma_W .
\end{equation}

We compare the conditional probabilities of an open bond in the two measures. For $\Phi_G^{p,Q}$, opening the bond $e = xy$ lowers $k_U$ by one if $x$ and $y$ are not joined by the other open bonds (with $U$ identified), and does
not change it otherwise. So the conditional probability that $e$ is open, given the other bonds, is $p$ if $x$ and $y$ are joined, and $p/(p + Q(1 - p)) = \gamma_W$ if they are not. For $\phi_1$, the state $\eta$ of the other bonds is a
function of their levels. The conditional probability that $e$ is open, given $\eta$ off $e$, is therefore an average of the numbers $\alpha$ of Lemma~\ref{ord:lem:edge} over level configurations with these open bonds. If $x$ and $y$ are joined, each of
these numbers is $p$; if not, each is at least $\gamma_W$.

Let now $\xi \le \zeta$ be two configurations on $E \setminus \{e\}$. If $x$ and $y$ are joined in $\xi$, they are joined in $\zeta$, and both conditional probabilities, that of $\Phi_G^{p,Q}$ given $\xi$ and that of $\phi_1$ given $\zeta$, equal $p$. If they are not
joined in $\xi$, the former is $\gamma_W$ and the latter is at least $\gamma_W$. Both measures are strictly positive, the measure $\phi_1$ by Lemma~\ref{ord:lem:es}.
So the hypothesis of Holley's inequality~\cite{Hol74} in its one-point form \cite[Theorems~(2.1) and~(2.3)]{Gri06} is satisfied, and it gives $\Phi_G^{p,Q} \preceq \phi_1$.
\end{proof}
\steps{}

\subsection{From percolation to magnetisation}

Let $G_n = (V_n, E_n, U_n)$ be the box graph: $U_n$ is the set of vertices outside $\Lambda_n$ with a neighbour in $\Lambda_n$, $V_n = \Lambda_n \cup U_n$, and $E_n$ is the set of nearest-neighbour bonds with at least one end in $\Lambda_n$. With $W = w_K$
the spin law $\mu$ on $G_n$ is $\langle\,\cdot\,\rangle^0_{\Lambda_n}$, since the two weights differ by the constant factor $e^{-K}$ per bond.

\begin{lemma}[from connection to magnetisation]\label{ord:lem:mag}
Let $q \ge 2$ and $K > 0$, and let $\phi$ be the law of the levels on $G_n$ for the weight $w_K$. Then $\langle\cos\theta_0\rangle^0_{\Lambda_n} \ge \phi(0 \leftrightarrow U_n)$.
\end{lemma}
\steps{}

A spin connected to the boundary contributes $\cos 0 = 1$. What has to be shown is that a spin that is not connected contributes a non-negative amount, although its cosine can be negative. This is where the full monotonicity of
$N(a)$ is used, not only $N(a) \le N(0)$.
The latter gives \cite[Proposition~2.2]{AFS15}: the value $0$ is more likely than any other value by at least the probability of a connection to the boundary.

\begin{proof}
By Lemma~\ref{ord:lem:es}, $\langle\cos\theta_0\rangle^0_{\Lambda_n}$ is the average over $\omega$, with law $\phi$, of the mean of $\cos\theta_0$ over $L(\omega)$. If $0 \leftrightarrow U_n$, this mean is $1$. In general it is
$\sum_a N(a)\cos(2\pi a/q)/\sum_a N(a)$ with the numbers $N(a)$ of Lemma~\ref{ord:lem:inj} for $x = 0$, and we show that the numerator is non-negative. Put $J := \lfloor q/2\rfloor$ and write $N(a) = n(|a|_q)$ with $n(0) \ge n(1) \ge \dots \ge n(J) \ge 0$. Let
\[
  C_j := \sum_{a = -j}^{j}\cos\frac{2\pi a}{q} = \frac{\sin((2j+1)\pi/q)}{\sin(\pi/q)} .
\]
If $2j + 1 \le q$, then $0<(2j+1)\pi/q\le\pi$ and hence $C_j \ge 0$. For odd $q$, $q = 2J + 1$, summation by parts gives
\[
  \sum_{a \in \Z_q} N(a)\cos\frac{2\pi a}{q} = \sum_{j=0}^{J-1}(n(j) - n(j+1))\,C_j + n(J)\,C_J \ge 0 .
\]
For even $q$, $q = 2J$, the class $J$ has only one representative, with $\cos(2\pi J/q) = -1$, and
\[
  \sum_{a \in \Z_q} N(a)\cos\frac{2\pi a}{q} = \sum_{j=0}^{J-1}(n(j) - n(j+1))\,C_j + n(J)\,(C_{J-1} - 1) .
\]
Here $C_{J-1} = \sin(\pi - \pi/q)/\sin(\pi/q) = 1$, so the last term vanishes and the sum is non-negative.
\end{proof}
\steps{}

\begin{lemma}[percolation in the wired model]\label{ord:lem:perc}
Let $Q \ge 1$ and $\sqrt Q/(1 + \sqrt Q) < p < 1$, and let $\vartheta(p, Q)$ be the probability that the origin lies in an infinite open cluster under the infinite-volume wired random-cluster measure on $\Z^2$. Then $\vartheta(p, Q) > 0$, and
$\Phi_{G_n}^{p,Q}(0 \leftrightarrow U_n) \ge \vartheta(p, Q)$ for every $n \ge 1$.
\end{lemma}
\steps{}

\begin{proof}
Beffara and Duminil-Copin \cite[Theorem~1]{BDC12} proved that the critical point of the random-cluster model on $\Z^2$ with real cluster weight $Q \ge 1$ is $\sqrt Q/(1 + \sqrt Q)$. Above the critical point $\vartheta(p, Q) > 0$ \cite[(5.1)--(5.4)]{Gri06}.

Let $\Phi^1_N$ be the wired measure on the box $\Lambda_N$: it lives on the bonds with both ends in $\Lambda_N$, and all bonds outside are declared open. Consider $\Lambda_{n+1}$. Its vertices with a neighbour outside are the vertices of $U_n$ and the four corners, and they are all joined
through the outside. The bonds of $\Lambda_{n+1}$ that are not in $E_n$ have both ends among these vertices, so their state never changes the number of clusters. Under $\Phi^1_{n+1}$ they are therefore independent of the bonds in $E_n$, and the bonds in $E_n$ have the law
$\Phi_{G_n}^{p,Q}$. Let $F$ be the event that $0$ is joined to a vertex of $\Lambda_{n+1}$ with a neighbour outside, by open bonds with both ends in $\Lambda_{n+1}$. A path that realises $F$ meets $U_n$ no later than any corner, because the two neighbours of a corner in $\Lambda_{n+1}$ belong to $U_n$; up to
its earliest vertex in $U_n$ it uses only bonds of $E_n$. Hence $\Phi^1_{n+1}(F) = \Phi_{G_n}^{p,Q}(0 \leftrightarrow U_n)$.

The wired measures $\Phi^1_N$ decrease in the sense of $\preceq$ as $N$ grows, and they converge to the infinite-volume wired measure $\Phi^1$ \cite[Lemma~(4.14) and Theorem~(4.19)]{Gri06}, \cite[Section~2.8]{BDC12}. The event $F$ is increasing and depends on finitely many bonds. Therefore
$\Phi^1(F) \le \Phi^1_{n+1}(F)$. An infinite open path from $0$ has to leave $\Lambda_{n+1}$; the part of it before it leaves $\Lambda_{n+1}$ ends at a vertex with a neighbour outside, so $F$ occurs. So $\vartheta(p, Q) \le \Phi^1(F) \le \Phi_{G_n}^{p,Q}(0 \leftrightarrow U_n)$.
\end{proof}
\steps{}

\begin{proof}[Proof of Lemma~\ref{lem:criterion}]
Take $W = w_{K_0}$, so that $\gamma_W = \gamma(q, K_0)$. By Lemma~\ref{ord:lem:dom} the numbers $p$ and $Q$ satisfy $Q \ge 1$ and $\sqrt Q < p/(1 - p)$, that is, $p > \sqrt Q/(1 + \sqrt Q)$. The event $0 \leftrightarrow U_n$ is increasing in the open bonds. For every $n \ge 1$,
Lemmas~\ref{ord:lem:mag}, \ref{ord:lem:dom} and~\ref{ord:lem:perc} give, at coupling $K_0$,
\[
  \langle\cos\theta_0\rangle^0_{\Lambda_n} \;\ge\; \phi(0 \leftrightarrow U_n) \;\ge\; \Phi_{G_n}^{p,Q}(0 \leftrightarrow U_n) \;\ge\; \vartheta(p, Q) \;>\; 0 .
\]
Let $n \to \infty$: $m(K_0) \ge \vartheta(p, Q)$. By Ginibre's inequality \cite[Proposition~E.4(b)]{Q17}, $\langle\cos\theta_0\rangle^0_{\Lambda_n}$ is non-decreasing in $K$ for every $n$, so $m$ is non-decreasing and $m(K) \ge \vartheta(p, Q)$ for every $K \ge K_0$.
\end{proof}
\steps{}

\subsection{The criterion at \texorpdfstring{$K = q^2/16.5$}{K = q\textasciicircum 2/16.5}}

It remains to verify one inequality between explicit functions, at one coupling for each $q$.

\begin{lemma}[the criterion holds at $K = q^2/16.5$]\label{ord:lem:margin}
Let $q \ge 5$ and $K = q^2/16.5$. Then $\gamma(q, K) > W_1(q, K)$. More precisely,
\begin{align*}
  \gamma - W_1 &> \tfrac{152}{114625} > 0.0013 && \text{for } q = 5, \\
  \gamma - W_1 &> \tfrac{87816}{2147125} > 0.0408 && \text{for } q = 6, \\
  \gamma - W_1 &> \tfrac{273}{181900} > 0.0015 && \text{for every } q \ge 7 .
\end{align*}
\end{lemma}
\steps{}

The proof is by hand, with finite arithmetic of rational numbers, and is given in Appendix~\ref{ord:app:margin}. At $K = q^2/16.5$ the weights are
\begin{equation}\label{ord:eq:wq}
  w_K(d) = \exp\Bigl(-\frac{4}{33}\Bigl(q\sin\frac{\pi d}{q}\Bigr)^2\Bigr) .
\end{equation}
Upper bounds on the weights suffice. The values $q = 5$, which is the tight case, and $q = 6$ are treated separately; for $q \ge 7$ one argument
covers all $q$, because the number $q\sin(\pi/q)$ increases with $q$ and the other weights are bounded by a Gaussian sequence that does not depend on $q$.

\begin{proof}[Proof of Theorem~\ref{thm:order}]
By Lemma~\ref{ord:lem:margin} the hypothesis of Lemma~\ref{lem:criterion} holds at $K_0 = q^2/16.5$. So $m(K) > 0$ for every $K \ge q^2/16.5$, and $K_{\mathrm{mag}}(q) \le q^2/16.5$ by the definition of $K_{\mathrm{mag}}$.
\end{proof}
\steps{}

For large $q$ the criterion allows a larger constant. In the limit $q \to \infty$ with $q^2T = t$ fixed, the weight $w_K(d)$ becomes $z^{d^2}$ with $z = e^{-2\pi^2/t}$, and \eqref{ord:eq:critW} becomes an inequality for $t$ alone.

\begin{corollary}[large $q$]\label{ord:cor:limit}
For $t > 0$ let
\begin{equation}\label{ord:eq:limit}
  F(t) := z\,\Bigl(2 + 2\sum_{d=1}^{\infty} z^{d^2}\Bigr), \qquad z = e^{-2\pi^2/t} .
\end{equation}
There is exactly one $t_* > 0$ with $F(t_*) = 1$; its value is $t_* = 19.4466752\ldots$ For every $t < t_*$ there is a number $q_0(t)$ such that $m(1/T) > 0$ for every $q \ge q_0(t)$ and every $T \le t/q^2$. Hence, with $T_1(q) = 1/K_{\mathrm{mag}}(q)$,
\[
  \liminf_{q \to \infty}\, q^2\, T_1(q) \;\ge\; t_* .
\]
For $t > t_*$ and all sufficiently large $q$ the criterion \eqref{ord:eq:crit} fails at every $K \le q^2/t$.
\end{corollary}
\steps{}

The last sentence says that Lemma~\ref{lem:criterion} alone gives no larger constant; it says nothing about the model. For even $q$ the printed bound \eqref{ord:eq:prs} is stronger, with the limit $22.3959\ldots$, so the corollary is a gain for odd $q$. The condition of \cite{AFS15} has the limit $14.1610\ldots$ quoted above.

\begin{proof}
\emph{The limit of the criterion.} Fix $t > 0$, let $K = q^2/t$, and let $f_q(t)$ be the left side $W_1(1 + \Sigma)$ of \eqref{ord:eq:critW} at this coupling. We represent the classes of $\Z_q$ by the integers $d$ with $-q/2 < d \le q/2$. Then
\[
  w_K(d) = \exp\Bigl(-\frac2t\Bigl(q\sin\frac{\pi|d|}{q}\Bigr)^2\Bigr) .
\]
For fixed $d$ this tends to $e^{-2\pi^2d^2/t} = z^{d^2}$ as $q \to \infty$. Since $\sin u \ge 2u/\pi$ on $[0, \pi/2]$, we have $q\sin(\pi|d|/q) \ge 2|d|$, and so $w_K(d) \le e^{-8d^2/t}$ for all these $d$, including $d = q/2$ when $q$ is even. This bound does not depend on $q$, and its sum over $d \in \Z$ is finite. By dominated convergence $\Sigma \to 1 + 2\sum_{d \ge 1} z^{d^2}$, and $f_q(t) \to F(t)$.

\emph{The number $t_*$.} When $t$ runs from $0$ to $\infty$, $z$ increases continuously from $0$ to $1$. The power series in \eqref{ord:eq:limit} has non-negative coefficients and converges for $0 \le z < 1$; so $F$ is continuous and strictly increasing, it tends to $0$ as $t \to 0$, and it tends to infinity as $t \to \infty$, since the number of terms close to $1$ is unbounded. Hence $F(t_*) = 1$ has exactly one solution. Its digits are evaluated in ball arithmetic; nothing else in the corollary uses them.

\emph{Conclusion.} Let $t < t_*$. Then $F(t) < 1$, so there is $q_0(t)$ with $f_q(t) < 1$ for every $q \ge q_0(t)$. For these $q$ the criterion holds at $K_0 = q^2/t$, and Lemma~\ref{lem:criterion} gives $m(K) > 0$ for every $K \ge q^2/t$, that is, for every $T \le t/q^2$. So $q^2T_1(q) \ge t$ for $q \ge q_0(t)$, and $t < t_*$ was arbitrary. If $t > t_*$, then $F(t) > 1$, so $f_q(t) > 1$ for all sufficiently large $q$. The criterion then fails at $K = q^2/t$, and at every smaller coupling, by the remark after \eqref{ord:eq:critW}.
\end{proof}
\steps{}

\begin{remark}[the constant]\label{ord:rem:constant}
The constant $16.5$ is a convenient number, not the best one that the criterion gives. The criterion \eqref{ord:eq:crit} is most restrictive at $q = 5$, where it holds at $q^2T = 16.57$ and fails at $q^2T = 16.58$ (the threshold is $16.5728\ldots$); for $q = 6$ the threshold is $17.38$ (rounded down), and for every $q \ge 7$ the criterion holds at $q^2T = 17.38$ as well. If small values of $q$ are left out, larger constants are possible: the criterion holds at $q^2T = 18$ for every $q \ge 8$, at $q^2T = 19$ for every $q \ge 13$, and at $q^2T = 19.4$ for every $q \ge 40$. So the model is magnetised at every $T \le 19/q^2$ if $q \ge 13$, for instance.

One evaluation covers all $q$ from some $q_1$ on. By Lemma~\ref{ord:lem:sine}, $q\sin(\pi d/q)$ increases with $q$ for $q \ge 2d$, so at $K = q^2/t$ the weight of $d$ is at most its value at $q_1$ if $d \le q_1/2$; for larger $d$ we use the bound $e^{-8d^2/t}$ of the last proof. Each $d\ge1$ is counted twice, for the classes of $d$ and $-d$; this includes $d=q_1/2$ when $q_1$ is even, because these are two classes for $q>q_1$. This gives an upper bound for $W_1(1 + \Sigma)$ that does not depend on $q \ge q_1$, and it is smaller than $1$ for $(t, q_1) = (17.38, 7)$, $(18, 8)$, $(19, 13)$ and $(19.4, 40)$. The numbers in this remark are evaluations in ball arithmetic. We keep one constant for all $q$ in Theorem~\ref{thm:order}, whose proof is by hand; nothing in this section says that it is optimal.
\end{remark}
\steps{}

\begin{remark}[a closed form]\label{ord:rem:closed}
A cruder estimate of $\Sigma$ gives a closed formula. For every $q \ge 2$,
\begin{equation}\label{ord:eq:closed}
  m(K) > 0 \quad\text{for every } K > \frac{\ln(1 + \sqrt q)}{2\sin^2(\pi/q)} .
\end{equation}
To see this, put $s = \sqrt q$, so that the condition on $K$ says $W_1 < 1/(1 + s)$. Every weight with $d \ne 0$ is at most $W_1$, so $\Sigma \le 1 + (s^2 - 1)W_1$, and
\[
  (1 - W_1) - W_1\,\Sigma \;\ge\; 1 - 2W_1 - (s^2 - 1)W_1^2 \;=\; \bigl(1 - (1 + s)W_1\bigr)\bigl(1 + (s - 1)W_1\bigr) \;>\; 0 .
\]
Division by $\Sigma$ gives $\gamma > W_1$, and Lemma~\ref{lem:criterion} applies. This is the method of the appendix of \cite{AFS15}, whose formula~(60) reads, without dilution on $\Z^2$, $K > \ln(q + 2)/(2\sin^2(\pi/q))$. For $q = 2$ the bound \eqref{ord:eq:closed} is the
exact ordered range of the Ising model.
For large $q$ it is of order $q^2\ln q$, the order that Pirogov--Sinai theory and reflection positivity give in two dimensions according to \cite[after~(60)]{AFS15}, and for every $q \ge 5$ it is weaker than Theorem~\ref{thm:order}: at $q = 5$ the right side is larger than $1.69$ while $25/16.5 < 1.52$, and for $q \ge 6$ it is at least
$q^2\ln(1 + \sqrt6)/(2\pi^2)$, where $\ln(1 + \sqrt 6) > 1.23$ and $2\pi^2/16.5 < 1.2$.
\end{remark}
\steps{}
\space%
\section{A family of comparison data reaching couplings of order \texorpdfstring{$q^2$}{q squared}}
\label{row:sec}

The absence of a magnetisation is obtained in this paper from a comparison of the clock model with integer-valued heights. The comparison needs, for each $q$, a \emph{row}: a choice of a number $N$ of copies, a parameter $b$, a coupling $K_1$ and harmonics $a$ for which two explicit conditions hold. One of them says that the clock weight at $K_1$ is a mixture of shifted copies of a Bessel weight; the other says that $N$ copies of the corresponding height potential are nowhere sharply curved. A row gives information about the clock model at the coupling $NK_1$ (Proposition~\ref{prop:bridge}). In this section we exhibit a row for every $q\ge12$, with $NK_1=q^2/65$ for all $q\ge63$. The one idea is to let $N$ grow in proportion to $q$. The second condition is shown by hand for $q\ge63$. The first is the difficult one; it is shown in Sections~\ref{row:sub-large} and~\ref{row:sub-four} for $q\ge6000$ and by a finite computation in Section~\ref{row:sub-finite} for the remaining $q$.

\subsection{Rows, and the statement}\label{row:sub-rows}

Let $q\ge3$ and let $W_{K,a}$ be the clock weight with harmonics $a=(a_j)_{2\le j\le q/2}$, $a_j\ge0$, of \cite[(3.1)]{Q11}:
\[
 W_{K,a}(d)=\exp\Bigl(K\cos\frac{2\pi d}{q}+\sum_{2\le j\le q/2}a_j\cos\frac{2\pi jd}{q}\Bigr),\qquad
 \widehat W_{K,a}(k)=\sum_{d\in\Z_q}W_{K,a}(d)\cos\frac{2\pi kd}{q}\,.
\]
As reference function we take $R(\varphi)=e^{b\cos\varphi}$ with $b>0$. Its Fourier coefficients are the modified Bessel functions $I_k(b)$, and its height potential is the Bessel potential
\[
 V_b(k)=-\log\frac{I_k(b)}{I_0(b)}\qquad(k\in\Z).
\]
This $R$ is the product of two Bessel factors $e^{(b/2)\cos\varphi}$, hence a reference in the sense of \cite[Definition 4.1]{Q17}. The \emph{convolution condition} for $(q,K,a;R)$ is \cite[Definition 4.1(c)]{Q17}, which is condition (3.5) of \cite{Q11} written for this $R$:
\begin{equation}\label{row:conv}
 c_n:=\sum_{k\in\Z_q}\widehat W_{K,a}(k)\,e^{-b\cos(2\pi k/q)}\cos\frac{2\pi nk}{q}\ \ge\ 0\qquad\text{for every }n\in\Z_q .
\end{equation}

\begin{definition}\label{row:def}
A \emph{row} for $q$ consists of an integer $N\ge1$, real numbers $b>0$ and $K_1>0$, and harmonics $a_j\ge0$ $(2\le j\le q/2)$, such that the convolution condition \eqref{row:conv} holds for $(q,K_1,a;e^{b\cos\varphi})$ and
\begin{equation}\label{row:second}
 N\bigl(V_b(k+1)-2V_b(k)+V_b(k-1)\bigr)\ \le\ \log2\qquad\text{for every }k\ge0 .
\end{equation}
We call \eqref{row:second} the \emph{second-difference condition}.
\end{definition}

\paragraph{Why $N$ copies.} The weight at the coupling $NK_1$ is an $N$-th power, $W_{NK_1,Na}=(W_{K_1,a})^N$. So an edge with the coupling $NK_1$ may be replaced by $N$ parallel edges with the coupling $K_1$, and the comparison with $e^{b\cos\varphi}$ is made on each of them. On the side of the heights the $N$ parallel edges join the same two heights, their potentials add up to $NV_b$, and this is the potential in \eqref{row:second}. The argument is carried out in Proposition~\ref{prop:bridge}.

Replacing an edge by parallel edges is a known device. Dario, van Engelenburg and Garban \cite[Definitions~2.2, 4.2 and~4.3]{DEG26} replace every edge of $\Z^2$ by $n$ parallel edges and consider the heights whose weight is a product of Bessel weights, one for each of these edges; in the first model of their Definition~4.3 every edge of $\Z^2$ has the weight $I_k(n\beta)^n$, which is $e^{-NV_b(k)}$ with $N=n$ and $b=n\beta$, up to a constant factor. In \cite[Section~2.3]{Q17} the coupling of certain edges is divided between two parallel edges. A related device is that of Lammers \cite[after Theorem~2.7]{Lam20}, who replaces each edge of the honeycomb lattice by $N$ edges in series.

\paragraph{Which couplings can be hoped for.} A rough picture explains the order $q^2$; it is not used in any proof. Near $d=0$ the weight $W_{K_1,0}$ resembles a Gaussian in $d$ of variance $q^2/(4\pi^2K_1)$, and the coefficients $I_k(b)$ resemble a Gaussian in $k$ of variance $b$. If the first is to be a mixture of shifts of the second, its variance must be the larger one, that is,
\[
 A:=\frac{4\pi^2K_1b}{q^2}<1 .
\]
The second-difference condition forces $b$ to be about $N/\log2$. Together the two requirements read $NK_1<q^2\log2/(4\pi^2)=q^2/56.95\ldots$. A precise bound of this size is shown for one copy in \cite[Proposition~6.4]{Q11} and for $N$ copies in Proposition~\ref{prop:ceiling} below. The coupling $NK_1=q^2/65$ stays below $q^2\log2/(4\pi^2)$ and, with $b$ close to $N/\log2$, gives $A$ close to $4\pi^2/(65\log2)=0.8762\ldots$ for large $q$. The same number $A$ governs the main term of the proof below.

\begin{theorem}[Rows for every $q\ge12$]\label{thm:row}
\textup{(a)} Let $q\ge63$ and
\begin{equation}\label{row:choice}
 N=\lceil q/8\rceil,\qquad b=\frac{N}{\log2}+\frac35,\qquad K_1=\frac{q^2}{65\,N},\qquad a=0 .
\end{equation}
Then the convolution condition \eqref{row:conv} holds for $(q,K_1,0;e^{b\cos\varphi})$ and the second-difference condition \eqref{row:second} holds for $(N,b)$. So \eqref{row:choice} is a row for $q$, with $NK_1=q^2/65$.

\textup{(b)} Let $12\le q\le62$. The numbers $N$, $b$, $K_1$ of the line $q$ of Table~\ref{row:tab-rows}, with the harmonics of the line $q$ of Table~\ref{row:tab-harm}, form a row for $q$. In each of these $51$ rows $NK_1\ge q^2/59.4993$; in particular the largest value of $q^2/(NK_1)$ in the table is below $59.5$.
\steps{}
\end{theorem}

The decimals of the two tables are exact numbers and part of the statement. The proof is computer-assisted: the parts that are certified in ball arithmetic are named in Sections~\ref{row:sub-four} and~\ref{row:sub-finite}.

\paragraph{Where the constants come from.} The number $3/5$ is what the estimate of the Bessel quotient in Lemma~\ref{lem:secdiff}(b) needs. The proportion $N/q=1/8$ and the constant $65$ are choices for which the proof works, and we do not claim that they are optimal; with $60$ in place of $65$ the estimates of this section fail. An earlier form of our argument took another route: it wrote the clock weight as a positive combination of Villain weights, by means of the law of Hartman and Watson~\cite{HartmanWatson1974} and the formulas (2.4) and (2.8) in the survey of Matsumoto and Yor~\cite[Section~2]{MY05}, and used an inequality for Gaussian sums due to Regev and Stephens-Davidowitz~\cite[Proposition~4.3]{RSD17}; it led to the constant $121.32$ in place of $65$ and is not used here.
The number of copies has to grow with $q$, as the following remark says, and indeed in proportion to $q$ (Proposition~\ref{prop:growth}).

\begin{remark}[A fixed number of copies is not enough]\label{row:growth}
Fix $N\ge1$ and a number $C_0>0$. For all large $q$ there is no row for $q$ with this $N$ and with $NK_1\ge q^2/C_0$, whatever $b>0$ and the harmonics $a_j\ge0$ are; both may depend on $q$. The reason is that at such couplings the clock weight at the largest distance, $d=\lfloor q/2\rfloor$, is at most $e^{-3q^2/(2C_0N)}$ times its value at $0$. The convolution condition persists when $b$ is lowered to $\sqrt2\,N$, and with this fixed parameter it does not allow a ratio below $e^{-(q/2)\log q+O(q)}$. Proposition~\ref{prop:growth} below contains this statement, with explicit constants.
\steps{}
\end{remark}

\subsection{A ceiling for every number of copies}\label{row:sub-ceiling}

The rough picture above suggests that no row reaches a coupling much above $q^2\log2/(4\pi^2)$. We now show this, for every number $N$ of copies. The case $N=1$ is \cite[Proposition~6.4]{Q11}, and the proof below is the proof given there with $N$ carried along. The idea is that the two conditions limit, from two sides, how much the clock weight can fall from $d=0$ to $d=1$. By the second-difference condition a coefficient of the reference cannot exceed the mean of its two neighbours by more than the factor $2^{1/(2N)}$; this property survives periodisation and mixing, so the clock weight has it too. On the other hand a large coupling makes the clock weight fall quickly. Nothing but this one property of the reference is used, so we state the bound for a larger class than the Bessel weights.

Let $r:\Z\to(0,\infty)$ be even and summable, and let $R(\varphi)=\sum_{k\in\Z}r(k)\cos k\varphi$ and $V(k)=-\log(r(k)/r(0))$. For $q\ge3$ suppose that $R(2\pi k/q)\ne0$ for every $k\in\Z_q$. The convolution condition for $(q,K,a;R)$ is \eqref{row:conv} with $1/R(2\pi k/q)$ in place of $e^{-b\cos(2\pi k/q)}$. For $R=e^{b\cos\varphi}$ we have $r(k)=I_k(b)$ and $V=V_b$, and these are the conditions of Definition~\ref{row:def}.

\begin{proposition}[A ceiling for $N$ copies]\label{prop:ceiling}
Let $q\ge3$ and $N\ge1$ be integers, let $K_1>0$, and let $a_j\ge0$ for $2\le j\le q/2$. Let $r$, $R$ and $V$ be as just described. Suppose that the convolution condition holds for $(q,K_1,a;R)$ and that
\begin{equation}\label{row:ceil-second}
 N\bigl(V(k+1)-2V(k)+V(k-1)\bigr)\le\log2\qquad\text{for every }k\ge0 .
\end{equation}
Then
\begin{equation}\label{row:ceil}
 NK_1\ \le\ \frac{\log2}{2\,(1-\cos(2\pi/q))} .
\end{equation}
In particular \eqref{row:ceil} holds for every row for $q$. The right side does not depend on $N$, and
\begin{equation}\label{row:ceil-as}
 \frac{q^2\log2}{4\pi^2}\ <\ \frac{\log2}{2\,(1-\cos(2\pi/q))}\ <\ \frac{q^2\log2}{4\pi^2}\Bigl(1-\frac{\pi^2}{3q^2}\Bigr)^{-1} .
\end{equation}
\steps{}
\end{proposition}

\begin{proof}
\emph{The coefficients.} Put $\varrho=2^{-1/(2N)}$. We claim that
\begin{equation}\label{row:ceil-r}
 r(k+1)+r(k-1)\ \ge\ 2\varrho\,r(k)\qquad\text{for every }k\in\Z .
\end{equation}
Since $r$ is even, we may assume $k\ge0$. By the definition of $V$, \eqref{row:ceil-second} says that $r(k+1)r(k-1)\ge2^{-1/N}r(k)^2$. The inequality between the arithmetic and the geometric mean gives $r(k+1)+r(k-1)\ge2\sqrt{r(k+1)r(k-1)}\ge2\varrho\,r(k)$.

\emph{The periodised coefficients.} Let $U(d)=\sum_{m\equiv d\,(q)}r(m)$ for $d\in\Z_q$. Summing \eqref{row:ceil-r} over a residue class we get $U(d+1)+U(d-1)\ge2\varrho\,U(d)$ for every $d\in\Z_q$.

\emph{The clock weight.} The discrete Fourier transform of $U$ is $\sum_{d}U(d)\cos(2\pi kd/q)=R(2\pi k/q)$. So the numbers $c_n$ of the convolution condition are $q$ times the inverse transform of $\widehat W_{K_1,a}/\widehat U$, and
\[
 W_{K_1,a}(d)=\sum_{n\in\Z_q}\varpi(n)\,U(d-n),\qquad\varpi(n)=\frac{c_n}q\ge0 ;
\]
this is Fourier inversion on $\Z_q$ (compare \cite[Lemma~4.7]{Q17}, where it is stated for the references of that paper). The inequality for $U$ is linear and invariant under translations, and the $\varpi(n)$ are non-negative. Hence it holds for $W=W_{K_1,a}$. At $d=0$ it reads $W(1)+W(-1)\ge2\varrho\,W(0)$, and since $W$ is even,
\begin{equation}\label{row:ceil-low}
 \frac{W(1)}{W(0)}\ \ge\ 2^{-1/(2N)} .
\end{equation}

\emph{Comparison.} Since $a_j\ge0$,
\[
 \frac{W(1)}{W(0)}=\exp\Bigl(-K_1\Bigl(1-\cos\frac{2\pi}q\Bigr)-\sum_{2\le j\le q/2}a_j\Bigl(1-\cos\frac{2\pi j}q\Bigr)\Bigr)\ \le\ \exp\Bigl(-K_1\Bigl(1-\cos\frac{2\pi}q\Bigr)\Bigr).
\]
With \eqref{row:ceil-low} this gives $K_1(1-\cos(2\pi/q))\le\log2/(2N)$, which is \eqref{row:ceil}.

\emph{The size of the bound.} Let $\alpha=2\pi/q$. Then $0<\alpha\le2\pi/3$, and $\frac{\alpha^2}2-\frac{\alpha^4}{24}<1-\cos\alpha<\frac{\alpha^2}2$, because the terms of the series $1-\cos\alpha=\frac{\alpha^2}{2}-\frac{\alpha^4}{24}+\dots$ alternate in sign and decrease in modulus: the ratio of consecutive terms is at most $\alpha^2/12\le\pi^2/27<1$. The lower bound is $\frac{\alpha^2}2(1-\frac{\pi^2}{3q^2})>0$, and \eqref{row:ceil-as} follows.
\steps{}
\end{proof}

\paragraph{What the ceiling says for large $q$.} Let $c>0$, and suppose that for infinitely many $q$ the two conditions hold with some $N$, some harmonics and some reference of the above class, all of which may depend on $q$, such that $NK_1\ge q^2/c$. Dividing \eqref{row:ceil} by $q^2$ and letting $q\to\infty$ along these $q$ we obtain
\[
 c\ \ge\ \frac{4\pi^2}{\log2}=56.95\ldots
\]
So the constant $65$ of Theorem~\ref{thm:row} cannot be brought below $56.95\ldots$ for all large $q$ by another choice of rows. We do not claim that this value can be approached. For a single $q$ the quotient $q^2/(NK_1)$ may be a little smaller than $56.95$, because the right side of \eqref{row:ceil} is a little larger than $q^2\log2/(4\pi^2)$. This happens for the couplings with $11\le q\le18$ in Table~\ref{br:tab:ktop}, which are those of \cite{Q11}: at $q=18$ the quotient is $56.466$, and \eqref{row:ceil} allows no value below $56.379$. The rows of Theorem~\ref{thm:row}(b) are close to the ceiling. At $q=61$ the right side of \eqref{row:ceil} exceeds $NK_1$ by less than one per cent.

\paragraph{What the ceiling says for small $q$.} The right side of \eqref{row:ceil} increases with $q$. Its values, certified in ball arithmetic and rounded up, are
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$q$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$\\
\midrule
upper bound for $NK_1$ & $0.5016$ & $0.6932$ & $0.9205$ & $1.1833$ & $1.4814$ & $1.8147$ & $2.1832$ & $2.5869$\\
\bottomrule
\end{tabular}
\end{center}
Let $5\le q\le10$. The lower bound on correlations of Theorem~\ref{thm:main}(b) is known for $K\ge2.0582154$, which is above all the values for these $q$. So there is no row for $q$ with $NK_1\ge2.0582154$, whatever the number of copies and the harmonics are, and Proposition~\ref{prop:bridge} cannot give an interval of couplings on which that lower bound is known as well. For $N=1$ this is part of \cite[Proposition~6.4]{Q11}; dividing the edges into parallel copies does not help. What is excluded is a row, that is, a pair of sufficient conditions, at these couplings. Nothing is said about the model itself: for $5\le q\le10$ the proposition neither excludes a massless phase nor shows that a Gibbs state is magnetised at any coupling.
\steps{}

\paragraph{How many copies a row needs.} The proportion $1/8$ in $N=\lceil q/8\rceil$ is a choice, but the growth in proportion to $q$ is not. The clock weight is a mixture of shifted copies of the periodised reference weight. So towards the opposite hour it cannot fall much further than the reference does, which excludes a small $N$; and its Fourier coefficients fall at least as fast as those of the reference, which excludes a large $N$. The argument is for the Bessel reference.

\begin{proposition}[The number of copies is of order $q$]\label{prop:growth}
Let $q\ge3$, let $N$, $b$, $K_1$, $a$ form a row for $q$, and let $C_0>0$ be such that $NK_1\ge q^2/C_0$. Then $C_0>38$ and
\[
 \frac{2}{C_0\log C_0}\,q\ <\ N\ <\ \frac{\log C_0}{3}\,q .
\]
For $C_0=65$ one has $q/91<N<q$.
\end{proposition}

So for fixed $C_0$ the number $N$ is of order $q$, however $b$, $K_1$ and $a$ depend on $q$. We do not claim that the constants are sharp.

\begin{proof}
Let $\varrho=I_1/I_0$. Then $\varrho'(b)>0$, since it is the variance of $\cos\theta$ under the density proportional to $e^{b\cos\theta}$. By the Riccati equation $\varrho'=1-\varrho^2-\varrho/b$ (see the proof of Lemma~\ref{lem:secdiff}), $b>\varrho(b)/(1-\varrho(b)^2)$. The case $k=0$ of \eqref{row:second} says that $\varrho(b)\ge2^{-1/(2N)}$. Since $x/(1-x^2)$ increases on $(0,1)$ and $\sinh$ is convex on $[0,\infty)$ with $\sinh0=0$,
\[
 b\ >\ \frac1{2\sinh(\log2/(2N))}\ \ge\ \frac N{2\sinh(\log2/2)}=\sqrt2\,N .
\]
Next, $q^2(1-\cos(2\pi/q))=2(q\sin(\pi/q))^2$ increases with $q$ and is $27/2$ at $q=3$. So $NK_1\le q^2\log2/27$ by Proposition~\ref{prop:ceiling}, and $C_0\ge27/\log2>38$. Put $L=\log C_0>3.6$, $m=\lfloor q/2\rfloor$ and $W=W_{K_1,a}$. As $\frac13\le m/q\le\frac12$, we have $1-\cos(2\pi m/q)\ge\frac32$. The first term of the power series and $m!\le m^m$ give $I_m(x)\ge(x/(2m))^m$ for $x>0$.

\emph{The lower bound.} Let $\beta=\sqrt2\,N$; we may assume $\beta<q$, since otherwise $N\ge q/\sqrt2$. As $\beta<b$, the convolution condition holds also for $\beta$, by \eqref{br:eq:cmix} (Appendix~\ref{br:app}). So $W(d)=\sum_{n\in\Z_q}\varpi(n)U(d-n)$ with $\varpi\ge0$ and $U(d)=\sum_{k\equiv d\,(q)}I_k(\beta)$, as in the proof of Proposition~\ref{prop:ceiling}. Since $\sum_dU(d)=e^\beta$, some $n_0$ has $\varpi(n_0)\ge e^{-\beta}W(0)$. Every residue class modulo $q$ contains a $k$ with $|k|\le m$, and $I_k(\beta)$ decreases in $k\ge0$ by \eqref{row:HW}. With $a_j\ge0$ for the first inequality we get
\[
 e^{-3q^2/(2C_0N)}\ \ge\ \frac{W(m)}{W(0)}\ \ge\ e^{-\beta}\,U(m-n_0)\ \ge\ e^{-\beta}I_m(\beta)\ \ge\ e^{-\beta}\Bigl(\frac\beta q\Bigr)^{q/2} .
\]
For $z=q/\beta>1$ this says that $f(z):=\frac{3z}{\sqrt2\,C_0}-\frac1z-\frac12\log z\le0$. For $z\ge C_0/4$ we have $f'(z)>\frac3{\sqrt2\,C_0}-\frac1{2z}>0$. At $z_0=C_0L/(2\sqrt2)>C_0/4$, by $\log t\le t-1$, $f(z_0)\ge(\frac14-\frac1{4\sqrt2})L+\frac12-\frac{2\sqrt2}{C_0L}>0$. Hence $z<z_0$, which is the lower bound for $N=q/(\sqrt2\,z)$. If $C_0=65$, then $f(91/\sqrt2)>0.002$, so $N>q/91$.

\emph{The upper bound.} Now take $U$ and $\varpi$ for $b$ itself. Then $\widehat W(k)=\widehat\varpi(k)\,e^{b\cos(2\pi k/q)}$, and $|\widehat\varpi(k)|\le\widehat\varpi(0)$ because $\varpi\ge0$. So $\widehat W(m)\le e^{-3b/2}\,\widehat W(0)$. Write $W(d)=e^{K_1\cos(2\pi d/q)}H(d)$; by $a_j\ge0$ and the exponential series, $\widehat H\ge0$. The transform of $e^{K_1\cos(2\pi d/q)}$ at $k$ is $q\sum_{j\in\Z}I_{k+jq}(K_1)\ge q\,I_k(K_1)$, and $\widehat W$ is $1/q$ times its convolution with $\widehat H$. All terms are non-negative, and the one with $\widehat H(0)$ gives $\widehat W(m)\ge I_m(K_1)\widehat H(0)$, while $\widehat W(0)\le e^{K_1}\widehat H(0)$. Together,
\[
 e^{-3N/\sqrt2}\ \ge\ e^{-3b/2}\ \ge\ e^{-K_1}I_m(K_1)\ \ge\ e^{-K_1}\Bigl(\frac{K_1}{q}\Bigr)^m .
\]
Put $y=N/q$; we may assume $C_0y\ge1$, since otherwise $N<q/38$. By hypothesis $K_1/q\ge1/(C_0y)$, so the last factor is at least $(C_0y)^{-q/2}$, and $K_1/q\le\log2/(27y)$. Hence $g(y):=\frac{3y}{\sqrt2}-\frac{\log2}{27y}-\frac12\log(C_0y)\le0$. For $y\ge\frac14$ we have $g'(y)>\frac3{\sqrt2}-\frac1{2y}>0$, and $g(L/3)\ge(\frac1{\sqrt2}-\frac23)L+\frac12-\frac{\log2}{9L}>0$. So $y<L/3$. If $C_0=65$, then $g(1)>0.008$, so $N<q$.
\end{proof}
\steps{}
\space%

\subsection{The second-difference condition}

The condition \eqref{row:second} consists of infinitely many inequalities. The next lemma reduces them to the one at $k=0$, which is an inequality for the quotient $I_1/I_0$, and verifies this one for the choice \eqref{row:choice}. The idea for the first part is that $V_b(k)$ is a concave function of $k^2$. This follows from a theorem of Hartman and Watson \cite[Theorem 1.3]{HartmanWatson1974}: for fixed $x>0$, $I_\nu(x)$ is a completely monotone function of $\nu^2$, and there is a probability distribution $W(dt)$ on $[0,\infty)$, depending on $x$, with
\begin{equation}\label{row:HW}
 \frac{I_\nu(x)}{I_0(x)}=\int_0^\infty e^{-\nu^2t}\,W(dt)\qquad(\nu\ge0).
\end{equation}
As a function of $k$ itself $V_b$ is convex: this is the inequality $I_k(b)^2\ge I_{k-1}(b)I_{k+1}(b)$ for integers $k\ge0$, a case of the Tur\'an-type inequality of Thiruvenkatachar and Nanjundiah \cite[(1.9)]{TN51}; see \cite[Lemma~3.3(ii)]{Q17}. So all second differences in part (a) of the lemma are non-negative. The lemma does not need this, but Section~\ref{br:sec} does, where $NV_b$ has to be a convex potential.

\begin{lemma}[The second-difference condition]\label{lem:secdiff}
\textup{(a)} For $b>0$ and every $k\ge1$,
\[
 V_b(k+1)-2V_b(k)+V_b(k-1)\ \le\ V_b(1)-2V_b(0)+V_b(-1)=2V_b(1).
\]
Consequently, for $N\ge1$, the second-difference condition \eqref{row:second} is equivalent to
\begin{equation}\label{row:slope}
 \frac{I_1(b)}{I_0(b)}\ \ge\ 2^{-1/(2N)} .
\end{equation}
\textup{(b)} For every integer $N\ge8$ the number $b=N/\log2+3/5$ satisfies \eqref{row:slope}.
\steps{}
\end{lemma}

\begin{proof}
(a) By \eqref{row:HW}, $V_b(k)=\Phi(k^2)$ with $\Phi(\lambda)=-\log\int_0^\infty e^{-\lambda t}W(dt)$. By H\"older's inequality $\Phi$ is concave on $[0,\infty)$, and $\Phi(0)=0$. Let
\[
 m_k:=\frac{\Phi((k+1)^2)-\Phi(k^2)}{2k+1}\qquad(k\ge0)
\]
be the mean slope of $\Phi$ over $[k^2,(k+1)^2]$. By concavity $m_k\le m_{k-1}\le\dots\le m_0=V_b(1)$. For $k\ge1$ therefore
\[
 V_b(k+1)-2V_b(k)+V_b(k-1)=(2k+1)m_k-(2k-1)m_{k-1}\le2m_{k-1}\le2m_0=2V_b(1).
\]
Since $V_b$ is even and $V_b(0)=0$, the second difference at $0$ is $2V_b(1)$. So \eqref{row:second} holds for all $k\ge0$ if and only if $2NV_b(1)\le\log2$, which is \eqref{row:slope}.

(b) Put $\varrho=I_1/I_0$. From $I_0'=I_1$ and $I_1'=I_0-I_1/b$ we get the Riccati equation $\varrho'=1-\varrho^2-\varrho/b$, which is \cite[(12)]{Amo74} for the index $0$; bounds for quotients of Bessel functions have been derived from such equations in \cite{Amo74} and in \cite[Section~2]{Seg11}. We compare $\varrho$ with
\[
 \chi(b)=1-\frac1{2b}-\frac1{8b^2}-\frac1{4b^3} .
\]
With $x=1/b$ an expansion gives
\[
 1-\chi^2-\frac{\chi}{b}-\chi'=x^3\Bigl(\frac14-\frac{49}{64}x-\frac{x^2}{16}-\frac{x^3}{16}\Bigr),
\]
which is positive for $0<x\le1/4$. Hence $\Delta=\varrho-\chi$ satisfies $\Delta'\ge-\Delta\,(\varrho+\chi+1/b)$ for $b\ge4$, and $\Delta(4)>2.4\times10^{-4}$ (from the power series, $I_1(4)>9.759465$ and $I_0(4)<11.301922$, while $\chi(4)=0.86328125$). So $\Delta$ stays positive, and $\varrho(b)>\chi(b)$ for all $b\ge4$.

Let now $N\ge8$ and $b=N/\log2+3/5$. Then $b>12.1$ and $x<1/12$. Put $w=1-\chi(b)=\frac x2+\frac{x^2}8+\frac{x^3}4$; then $w\le0.5122\,x$, and
\begin{align*}
 -\log\chi(b)&\le w+\frac{w^2}2+\frac{w^3}{3(1-w)}
 \le\frac x2+x^2\bigl(0.125+0.0209+0.1312+0.0039\bigr)\\
 &\le\frac x2+0.3\,x^2\le\frac{x/2}{1-0.6x}=\frac1{2(b-3/5)}=\frac{\log2}{2N} .
\end{align*}
So $\varrho(b)>\chi(b)\ge2^{-1/(2N)}$.
\steps{}
\end{proof}

The bound (b) fails for $N=1$ and $N=2$. The rows with $q\le62$, where $N\le8$, use their own values of $b$, for which \eqref{row:slope} is checked directly.

\subsection{The convolution condition for \texorpdfstring{$q\ge6000$}{q at least 6000}: the structure of the proof}\label{row:sub-large}

In this subsection $q\ge6000$, the numbers $N$ and $b$ are those of \eqref{row:choice}, and $K:=K_1=q^2/(65N)$. We have to show that the numbers $c_n$ are non-negative; we show that they are positive. The difficulty is visible in \eqref{row:G} below: the sum has positive coefficients of very different sizes multiplied by $\cos(m\varphi)$, and for $\varphi$ away from $0$ it is exponentially smaller than its largest terms, so that it does not help to bound the terms one by one. We therefore move the contours of the sum over $m$ and of the integral representing $I_m(K)$ simultaneously, to a surface on which the integrand has its largest modulus at one point and nearly no oscillation there. The proof has the stages of Table~\ref{row:tab-stages}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{7.9cm}>{\raggedright\arraybackslash}p{3.3cm}@{}}
\toprule
stage & purpose & where\\
\midrule
reduction to one function & replaces the $c_n$ by one function $\mathcal G$ on $[0,\pi]$, and $(q,N)$ by two parameters in short intervals & this subsection\\
the exact identity & writes $2\pi\mathcal G$ as a double integral over a shifted surface, plus end terms, plus a tail & Prop.~\ref{row:identity}, App.~\ref{row:app-identity}\\
the exponent at the saddle & computes the modulus of the integrand; the quadratic part gives the main term & App.~\ref{row:app-exponent}\\
the four inequalities & control the exponent near the saddle, away from it, at the ends, and the sum of all errors & Sect.~\ref{row:sub-four}, App.~\ref{row:app-checks}\\
adding up & bounds each error; every bound decreases in $K$, so one value of $K$ suffices & App.~\ref{row:app-sum}\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of the convolution condition for $q\ge6000$.}
\label{row:tab-stages}
\end{table}

\paragraph{Reduction to one function.} The generating function $e^{K\cos\theta}=\sum_mI_m(K)e^{im\theta}$ gives $\widehat W_{K,0}(k)=q\sum_{m\equiv k\,(q)}I_m(K)$. The other two factors of \eqref{row:conv} depend only on $k$ modulo $q$. Hence $c_n=q\,\mathcal G(2\pi n/q)$ with
\begin{equation}\label{row:G}
 \mathcal G(\varphi):=\sum_{m\in\Z}I_m(K)\,e^{-b\cos(2\pi m/q)}\cos(m\varphi).
\end{equation}
Since $c_n=c_{-n}$, it is enough to consider $0\le n\le q/2$. So the convolution condition follows from
\begin{equation}\label{row:Gpos}
 \mathcal G(\varphi)>0\qquad(0\le\varphi\le\pi).
\end{equation}

\paragraph{The parameters.} Put
\begin{equation}\label{row:par}
 \lambda=\frac Kq,\qquad\beta=\frac bq,\qquad h=2\pi\lambda,\qquad\tau=\frac\beta\lambda=\frac bK,\qquad A=\tau h^2=4\pi^2\lambda\beta .
\end{equation}
Since $q/8\le N\le(q+7)/8$ and $q\ge6000$,
\begin{equation}\label{row:balls}
 \lambda\in\Bigl[\frac{8/65}{1+7/6000},\ \frac8{65}\Bigr],\qquad
 \beta\in\Bigl[\frac1{8\log2},\ \frac1{8\log2}+\frac1{6000}\Bigl(\frac7{8\log2}+\frac35\Bigr)\Bigr].
\end{equation}
These two short intervals are the only trace of $q$ and $N$ in the inequalities below, apart from $K$ itself, for which
\begin{equation}\label{row:Kmin}
 K=q\lambda\ \ge\ K_{\min}:=6000\cdot\frac{8/65}{1+7/6000}=737.6\ldots
\end{equation}
On \eqref{row:balls} one has $0.8752<A<0.8778$ and $h<0.7734$. Finally let $M=\lfloor q/2\rfloor$, $L=M+\frac12$ and $v_L=L/K$; then $L/q\in[\frac12,\frac12+\frac1{12000}]$ and $4.06<v_L<4.07$.

\paragraph{The saddle point.} Consider the function
\begin{equation}\label{row:F}
 F(\nu,\theta)=\exp\Bigl(K\cos\theta-b\cos\frac{2\pi\nu}q+i\nu(\varphi-\theta)\Bigr),
\end{equation}
which is entire in $(\nu,\theta)\in\mathbb C^2$. For integers $m$, $\int_{-\pi}^{\pi}F(m,\theta)\,d\theta=2\pi I_m(K)e^{-b\cos(2\pi m/q)}e^{im\varphi}$, so $2\pi\mathcal G(\varphi)$ is the real part of $\sum_m\int_{-\pi}^\pi F(m,\theta)\,d\theta$. The exponent has a critical point at a real angle $\theta=x_0$ and an imaginary $\nu=iK\sin x_0$, provided that
\begin{equation}\label{row:x0}
 \varphi=x_0-\tau h\sinh(h\sin x_0).
\end{equation}
The right side is $0$ at $x_0=0$ and $\pi$ at $x_0=\pi$, and its derivative with respect to $x_0$ is $1-A\cos x_0\cosh(h\sin x_0)$, because $\tau h^2=A$. This is positive on $[0,\pi]$ for the parameters \eqref{row:balls}, as is shown in Appendix~\ref{row:app-exponent}. So the right side increases strictly from $0$ to $\pi$, and every $\varphi\in[0,\pi]$ has the form \eqref{row:x0} for exactly one $x_0\in[0,\pi]$. We use $x_0$, instead of $\varphi$, as the parameter. The same positive number will appear in the determinant of the quadratic part of the exponent, and so in the main term \eqref{row:main}.
The method of steepest descent is classical; Debye \cite{Deb09} worked it out for Bessel functions and named Riemann for the principle. For the function $I_n$ it is carried out by Fr\"ohlich and Spencer \cite[Appendix~B]{FS81}, who shift the angle in the integral for $I_n(\beta)$ by $i\operatorname{asinh}(n/\beta)$; the shift $\eta$ of $\theta$ below is of this form. We write
\begin{equation}\label{row:abbr}
 c=\cos x_0,\quad s=\sin x_0,\quad C=\cosh(hs),\quad S=\sinh(hs),\quad D=\tau hS,\quad\text{so that }\varphi=x_0-D .
\end{equation}

\paragraph{The exact identity.} The surface is described by two shifts. The variable $\nu$ is moved by the imaginary amount
\begin{equation}\label{row:sigma}
 \sigma(x)=K\psi(x-x_0),\qquad\psi(u)=\max\bigl(-\tfrac{13}{10},\min(\tfrac{13}{10},\,s-\tfrac u2)\bigr),
\end{equation}
which equals $Ks$ at $x=x_0$, decreases with slope $K/2$, and is constant for $x$ far to the left and to the right. The variable $\theta$ is moved by $-i\eta(t)$ with $\eta(t)=\operatorname{asinh}(t/K)$; we write $\eta_L=\eta(L)$. The slope $\frac12$ and the cut-off $\frac{13}{10}$ are choices for which the estimates below hold. For $-\frac{13}{10}K<y<\frac{13}{10}K$ let $\xi(y)$ be the point with $\sigma(\xi(y))=y$.

That a sum over integers can be written by the residue theorem as an integral over two lines, one on each side of the real axis, is well known from the analysis of the trapezoidal rule; see Trefethen and Weideman \cite[proof of Theorem~5.1]{TW14}, who trace the idea at least in part to Cauchy. Here a sum over integers $m$ becomes an integral over $\nu$ at the price of integrating $\theta$ over a half-line: since $F(\nu,\theta-2\pi)=e^{2\pi i\nu}F(\nu,\theta)$, for complex $\zeta$
\begin{align}\label{row:half}
 J_+(\nu,\zeta)&:=\frac{1}{1-e^{2\pi i\nu}}\int_{\zeta-2\pi}^{\zeta}F(\nu,\theta)\,d\theta=\int_{-\infty}^{\zeta}F(\nu,\theta)\,d\theta&&(\operatorname{Im}\nu>0),\\
 J_-(\nu,\zeta)&:=\frac{1}{1-e^{-2\pi i\nu}}\int_{\zeta}^{\zeta+2\pi}F(\nu,\theta)\,d\theta=\int_{\zeta}^{\infty}F(\nu,\theta)\,d\theta&&(\operatorname{Im}\nu<0),\notag
\end{align}
the paths being horizontal. The first expressions make sense for every $\nu\notin\Z$.

\begin{proposition}[The exact identity]\label{row:identity}
With the notation above,
\begin{equation}\label{row:id}
 \sum_{|m|\le M}\int_{-\pi}^{\pi}F(m,\theta)\,d\theta=\mathcal I+\mathcal E_--\mathcal E_+ ,
\end{equation}
where
\[
 \mathcal I=\int_{-L}^{L}dt\int_{\R}dx\;F\bigl(t+i\sigma(x),\,x-i\eta(t)\bigr)\bigl(1-\eta'(t)\sigma'(x)\bigr)
\]
and
\[
 \mathcal E_\pm=i\int_0^{\frac{13}{10}K}J_+\bigl(\pm L+iy,\ \xi(y)\mp i\eta_L\bigr)dy-i\int_{-\frac{13}{10}K}^0J_-\bigl(\pm L+iy,\ \xi(y)\mp i\eta_L\bigr)dy .
\]
Consequently
\begin{equation}\label{row:id2}
 2\pi\mathcal G(\varphi)=\operatorname{Re}\bigl(\mathcal I+\mathcal E_--\mathcal E_+\bigr)+2\pi\sum_{|m|>M}I_m(K)\,e^{-b\cos(2\pi m/q)}\cos(m\varphi).
\end{equation}
\steps{}
\end{proposition}

The proof is in Appendix~\ref{row:app-identity}. The integral $\mathcal I$ carries the main term, the \emph{end terms} $\mathcal E_\pm$ come from cutting the sum at $|m|=M$, and the last sum is the \emph{tail}.

\paragraph{The main term.} Put $x=x_0+u$ and $t=Kv$, and let $e^{E_0}$ be the value of $F$ at the critical point, with $E_0=K(c-\tau C+sD)$. Then
\begin{equation}\label{row:I}
 \mathcal I=K\,e^{E_0}\int_{|v|\le v_L}dv\int_\R du\;e^{KH(u,v)}\,\mathcal J(u,v),
\end{equation}
where $\mathcal J=1+\frac1{2\sqrt{1+v^2}}$ if $|s-\frac u2|<\frac{13}{10}$, and $\mathcal J=1$ if $|s-\frac u2|>\frac{13}{10}$; so $1\le\mathcal J\le\frac32$. The real part of $H$ is explicit: $\operatorname{Re}H(u,v)=\mathcal R(x_0;u,v,\psi(u))$ with
\begin{equation}\label{row:R}
\begin{aligned}
 \mathcal R(x_0;u,v,\varsigma)={}&\cos(x_0+u)\sqrt{1+v^2}-c-v\operatorname{asinh}v+\varsigma u\\
 &+(\varsigma-s)D+\tau C-\tau\cosh(h\varsigma)\cos(hv).
\end{aligned}
\end{equation}
At the origin $H$ vanishes to second order. Its quadratic part is
\begin{equation}\label{row:Q}
 Q(u,v)=-d_uu^2-d_vv^2+i\,e\,uv,\qquad
 d_u=\frac c2+\frac{AC}8+\frac12,\quad d_v=1-\frac{c+AC}2,\quad e=c-\frac{AC}2-\frac12,
\end{equation}
and since $4d_ud_v+e^2=\frac94(1-AcC)$, the Gaussian integral is
\begin{equation}\label{row:main}
 \frac32K\int_{\R^2}e^{KQ}\,du\,dv=\frac{2\pi}{\sqrt{1-AcC}}=:\mathrm{Main}(x_0).
\end{equation}
This is positive, and it does not depend on $K$. The condition $AcC<1$ behind it is the condition $A<1$ of the rough picture above: at $x_0=0$ it reads $A<1$.

\subsection{The four inequalities}\label{row:sub-four}

What remains is to show that everything except the main term adds up to less than $\mathrm{Main}(x_0)$, after division by $e^{E_0}$. This rests on four explicit inequalities. Each is an inequality between elementary functions of $x_0\in[0,\pi]$, of $\lambda$ and $\beta$ in the intervals \eqref{row:balls}, of $v_L\in[\frac12,\frac12+\frac1{12000}]/\lambda$ and, in the first three, of at most two further real variables. All four are certified in ball arithmetic. Let $\mathcal B=\{|u|\le\frac25,\ |v|\le\frac12\}$ be the \emph{near box}.

\begin{proposition}[The four inequalities]\label{row:four}
For all $x_0\in[0,\pi]$ and all $\lambda$, $\beta$, $v_L$ as just described:
\begin{enumerate}
\item[\textup{(1)}] \textup{(The near inequality.)} On $\mathcal B$, with the step function $\mu$ of Table~\ref{row:tab-mu}, whose values lie between $0.57$ and $0.86$,
\begin{equation}\label{row:near}
 \operatorname{Re}H(u,v)\le-\mu(x_0)\bigl(d_uu^2+d_vv^2\bigr).
\end{equation}
\item[\textup{(2)}] \textup{(The far inequality.)}
\begin{equation}\label{row:far}
\begin{aligned}
 \operatorname{Re}H&\le-0.013&&\text{on }\{|u|\le\tfrac35,\ |v|\le\tfrac7{10}\}\setminus\mathcal B,\\
 \operatorname{Re}H&\le-0.019&&\text{on }\{|u|\le8,\ |v|\le v_L\}\setminus\{|u|\le\tfrac35,\ |v|\le\tfrac7{10}\}.
\end{aligned}
\end{equation}
\item[\textup{(3)}] \textup{(The end inequality.)} For $0<\varsigma<\frac{13}{10}$,
\begin{equation}\label{row:end}
\begin{aligned}
 \mathcal R(x_0;u,v_L,\varsigma)&\le-0.4&&\text{if }2(s-\varsigma)-2\pi\le u\le2(s-\varsigma),\\
 \mathcal R(x_0;u,v_L,-\varsigma)&\le-0.4&&\text{if }2(s+\varsigma)\le u\le2(s+\varsigma)+2\pi,
\end{aligned}
\end{equation}
and
\begin{equation}\label{row:tail}
 \sqrt{1+v_L^2}-v_L\operatorname{asinh}v_L-c-sD+\tau C+\tau\le-0.4 .
\end{equation}
\item[\textup{(4)}] \textup{(The total error.)} The sum $\mathrm{Err}(x_0)$ of the seven error terms \eqref{row:err}, evaluated at $K=K_{\min}$, satisfies
\begin{equation}\label{row:total}
 \mathrm{Err}(x_0)\le0.441\,\mathrm{Main}(x_0).
\end{equation}
\end{enumerate}
\steps{}
\end{proposition}

The near inequality says that close to the saddle the integrand is bounded by a slightly flattened Gaussian; it lets us compare $e^{KH}$ with $e^{KQ}$. The far inequality says that the rest of the surface is exponentially negligible, the end inequality that cutting the sum at $|m|=M$ is harmless. How the four statements are brought into a form that a finite computation can check is described in Appendix~\ref{row:app-checks}.

\begin{proposition}[Large $q$]\label{row:large}
Let $q\ge6000$, and let $N$, $b$, $K_1$ be as in \eqref{row:choice}. Then for every $\varphi\in[0,\pi]$, with $x_0$ as in \eqref{row:x0},
\[
 2\pi\mathcal G(\varphi)\ \ge\ (1-0.441)\,e^{E_0}\,\mathrm{Main}(x_0)>0 ,
\]
and the convolution condition \eqref{row:conv} holds for $(q,K_1,0;e^{b\cos\varphi})$, with $c_n>0$ for all $n$.
\steps{}
\end{proposition}

\paragraph{Why one value of $K$ suffices.} The parameters $x_0$, $\lambda$, $\beta$ and $v_L$ range over compact sets that do not depend on $q$. Beyond them $q$ enters the estimates only through the factor $K$ in the exponents and in front of the integrals. The main term is independent of $K$. Each of the seven error terms is a sum of negative powers of $K$, or a decreasing exponential in $K$, or $K$ times a decreasing exponential, and is decreasing for $K\ge1/0.013=76.9\ldots$. So the total error at any $K\ge K_{\min}$ is at most its value at $K_{\min}$, and \eqref{row:total} covers all $q\ge6000$. The proof of Proposition~\ref{row:large}, with the seven bounds, is in Appendix~\ref{row:app-sum}.

\paragraph{The case $q=6000$ in numbers.} Here $N=750$, $b=1082.62\ldots$, $K_1=738.46\ldots$, and $NK_1=q^2/65=553846.1\ldots$. The curvature number is $A=0.8767\ldots$, so at $x_0=0$ the main term is $2\pi/\sqrt{1-A}=17.89\ldots$. The estimate allows an error of $44.1\%$ of the main term.

\subsection{The remaining values of \texorpdfstring{$q$}{q}, and the proof of the theorem}\label{row:sub-finite}

For a given $q$ the convolution condition is a finite list of inequalities between explicit numbers, so nothing but a computation is needed. Most of the numbers $c_n$ are much smaller than the terms of the sums that define them, and the precision has to grow with $q$.

\begin{proposition}[Certified computations for $q\le5999$]\label{row:finite}
\textup{(a)} For every $q$ with $63\le q\le5999$ and the choice \eqref{row:choice}, all $c_n$, $0\le n\le q/2$, are certified to be non-negative in ball arithmetic with a working precision of $\lfloor 13q/10\rfloor+200$ bits.

\textup{(b)} For every $q$ with $12\le q\le62$ and the data of Tables~\ref{row:tab-rows} and~\ref{row:tab-harm}, read as exact decimals, all $c_n$, $0\le n\le q/2$, are certified to be non-negative in ball arithmetic, and so is $I_1(b)/I_0(b)-2^{-1/(2N)}$.
\steps{}
\end{proposition}

\begin{proof}
Both parts are finite computations. They are described in Appendix~\ref{row:app-finite}.
\steps{}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:row}]
(a) For $q\ge63$ we have $N=\lceil q/8\rceil\ge8$, so the second-difference condition is Lemma~\ref{lem:secdiff}. The convolution condition is Proposition~\ref{row:large} for $q\ge6000$ and Proposition~\ref{row:finite}(a) for $63\le q\le5999$; it is enough to know $c_n$ for $0\le n\le q/2$, because $c_n=c_{-n}$. Clearly $NK_1=q^2/65$.

(b) The convolution condition is Proposition~\ref{row:finite}(b). The same proposition gives \eqref{row:slope}, and by Lemma~\ref{lem:secdiff}(a) this is the second-difference condition. The last column of Table~\ref{row:tab-rows} contains upper bounds for $q^2/(NK_1)$. The largest entry is $59.4993$, at $q=12$, where $NK_1=2.4202$ and $q^2/(NK_1)=59.49921\ldots$.
\steps{}
\end{proof}
\space%
\section{From comparison data to the absence of a magnetisation}\label{br:sec}

This section turns a row, that is, a solution of the two conditions of Theorem~\ref{thm:row}, into a statement about the clock model:
up to the coupling $NK_1$ no Gibbs state is magnetised. The idea, a bound by the mean size of one integer-valued height in a growing volume, is explained in Section~\ref{sec:overview}. The
difficulty is a mismatch between the tools. The comparison lemmas that we use are stated in \cite{Q11} for a class of reference
functions that does not contain $e^{b\cos\varphi}$, so we approximate this function by members of the class and pass to the limit in a
finite volume.

\paragraph{What is taken from earlier work, and what changes.}
The scheme is that of the preprint \cite{Q11}, which goes back to \cite{Q17}; what is taken from these preprints and from \cite{Convex} is collected in Section~\ref{br:sub-proof}. In \cite{Q11} every edge of the triangular lattice carries one copy of the clock weight. For each $q$ from $11$
to $30$ a reference with a Villain factor, a Bessel factor and one or two Poisson factors is chosen, together with harmonics, such that one
copy of its height potential has second differences at most $\log 2$. Here two things are different.
\begin{itemize}
\item Every edge is replaced by $N$ parallel edges, and the comparison is made on each of them. The posted comparison lemma allows
  parallel edges \cite[Lemma~3.7]{Q11}; for earlier uses of parallel edges see Section~\ref{row:sec} after Definition~\ref{row:def}. The heights then have
  $N$ copies of the potential, and the bound $\log 2$ is asked of their sum.
\item The reference is the plain Bessel weight $e^{b\cos\varphi}$, with one parameter $b$ for each $q$. For $q\ge63$ no harmonics are needed
  either; the rows for $12\le q\le62$ still use them.
\end{itemize}

\subsection{Setting}

We use the objects of \cite[Section~3]{Q11}. The clock weight $W_{K,a}$ with harmonics $a_j\ge0$, its transform $\widehat W_{K,a}$, the reference $e^{b\cos\varphi}$ with $b>0$, its Fourier coefficients $I_k(b)$ and the Bessel potential $V_b$
are those of Section~\ref{row:sub-rows}. The pure clock model is the case $a=0$. As noted there, $e^{b\cos\varphi}$ is a reference in the sense of \cite[Definition~4.1]{Q17}, whatever $b>0$ is.

The triangular lattice $T$ has the vertex set $\Z^2$, and $x$ is adjacent to $x\pm(1,0)$, $x\pm(0,1)$ and $x\pm(1,-1)$; it is $\Z^2$ with one
diagonal added in every unit square. For a finite set $D$ of vertices of $T$ and a potential $V$, that is, an even convex function
$V:\Z\to[0,\infty)$ with $V(0)=0$, $V(1)>0$ and $\sum_ke^{-V(k)}<\infty$, let $\E_D^{V}$ be the mean of the law of the height functions
$h:\Z^2\to\Z$ with $h=0$ off $D$ and weight $\prod_{xy}e^{-V(h(x)-h(y))}$, the product running over the edges $xy$ of $T$ with at least one
end in $D$. This is \cite[Definition~3.1(a),~(b)]{Q11}.

Finally, for an integer $l$ let $m^{(l)}(K)=\langle\cos(l\theta_0)\rangle^0$ be the magnetisation of the pure model on $\Z^2$ in the $l$-th
harmonic, where $\langle\,\cdot\,\rangle^0$ is the state with boundary condition $0$. For $l=1$ this is $m(K)$. The harmonics $l\in q\Z$ are trivial, because
$e^{il\theta_x}=1$ for them.

\subsection{The criterion}

\begin{proposition}[From a row to the absence of a magnetisation]\label{prop:bridge}
Let $q\ge3$ and $N\ge1$ be integers, let $K_1>0$, $b>0$, and let $a_j\ge0$ for $2\le j\le q/2$. Suppose that
\begin{enumerate}
\item[\textup{(i)}] the convolution condition of \cite[Definition~4.1(c)]{Q17} holds for $(q,K_1,a;e^{b\cos\varphi})$, that is,
\begin{equation}\label{br:eq:conv}
  \sum_{k\in\Z_q}\widehat W_{K_1,a}(k)\,e^{-b\cos(2\pi k/q)}\cos\frac{2\pi nk}{q}\ \ge\ 0\qquad\text{for every }n\in\Z_q ;
\end{equation}
\item[\textup{(ii)}] $N\bigl(V_b(k+1)-2V_b(k)+V_b(k-1)\bigr)\le\log2$ for every integer $k\ge0$.
\end{enumerate}
Let $0<K\le NK_1$. Then for every Gibbs state $\mu$ of the pure $q$-state clock model on $\Z^2$ at the coupling $K$, every site $x$ and every
integer $l\notin q\Z$,
\[
  \mu\bigl(e^{il\theta_x}\bigr)=0 .
\]
Equivalently, every one-site marginal of $\mu$ is the uniform law on $\Z_q$.
\end{proposition}
\steps{}

Condition \eqref{br:eq:conv} has the form of \cite[(3.5)]{Q11}, but there the reference is taken from a smaller class. By
\cite[Lemma~4.7]{Q17} it says that the weight $W_{K_1,a}$ is a mixture of shifted copies of one weight, whose values are the sums of the $I_m(b)$ over the
residue classes modulo $q$. It is needed at the coupling $K_1$ only. The smaller couplings in the conclusion are reached because the
magnetisation is monotone in the coupling, not because the condition is.

The two hypotheses pull in opposite directions, as was said in Section~\ref{sec:overview}: (ii) wants a large $b$ and (i) a small one. A larger $N$ makes (ii) harder and multiplies the coupling that is reached.

\subsection{The two approximation lemmas}

The class of references for which \cite{Q11} states its comparison lemmas consists of the functions
\begin{equation}\label{br:eq:class}
  R(\varphi)=v_\beta(\varphi)\,e^{x\cos\varphi}\prod_{i=1}^{p}P_{s_i}(\varphi),\qquad \beta>0,\ x>0,\ p\in\{1,2\},\ 0<s_i<1 ,
\end{equation}
where $v_\beta(\varphi)=\sum_ke^{-k^2/(2\beta)}\cos k\varphi$ is the Villain factor and $P_s(\varphi)=\sum_ks^{|k|}\cos k\varphi$ is the Poisson kernel
\cite[Definition~3.1(c)]{Q11}. The coefficients of such a function are at least a positive multiple of $s_1^{|k|}$, whereas $I_k(b)$ decays faster than every geometric
sequence; so $e^{b\cos\varphi}$ is not in the class. But both the Villain factor and the Poisson factor tend to $1$ as their parameters tend to $0$. The following lemma uses this. The point that needs an argument is that the convolution
condition is not lost, although \eqref{br:eq:conv} may hold with equality for some $n$: we lower $b$ a little, and this makes every inequality strict.

\begin{lemma}[References close to the Bessel weight]\label{br:lem:approx}
Assume the hypotheses of Proposition~\ref{prop:bridge} on $q$, $K_1$, $a$ and $b$, including \textup{(i)}. There are references $R_n$, $n\ge1$, of the class
\eqref{br:eq:class}, with Fourier coefficients $r_n(k)$, such that
\begin{enumerate}
\item[\textup{(a)}] the convolution condition \cite[(3.5)]{Q11} holds for $(q,K_1,a;R_n)$, for every $n$;
\item[\textup{(b)}] $r_n(k)\to I_k(b)$ as $n\to\infty$, for every $k\in\Z$;
\item[\textup{(c)}] $r_n(0)\ge1$ and $0<r_n(k)\le C\,2^{-|k|}$ for all $n\ge1$ and $k\in\Z$, with $C=4e^{5b/4}$.
\end{enumerate}
\end{lemma}
\steps{}

The second lemma says that in a finite volume the height laws converge along this sequence. Here a graph may have parallel edges.

\begin{lemma}[Convergence of the height laws]\label{br:lem:limit}
Let $\Gamma=(\mathcal V,\mathcal E)$ be a finite connected graph without loops, parallel edges allowed, and let $g$ be a vertex of $\Gamma$. Let positive even
functions $r_n$, $n\ge1$, and $r$ on $\Z$ satisfy $r_n(k)\to r(k)$ for every $k$, $r_n(0)\ge1$, and $r_n(k)\le C2^{-|k|}$ with a constant $C\ge1$ that does
not depend on $n$. Let $\E_n$ and $\E_\infty$ be the means of the laws on $\{h:\mathcal V\to\Z,\ h(g)=0\}$ with the weights
\[
  \prod_{e=xy\in\mathcal E}r_n(h(x)-h(y))\qquad\text{and}\qquad\prod_{e=xy\in\mathcal E}r(h(x)-h(y)) .
\]
These laws are well defined, and $\E_n[F]\to\E_\infty[F]$ for every bounded function $F$.
\end{lemma}
\steps{}

The proofs of both lemmas are in Appendix~\ref{br:app}. The first is a computation with Fourier coefficients, the second is dominated convergence, with a
spanning tree of $\Gamma$ supplying the summable bound.

\subsection{Proof of Proposition~\ref{prop:bridge}}\label{br:sub-proof}

The proof follows the magnetisation through the stages of Table~\ref{br:tab:stages}. Each stage rewrites the quantity of the line above or
bounds it from above. All stages down to the bound for one height take place in a finite volume $D$, which is arbitrary. The left end of the chain does not
depend on $D$; at the end we choose $D$ so that the right end is small.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{7.1cm}>{\raggedright\arraybackslash}p{4.1cm}@{}}
\toprule
stage & what it does & taken from \\
\midrule
adding diagonal bonds & passes from $\Z^2$ to $D\subset T$, and from $(K,0)$ to $(NK_1,Na)$ & \cite[Lemma~3.5]{Q11}\\
contracting the outside & turns the boundary condition into one vertex $g$ & \cite[Lemma~3.6(a)]{Q11}\\
$N$ parallel copies & replaces an edge of weight $(W_{K_1,a})^N$ by $N$ edges of weight $W_{K_1,a}$ & identity \eqref{br:eq:power}\\
changing the weight & passes from $W_{K_1,a}$ to the approximating references; uses (i) & Lemma~\ref{br:lem:approx}, \cite[Lemma~3.7]{Q11}\\
from spins to heights & bounds the spin model by one integer height & \cite[Lemmas~3.8,~3.9]{Q11}\\
removing the approximation & gives heights with the potential $NV_b$ & Lemma~\ref{br:lem:limit}\\
one height & bounds a characteristic function by a mean absolute height & \cite[Lemma~3.10]{Q11}\\
delocalisation & makes this mean as large as we like; uses (ii) & \cite[Theorem~1.1]{Convex}\\
every Gibbs state & passes from boundary condition $0$ to all states & \cite[Cor.~4.19($\mathrm{a}'$)]{Q17}\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Proposition~\ref{prop:bridge}.}
\label{br:tab:stages}
\end{table}

The framed box collects the statements about heights and about general Gibbs states that the proof takes from the earlier preprints \cite{Q11,Convex,Q17}, with their hypotheses. Statement (A) is what
gives \eqref{br:eq:heightsn}. In addition the proof uses Lemmas~3.5, 3.6 and~3.10 of \cite{Q11}, on adding bonds, on contracting the outside of $D$ and on one height.

\begin{figure}[!htb]
\centering
\fbox{\begin{minipage}{0.95\textwidth}\small
\textbf{(A) Comparison on a finite multigraph} \cite[Lemmas~3.7, 3.8 and~3.9]{Q11}. Let $q\ge3$, $K_1>0$ and $a_j\ge0$ for $2\le j\le q/2$. Let $R$ be a function of the class \eqref{br:eq:class}, with
Fourier coefficients $r(k)$, and let $U(d)=\sum_{m\equiv d\,(\mathrm{mod}\ q)}r(m)$. Suppose that the convolution condition \cite[(3.5)]{Q11} holds for $(q,K_1,a;R)$. Let $\Gamma$ be a finite connected graph without loops;
parallel edges are allowed, and $\Gamma$ need not be planar. Let $o\ne g$ be vertices of $\Gamma$ and $l$ an integer. Then
\[
  \langle\cos(l(\theta_o-\theta_g))\rangle_{\Gamma,W_{K_1,a}}\ \le\ \langle\cos(l(\theta_o-\theta_g))\rangle_{\Gamma,U}\ \le\ \E\Bigl[\cos\frac{2\pi l\,h(o)}q\Bigr],
\]
where $\E$ is the mean for the law on the functions $h$ from the vertices of $\Gamma$ to $\Z$ with $h(g)=0$ whose weight is the product of $r(h(x)-h(y))$ over all edges $xy$ of $\Gamma$, each of several parallel edges giving its own factor.

\smallskip
\textbf{(B) Delocalisation on the triangular lattice} \cite[Theorem~1.1]{Convex}. Let $V:\Z\to[0,\infty)$ be even and convex with $V(0)=0$, $V(1)>0$, $\sum_ke^{-V(k)}<\infty$ and $V(k+1)-2V(k)+V(k-1)\le\log2$ for every
$k\ge0$. Then $\sup_D\E_D^V|h(x)|=\infty$ for every vertex $x$ of $T$, the supremum over all finite sets $D$ of vertices. Here $T$ has simple edges, and no size of $D$ is given at which a certain value is reached.

\smallskip
\textbf{(C) All Gibbs states} \cite[Corollary~4.19($\mathrm a'$)]{Q17}. For $q\ge2$, $K\ge0$, every Gibbs state $\mu$ of the pure model on $\Z^2$ at $K$, every site $x$ and every integer $l$, $|\mu(e^{il\theta_x})|\le m^{(l)}(K)$.

\smallskip
The statement numbers are those of the versions named in the list of references.
\end{minipage}}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:bridge}]
Fix $0<K\le NK_1$, an integer $l\notin q\Z$ and a finite set $D\subset\Z^2$ with $0\in D$, and put $\gamma=2\pi l/q$ and $W=W_{K_1,a}$.

\emph{Adding diagonal bonds and contracting the outside.} The exponent of $W_{K,a}$ is linear in $(K,a)$. Hence
\begin{equation}\label{br:eq:power}
  W_{NK_1,Na}(d)=W_{K_1,a}(d)^N\qquad(d\in\Z_q).
\end{equation}
We apply \cite[Lemma~3.5]{Q11} with the larger coupling $NK_1$, the harmonics $Na_j\ge0$ and the smaller coupling $K$. It gives
\[
  0\le m^{(l)}(K)\le\langle\cos(l\theta_0)\rangle^0_{D,T,W^N},
\]
where on the right the weight $W^N$ sits on the edges of $T$ that meet $D$, and the spins off $D$ are $0$. This is the step that passes from the coupling $K$ on $\Z^2$ to the coupling $NK_1$ with harmonics on the triangular lattice $T$.
Let $\Gamma_D$ be the graph with the vertex set $D\cup\{g\}$ and one edge for every edge of $T$ that
meets $D$, where an end off $D$ is replaced by $g$. By \cite[Lemma~3.6]{Q11} it is finite and connected and has no loops, and
\[
  \langle\cos(l\theta_0)\rangle^0_{D,T,W^N}=\langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D,W^N},
\]
since $W^N$ is an even positive function on $\Z_q$. On the right all spins of $\Gamma_D$ are free.

\emph{Parallel copies.} Let $\Gamma_D^N$ be the graph $\Gamma_D$ with every edge replaced by $N$ parallel edges. The spin configurations of $\Gamma_D$
with $W^N$ on every edge have the same weights as those of $\Gamma_D^N$ with $W$ on every edge. Therefore
\begin{equation}\label{br:eq:copies}
  0\le m^{(l)}(K)\le\langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D^N,W} .
\end{equation}
The graph $\Gamma_D^N$ is again finite, connected and without loops, and $0\ne g$ because $0\in D$.

\emph{Changing the weight, and from spins to heights.} Let $R_n$ and $r_n$ be as in Lemma~\ref{br:lem:approx}, and let
$U_n(d)=\sum_{m\equiv d\,(\mathrm{mod}\ q)}r_n(m)$. By part (a) of that lemma, \cite[Lemma~3.7]{Q11} applies to $(q,K_1,a;R_n)$ on the graph $\Gamma_D^N$; it
is stated for every finite graph, parallel edges allowed. So
\[
  \langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D^N,W}\le\langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D^N,U_n} .
\]
Lemmas~3.8 and~3.9 of \cite{Q11} hold for the references \eqref{br:eq:class} on every finite connected graph without loops, parallel edges allowed, with two different
vertices $o$, $g$. We take $o=0$. For the function $F_\gamma$ on a torus that is defined in \cite[(3.7)]{Q11}, they say that the right side is the quotient
of the averages of $F_\gamma$ and $F_0$ over a finite set of angles \cite[Lemma~3.8(b)]{Q11}, that this quotient is at most the quotient of the averages over the
whole torus \cite[Lemma~3.9]{Q11}, and that the latter is a mean over heights \cite[Lemma~3.8(a)]{Q11}. The result is
\begin{equation}\label{br:eq:heightsn}
  \langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D^N,U_n}\le\E_n\bigl[\cos(\gamma h(0))\bigr],
\end{equation}
where $\E_n$ is the mean for the law on $\{h:D\cup\{g\}\to\Z,\ h(g)=0\}$ whose weight is the product of $r_n(h(x)-h(y))$ over the edges of $\Gamma_D^N$.

\emph{Removing the approximation.} The left side of \eqref{br:eq:copies} and the expectation on its right do not depend on $n$. By
Lemma~\ref{br:lem:approx}(b), (c) the sequences $r_n$ and $r(k)=I_k(b)$ satisfy the hypotheses of Lemma~\ref{br:lem:limit} on the graph $\Gamma_D^N$; that $I_k(b)$ is positive and even in $k$ for $b>0$ is seen from its power series. We
let $n\to\infty$ in \eqref{br:eq:heightsn} and obtain
\[
  0\le m^{(l)}(K)\le\E_\infty\bigl[\cos(\gamma h(0))\bigr].
\]
In the limiting law the $N$ parallel edges that come from one edge $xy$ of $\Gamma_D$ join the same two heights. Together they contribute
\[
  I_{h(x)-h(y)}(b)^N=I_0(b)^N\,e^{-NV_b(h(x)-h(y))} ,
\]
and the constants $I_0(b)^N$ cancel in the normalisation. The edges of $\Gamma_D$ are the edges of $T$ that meet $D$, and $g$, where the height is $0$, stands for all
vertices off $D$, where the heights are $0$ as well. So the limiting law is the height law on $D$ with the potential $V:=NV_b$, on the simple lattice $T$:
\begin{equation}\label{br:eq:heights}
  0\le m^{(l)}(K)\le\E_D^{NV_b}\bigl[\cos(\gamma h(0))\bigr] .
\end{equation}

\emph{The function $NV_b$ is a potential.} By \cite[Lemma~3.3(i)--(iv)]{Q17} the function $k\mapsto-\log I_k(b)$ is finite, even, convex and strictly
increasing on $k\ge0$, and $\sum_kI_k(b)=e^b$. Hence $V_b$ is even and convex with $V_b(0)=0$ and $V_b(1)>0$, and $V_b\ge0$. All this passes to $NV_b$. Since
$V_b\ge0$ and $N\ge1$,
\[
  \sum_ke^{-NV_b(k)}\le\sum_ke^{-V_b(k)}=\frac{e^b}{I_0(b)}<\infty .
\]

\emph{One height.} Since $l\notin q\Z$, the number $\gamma$ is not in $2\pi\Z$. So \cite[Lemma~3.10]{Q11}, which is stated for every potential, applies to
$NV_b$. It says that $0<\E_D^{NV_b}|h(0)|<\infty$ and, together with \eqref{br:eq:heights}, that
\begin{equation}\label{br:eq:oneheight}
  0\le m^{(l)}(K)\le\frac{1}{2\,|\sin(\pi l/q)|\;\E_D^{NV_b}|h(0)|} .
\end{equation}

\emph{Delocalisation.} Condition (ii) says that every second difference of $NV_b$ at $k\ge0$ is at most $\log2$. This is the hypothesis of
\cite[Theorem~1.1]{Convex} for the potential $NV_b$, and the lattice, the finite sets and the boundary condition of that theorem are those of the law
$\E_D^{NV_b}$. Hence $\sup_D\E_D^{NV_b}|h(0)|=\infty$, the supremum over all finite sets $D$ of vertices. A set that does not contain $0$ contributes $0$ to the
supremum, so there are finite sets $D\ni0$ for which the mean is as large as we like. The number $m^{(l)}(K)$ in \eqref{br:eq:oneheight} does not depend on $D$. It
follows that $m^{(l)}(K)=0$.

\emph{Every Gibbs state.} By \cite[Corollary~4.19($\mathrm a'$)]{Q17}, $|\mu(e^{il\theta_x})|\le m^{(l)}(K)=0$ for every Gibbs state $\mu$ of the pure model at $K$ and
every site $x$.
That the state with boundary condition $0$ bounds every Gibbs state in this way goes back to Messager, Miracle-Sol\'e and Pfister \cite[Proposition~1 and Theorem~1]{MMSP78} for rotators and is contained in \cite[Corollary~3.2]{Pfi82}.
Finally, Fourier inversion on $\Z_q$ gives
\[
  \mu(n_x=d)=\frac1q\sum_{l=0}^{q-1}\mu\bigl(e^{il\theta_x}\bigr)e^{-2\pi ild/q}\qquad(d\in\Z_q),
\]
where the term $l=0$ is $\frac1q$. So the terms with $l\ne0$ all vanish if and only if the law of $n_x$ is uniform.
\end{proof}
\steps{}

\begin{remark}[Without the approximation]\label{br:rem:direct}
One can also avoid Lemmas~\ref{br:lem:approx} and~\ref{br:lem:limit}, at the price of using posted proofs in place of posted statements. The step from $W$ to the
weight built from $e^{b\cos\varphi}$ is then \cite[Lemma~4.9]{Q17}, which is stated for the wider class of references and for every finite graph. The proofs of
\cite[Lemmas~3.8 and~3.9]{Q11}, given in Appendices~B.3 and~B.4 there, need the following facts about the reference: its coefficients are positive, even and
summable, it is the sum of its absolutely convergent Fourier series, and it is bounded below by a positive constant. For $e^{b\cos\varphi}$ these facts are contained in
\cite[Lemma~4.2]{Q17}. The approximation by networks of cosine bonds in Appendix~B.4 is not needed, since $e^{b\cos\varphi}$ is a cosine bond itself, and the
pinning argument there applies directly; it uses \cite[Lemmas~E.2 and~E.5]{Q17}.
\end{remark}
\steps{}

\paragraph{A small case in numbers.}
Take $q=12$ and the row of Theorem~\ref{thm:row} with $N=2$, $b=3.496035$ and $K_1=1.2101$, so that $NK_1=2.4202$. Let $D$ consist of $(0,0)$,
$(1,0)$ and $(0,1)$, which form a triangle of $T$, let $l=1$, and let $K=0.9\,NK_1$. To four digits, the mean of $\cos\theta_0$ in $D$ with boundary condition $0$ is $0.9316$ on $\Z^2$; the
right side of \eqref{br:eq:copies} is $0.9671$; and the right side of \eqref{br:eq:heights} is $0.9700$. Here $\E_D^{NV_b}|h(0)|=0.2225$, and the bound
\eqref{br:eq:oneheight} is larger than $1$. So three sites give no information. The bound becomes useful when the mean height exceeds $1/(2\sin(\pi/12))=1.93\ldots$, and
\cite[Theorem~1.1]{Convex} guarantees that this happens in a large enough volume, without saying in which one.

\subsection{No magnetisation up to couplings of order \texorpdfstring{$q^2$}{q squared}}

The criterion and the rows together give the absence of magnetisation up to couplings of order $q^2$.

\begin{theorem}[No magnetisation]\label{thm:nomag}
Let $q\ge12$ and $0<K\le q^2/65$. Then for every Gibbs state $\mu$ of the pure $q$-state clock model on $\Z^2$ at the coupling $K$, every site $x$ and every integer
$l\notin q\Z$,
\[
  \mu\bigl(e^{il\theta_x}\bigr)=0 .
\]
For $12\le q\le62$ the same holds for $0<K\le K_{\mathrm{row}}(q)$, where $K_{\mathrm{row}}(q)=NK_1$ is the coupling of the row for $q$ in Theorem~\ref{thm:row}\textup{(b)}, and
$K_{\mathrm{row}}(q)\ge q^2/59.5$.

In particular $K_{\mathrm{mag}}(q)\ge q^2/65$ for every $q\ge12$; in terms of the temperature, no Gibbs state is magnetised for $T\ge65/q^2$.
\end{theorem}
\steps{}

\begin{proof}
Theorem~\ref{thm:row} provides, for every $q\ge12$, data $N$, $b$, $K_1$, $a$ that satisfy (i) and (ii) of Proposition~\ref{prop:bridge}. For $q\ge63$ it has $a=0$ and
$NK_1=q^2/65$. For $12\le q\le62$ it has $NK_1=K_{\mathrm{row}}(q)\ge q^2/59.5>q^2/65$. So the proposition gives the claims about $\mu$. The state
$\langle\,\cdot\,\rangle^0$ is a Gibbs state \cite[Proposition~E.4(d)]{Q17}, and the case $l=1$, $x=0$ gives $m(K)=0$ for $0<K\le q^2/65$. Hence
$K_{\mathrm{mag}}(q)=\inf\{K>0:m(K)>0\}\ge q^2/65$.
\end{proof}
\steps{}

Theorem~\ref{thm:row} gives no row for $q=11$, and the present theorem says nothing about this value. For the finitely many $q\le62$ the bound of the row can be compared with
the one in \cite{Q11}; this is done in Table~\ref{br:tab:ktop}.

The absence of a magnetisation in every Gibbs state implies that correlations tend to zero. The argument is that of \cite[Corollary~4.5]{Q11}, where it is
carried out up to the coupling $K_{\mathrm{hi}}(q)$ of that preprint. It works at every coupling up to which the magnetisation vanishes, and we state it in this form.

\begin{corollary}[Correlations tend to zero]\label{br:cor:decay}
Let $q\ge2$, let $l$ be an integer, and let $\overline K>0$ be a coupling with $m^{(l)}(\overline K)=0$. For $r\ge0$ let $\rho_r$ be the mean of $\cos(l\theta_0)$ for the pure model at the
coupling $\overline K$ in the box $\{-r,\dots,r\}^2$ with boundary condition $0$. Then $\rho_r$ decreases to $0$ as $r\to\infty$, and
\[
  \bigl|\mu\bigl(e^{il(\theta_x-\theta_y)}\bigr)\bigr|\le\rho_r
\]
for every $0<K\le\overline K$, every Gibbs state $\mu$ at $K$ and all sites $x$, $y$ with $|x-y|_\infty>r$.
More generally, $|\mu(e^{il\theta_x}F)|\le\rho_r$ for every measurable complex function $F$ of the spins outside $x+\{-r,\dots,r\}^2$ with $|F|\le1$.
\end{corollary}
\steps{}

The proof is in Appendix~\ref{br:app}. The corollary gives no rate.

\subsection{The interval of couplings with a massless phase}

We combine Theorem~\ref{thm:nomag} with the main result of \cite{Q11}. That preprint uses the following words. At the coupling $K$ the model has \emph{no
magnetisation} if $\mu(e^{i\theta_0})=0$ for every Gibbs state $\mu$. It has \emph{no exponential decay} if $\langle\cos(\theta_0-\theta_x)\rangle^0$ is not bounded by $Ce^{-c|x|}$ for
any $C,c>0$. It is in an \emph{intermediate massless phase} if both hold and, moreover,
\begin{equation}\label{br:eq:lower}
  \langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac{1}{8|x|_\infty}\qquad\text{for every }x\ne0 .
\end{equation}
So the first property concerns all Gibbs states, the second is stated for the state with boundary condition $0$, and the lower bound is for this state and for the one with free
boundary condition.

Put $\kappa=2.0582154$. Theorem~1.1 of \cite{Q11} says that \eqref{br:eq:lower} holds for every $q\ge2$ and every $K\ge\kappa$, and that for $q\ge11$ every Gibbs state at
$0<K\le K_{\mathrm{hi}}(q)$ satisfies $\mu(e^{il\theta_x})=0$ for every site $x$ and every $l\notin q\Z$. Here $K_{\mathrm{hi}}(q)$ is the number in \cite[Table~3]{Q11} for $11\le q\le30$, and
$K_{\mathrm{hi}}(q)=4.2$ for $q\ge31$. We define
\begin{equation}\label{br:eq:ktop}
  K_{\mathrm{top}}(q)=
  \begin{cases}
    K_{\mathrm{hi}}(11)=2.1808, & q=11,\\
    \max\{K_{\mathrm{hi}}(q),K_{\mathrm{row}}(q)\}, & 12\le q\le62,\\
    q^2/65, & q\ge63 .
  \end{cases}
\end{equation}

\begin{theorem}[The interval of the massless phase]\label{br:thm:window}
Let $q\ge11$. Then $\kappa<K_{\mathrm{top}}(q)$, and the following holds.
\begin{enumerate}
\item[\textup{(a)}] For $0<K\le K_{\mathrm{top}}(q)$, every Gibbs state $\mu$ at $K$, every site $x$ and every integer $l\notin q\Z$, $\mu(e^{il\theta_x})=0$. Moreover, for each such $l$
the correlations $\mu(e^{il(\theta_x-\theta_y)})$ tend to $0$ as $|x-y|_\infty\to\infty$, uniformly over $0<K\le K_{\mathrm{top}}(q)$ and over all Gibbs states at $K$.
\item[\textup{(b)}] For every $K\in[\kappa,K_{\mathrm{top}}(q)]$ the $q$-state clock model on $\Z^2$ is in an intermediate massless phase in the sense just recalled.
\item[\textup{(c)}] Let $K_{\mathrm{exp}}(q)$ be the supremum of the couplings $K$ for which $\langle\cos(\theta_0-\theta_x)\rangle^0\le Ce^{-c|x|}$ for some $C,c>0$ and all $x$. Then
\[
  K_{\mathrm{exp}}(q)\le\kappa<K_{\mathrm{top}}(q)\le K_{\mathrm{mag}}(q).
\]
\item[\textup{(d)}] $K_{\mathrm{top}}(q)\ge q^2/65$, and $K_{\mathrm{top}}(q)\ge q^2/58.46$ for $11\le q\le62$.
\end{enumerate}
\end{theorem}
\steps{}

\begin{proof}
The values of $K_{\mathrm{top}}(q)$ for $11\le q\le62$ are in Table~\ref{br:tab:ktop}. The smallest is $2.1808>\kappa$, and the largest entry in the columns $q^2/K_{\mathrm{top}}(q)$ is $58.452$, at
$q=20$. For $q\ge63$ we have $q^2/65>61>\kappa$. This gives (d) and $\kappa<K_{\mathrm{top}}(q)$.

Where $K_{\mathrm{top}}(q)=K_{\mathrm{hi}}(q)$, the statement on one-site means in (a) is \cite[Theorem~1.1(i)]{Q11}; otherwise it is Theorem~\ref{thm:nomag}. In particular
$m^{(l)}(K_{\mathrm{top}}(q))=0$ for every $l\notin q\Z$, and Corollary~\ref{br:cor:decay} with $\overline K=K_{\mathrm{top}}(q)$ gives the statement on correlations.

Let $\kappa\le K\le K_{\mathrm{top}}(q)$. By (a) there is no magnetisation, and \eqref{br:eq:lower} is \cite[Theorem~1.1(ii)]{Q11}. A function that is at least $1/(8|x|_\infty)$ is not bounded by
$Ce^{-c|x|}$. So there is no exponential decay, and (b) holds. The same remark at every $K\ge\kappa$ gives $K_{\mathrm{exp}}(q)\le\kappa$, and (a) with $l=1$ gives
$m(K)=0$ for $0<K\le K_{\mathrm{top}}(q)$, that is, $K_{\mathrm{top}}(q)\le K_{\mathrm{mag}}(q)$.
\end{proof}
\steps{}

The lower bound \eqref{br:eq:lower} and the value $\kappa$ are those of \cite{Q11}, and part~(c) with $K_{\mathrm{hi}}(q)$ in place of $K_{\mathrm{top}}(q)$ is \cite[Theorem~1.1(iii)]{Q11}; this paper changes only the upper end of the interval. For $q=11$ and for $12\le q\le19$ nothing changes, because
$K_{\mathrm{hi}}(q)$ is larger than the coupling of the row, or, for $q=11$, because Theorem~\ref{thm:row} gives no row. From $q=20$ on the row reaches further: at $q=30$ the upper end moves from $12.5917$ to $15.6052$, and at $q=31$ from $4.2$ to
$16.6920$. For large $q$ the gain is in the order of growth, $q^2/65$ in place of a constant.

Part (a) of Theorem~\ref{br:thm:window} can be put in terms of one spin and its surroundings: far away spins, whatever their values are, have almost no influence on the law of a single spin.

\begin{corollary}[One spin, given all spins outside a box]\label{br:cor:exterior}
Let $q\ge11$. For $r\ge0$ and $1\le l\le q-1$ let $\rho_r^{(l)}$ be the mean of $\cos(l\theta_0)$ for the pure model at the coupling $K_{\mathrm{top}}(q)$ in the box $\Lambda_r=\{-r,\dots,r\}^2$ with boundary condition $0$.
Let $0<K\le K_{\mathrm{top}}(q)$, let $x$ be a site, and let $p_j$, $j\in\Z_q$, be the probability of $n_x=j$ for the pure model at the coupling $K$ in $x+\Lambda_r$ with the spins outside this box fixed to an arbitrary configuration. Then
\[
  \frac12\sum_{j\in\Z_q}\Bigl|p_j-\frac1q\Bigr|\ \le\ \frac12\Bigl(\sum_{l=1}^{q-1}\bigl(\rho_r^{(l)}\bigr)^2\Bigr)^{1/2}\ \le\ \frac12\sum_{l=1}^{q-1}\rho_r^{(l)} .
\]
The right side does not depend on $K$, on $x$ or on the configuration outside the box, and for fixed $q$ it tends to $0$ as $r\to\infty$.
\end{corollary}
\steps{}

\begin{proof}
Let $\phi_l=\sum_jp_je^{2\pi ilj/q}$ for $0\le l\le q-1$, so that $\phi_0=1$. For $l\ne0$ the proof of Corollary~\ref{br:cor:decay} in Appendix~\ref{br:app}, with $\overline K=K_{\mathrm{top}}(q)$, shows that $|\phi_l|\le\rho_r^{(l)}$ for every configuration outside the box. Fourier inversion on $\Z_q$ gives
$p_j-\frac1q=\frac1q\sum_{l=1}^{q-1}\phi_le^{-2\pi ilj/q}$. By Parseval's identity $\sum_j|p_j-\frac1q|^2=\frac1q\sum_{l=1}^{q-1}|\phi_l|^2$, and the Cauchy--Schwarz inequality for the $q$ terms gives $\sum_j|p_j-\frac1q|\le(\sum_{l=1}^{q-1}|\phi_l|^2)^{1/2}$. This is the first
inequality, and the second holds because the $\rho_r^{(l)}$ are not negative \cite[Proposition~E.4(a)]{Q17}. By Theorem~\ref{br:thm:window}(a) we have $m^{(l)}(K_{\mathrm{top}}(q))=0$ for $1\le l\le q-1$. So each of the $q-1$ sequences $\rho_r^{(l)}$ tends to $0$, by Corollary~\ref{br:cor:decay}.
\end{proof}
\steps{}

If $\mu$ is a Gibbs state at $K$, the $p_j$ are the conditional probabilities of $n_x=j$ under $\mu$, given the spins outside $x+\Lambda_r$. So these conditional laws are close to the uniform law, uniformly over the Gibbs states and over the couplings in $(0,K_{\mathrm{top}}(q)]$. The corollary is about
one spin. It gives no rate, it does not say that the joint law of several spins forgets the spins far away, and it does not say that there is only one Gibbs state. At a coupling with $m(K)>0$ the conclusion is false: with the spins outside the box fixed to $0$, the mean of $\cos\theta_x$ is at least $m(K)$ for every $r$.

By~\cite{Thresholds} the vanishing of $m(K)$ alone implies that every Gibbs state at $K$ is invariant under the common rotations of all spins by multiples of $2\pi/q$; by Theorem~\ref{br:thm:window}(a) this holds for every $q\ge11$ and $0<K\le K_{\mathrm{top}}(q)$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{\qquad}rrrrr@{}}
\toprule
$q$ & $K_{\mathrm{hi}}$ & $K_{\mathrm{row}}$ & $K_{\mathrm{top}}$ & $q^2/K_{\mathrm{top}}$ & $q$ & $K_{\mathrm{hi}}$ & $K_{\mathrm{row}}$ & $K_{\mathrm{top}}$ & $q^2/K_{\mathrm{top}}$\\
\midrule
$11$ & $2.1808$ & -- & $2.1808$ & $55.485$ & $21$ & $7.3883$ & $7.5828$ & $7.5828$ & $58.158$ \\
$12$ & $2.5851$ & $2.4202$ & $2.5851$ & $55.704$ & $22$ & $7.9941$ & $8.3511$ & $8.3511$ & $57.957$ \\
$13$ & $3.0245$ & $2.8736$ & $3.0245$ & $55.878$ & $23$ & $8.5522$ & $9.1491$ & $9.1491$ & $57.820$ \\
$14$ & $3.4960$ & $3.3450$ & $3.4960$ & $56.065$ & $24$ & $9.1660$ & $9.9777$ & $9.9777$ & $57.729$ \\
$15$ & $4.0050$ & $3.8418$ & $4.0050$ & $56.180$ & $25$ & $9.7933$ & $10.8252$ & $10.8252$ & $57.736$ \\
$16$ & $4.5480$ & $4.3666$ & $4.5480$ & $56.289$ & $26$ & $10.4597$ & $11.6829$ & $11.6829$ & $57.863$ \\
$17$ & $5.1260$ & $4.9160$ & $5.1260$ & $56.380$ & $27$ & $11.0750$ & $12.5625$ & $12.5625$ & $58.030$ \\
$18$ & $5.7380$ & $5.4958$ & $5.7380$ & $56.466$ & $28$ & $11.6696$ & $13.4968$ & $13.4968$ & $58.088$ \\
$19$ & $6.3099$ & $6.1347$ & $6.3099$ & $57.212$ & $29$ & $12.3092$ & $14.5356$ & $14.5356$ & $57.858$ \\
$20$ & $6.7899$ & $6.8433$ & $6.8433$ & $58.452$ & $30$ & $12.5917$ & $15.6052$ & $15.6052$ & $57.674$ \\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}rrr@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
$q$ & $K_{\mathrm{top}}$ & $q^2/K_{\mathrm{top}}$ & $q$ & $K_{\mathrm{top}}$ & $q^2/K_{\mathrm{top}}$ & $q$ & $K_{\mathrm{top}}$ & $q^2/K_{\mathrm{top}}$\\
\midrule
$31$ & $16.6920$ & $57.573$ & $42$ & $30.6765$ & $57.504$ & $53$ & $48.8442$ & $57.510$ \\
$32$ & $17.7916$ & $57.556$ & $43$ & $32.1495$ & $57.513$ & $54$ & $50.6940$ & $57.522$ \\
$33$ & $18.9200$ & $57.559$ & $44$ & $33.6515$ & $57.531$ & $55$ & $52.5918$ & $57.519$ \\
$34$ & $20.0764$ & $57.581$ & $45$ & $35.1795$ & $57.562$ & $56$ & $54.5062$ & $57.535$ \\
$35$ & $21.2604$ & $57.619$ & $46$ & $36.7390$ & $57.596$ & $57$ & $56.4851$ & $57.520$ \\
$36$ & $22.4644$ & $57.692$ & $47$ & $38.3718$ & $57.569$ & $58$ & $58.4731$ & $57.531$ \\
$37$ & $23.7285$ & $57.695$ & $48$ & $40.0518$ & $57.526$ & $59$ & $60.1744$ & $57.849$ \\
$38$ & $25.0595$ & $57.623$ & $49$ & $41.7522$ & $57.506$ & $60$ & $62.3272$ & $57.760$ \\
$39$ & $26.4190$ & $57.573$ & $50$ & $43.4880$ & $57.488$ & $61$ & $64.7514$ & $57.466$ \\
$40$ & $27.8090$ & $57.536$ & $51$ & $45.2544$ & $57.476$ & $62$ & $66.8892$ & $57.469$ \\
$41$ & $29.2295$ & $57.511$ & $52$ & $47.0430$ & $57.480$ & & & \\
\bottomrule
\end{tabular}
\caption{The upper end $K_{\mathrm{top}}(q)$ of the interval of Theorem~\ref{br:thm:window} for $11\le q\le62$. Above: $K_{\mathrm{hi}}$ is the value of \cite[Table~3]{Q11}, $K_{\mathrm{row}}=NK_1$ the coupling
of the row for $q$ in Theorem~\ref{thm:row}, and $K_{\mathrm{top}}$ the larger one. Below: for $31\le q\le62$, $K_{\mathrm{hi}}=4.2$ and $K_{\mathrm{top}}=K_{\mathrm{row}}$. The numbers $K_{\mathrm{row}}$ are exact decimals, and the
numbers $q^2/K_{\mathrm{top}}$ are rounded up.}
\label{br:tab:ktop}
\end{table}
\space%
\section{The nearest printed results}\label{sec:literature}

Table~\ref{tab:nearest} sets the statements closest to Theorem~\ref{thm:main} beside it, as we read them at the places named. We write $q$ for the number of states in every row, whatever letter the source uses.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.41\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}@{}}
\caption{The statements nearest to Theorem~\ref{thm:main}.}\label{tab:nearest}\\
\toprule
where printed & statement & relation to this paper\\
\midrule
\endfirsthead
\toprule
where printed & statement & relation to this paper\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Order at low temperature}}\\[2pt]
Patrascioiu, Richard, Seiler \cite[(12)]{PRS90} & long-range order for $K>K_c^{\mathrm I}/\sin^2(\pi/q)$, even $q$, with $K_c^{\mathrm I}=1/\TI$ & stronger than part~(a) for every even $q\ge6$; nothing for odd $q$\\[3pt]
Armend\'ariz, Ferrari, Soprano-Loto \cite[Thm.~1.1, (42), (60)]{AFS15} & at least $q$ Gibbs states for every $q\ge2$, under a condition whose range of $q^2T$ tends to $14.16\ldots$ for large $q$, by our evaluation; in closed form for $K>\ln(q+2)/(1-\cos(2\pi/q))$ (undiluted case) & source of the representation, of $\gamma$ and of the injection lemma; 
for $q\ge5$ part~(a) reaches higher temperatures, and for large $q$ Corollary~\ref{ord:cor:limit} has $19.4466\ldots$ in place of $14.16\ldots$\\[3pt]
Fr\"ohlich, Spencer \cite[Sect.~7.1, Remark~2]{FS81} & the symmetry is broken at large $K$, by ``a standard Peierls argument'' & no constant\\[3pt]
van Enter, K\"ulske, Opoku \cite{vEKO11} & $q$ ordered phases at fixed $q$ and very low temperatures, $\beta\ge O(q^2)$, said to follow ``directly from a Pirogov-Sinai argument'' & no constant, no details\\[3pt]
Ortiz, Cobanera, Nussinov \cite[App.~E]{OCN} & a Peierls estimate, $T\sim(1-\cos(2\pi/q))/\ln6$ & for large $q$ smaller than the bounds of \cite{PRS90} and \cite{AFS15}\\[3pt]
the companion paper \cite{Thresholds} & the bound of \cite{PRS90} in the form $m(K)>0$; for $q=6$, $8$, $10$, $12$ magnetisation for $T\le0.5756930$, $0.3378377$, $0.2204025$, $0.1546461$ & slightly stronger than \cite{PRS90} for these four $q$; quoted for comparison only\\[6pt]
\multicolumn{3}{@{}l}{\emph{The ordering temperature from above, and the massless phase}}\\[2pt]
Fr\"ohlich, Spencer \cite[Thm.~E, Thm.~7.1]{FS81} & a massless intermediate phase for $q\ge n_0(K,\eta)$, with a power-law upper bound for the harmonics $\xi$ with $\min(\xi/q,1-\xi/q)\ge\eta$ & no value of $n_0$; the printed estimates \cite[(7.11)--(7.14)]{FS81} are linear in $q$ and in $K$; has an upper bound on correlations, which we do not\\[3pt]
Elitzur, Pearson, Shigemitsu \cite[(2.13)--(2.21)]{EPS79} & self-duality and correlation inequalities for the Villain weight; $T_1\le4\pi^2/(q^2T_{\mathrm{XY}})$, assuming the massless phase of the Villain rotator and exactly three phases & order $q^{-2}$ for the Villain weight; for the cosine weight an expectation\\[3pt]
Cardy \cite[(3.4)--(3.10)]{Car80} & massless for $4\pi^2T_{\mathrm R}/q^2<K^{-1}<1/T_{\mathrm R}$ with the transition temperature $T_{\mathrm R}$ of the roughening model, and an extension to a larger family of weights of Villain type & the same; not the cosine weight\\[3pt]
Jos\'e, Kadanoff, Kirkpatrick, Nelson \cite[p.~1235]{JKKN77} & for the Villain weight and large $q$, transition expected at $K\simeq1.7\,q^2/(2\pi)^2$ & an estimate\\[3pt]
Einhorn, Savit, Rabinovici \cite[(2.9)]{ESR80} & counting domain boundaries as random walks, transition near $K=q^2\ln3/(2\pi^2)$ & an estimate, called a ``crude argument'' there; $q^2T_1\approx18$\\[3pt]
Borisenko et al. \cite[Table~X, (31)]{Bor12}; Tomita, Okabe \cite{TO02} & simulations for the cosine weight; $T_1$ is found to be consistent with $q^{-2}$ for large $q$ & numerical; the values lie inside our bounds for $q=12$ and $q=17$\\[3pt]
the preprint \cite[Sect.~6.5]{Rot} & for the Villain weight, a power-law upper bound for $K_0<K\le q^2/\beta_0$ with unspecified $K_0$, $\beta_0$, deduced from printed results & preprint; not the cosine weight; not used\\[3pt]
the preprint \cite[Thm.~1.2]{Q17} & no magnetisation, and two-point functions at least $1/(8|x|_\infty)$ at every $x\ne0$ with $x_1+x_2$ even, on $[3.2175354,K^*(q)]$ for $q\ge17$, with $K^*(q)=4.2$ for $q\ge26$ & preprint; names couplings of order $q^2$ as an open question; several lemmas are used here\\[3pt]
the preprint \cite[Thm.~1.1]{Q11} & no magnetisation, and the same lower bound at every $x\ne0$, on $[\kappa,K_{\mathrm{hi}}(q)]$ for $q\ge11$, with $K_{\mathrm{hi}}(q)=4.2$ for $q\ge31$ & preprint; its lower bound is part~(b), its upper ends are used for $11\le q\le19$; extended here for $q\ge20$\\[3pt]
the preprint \cite[Thm.~7.9]{Five} & for $q=5$, no exponential decay of the two-point functions with free and with $0$ boundary condition, in any direction, at every $T<0.929093$ & preprint; a longer range of temperatures than part~(b) for $q=5$, without the bound $1/(8|x|_\infty)$; says nothing on the absence of magnetisation\\[3pt]
van Engelenburg, Lis \cite[Thm.~1]{vEL}; the preprint \cite[Cor.~14.16(c)]{Convex} & the two-point function of the rotator on $\Z^2$ is at least $1/(8|x|)$ at and above a critical coupling (\cite{vEL}); this coupling is at most $2.0582154$, and the bound holds with the maximum norm (\cite{Convex}) & source of the bound in part~(b), which \cite{Q11} transfers to the clock model\\[6pt]
\multicolumn{3}{@{}l}{\emph{Tools}}\\[2pt]
the preprint \cite[Thm.~1.1]{Convex} & heights on the triangular lattice are delocalised (the mean of $|h(x)|$ is unbounded over the finite volumes) if the potential $V$ is even and convex, $V(0)=0<V(1)$, $\sum_ke^{-V(k)}<\infty$, and no second difference of $V$ exceeds $\log2$ & preprint; used in Proposition~\ref{prop:bridge}\\[3pt]
Lammers \cite[Thm.~2.5]{Lam20} & on every shift-invariant planar graph of maximum degree three, for every convex symmetric potential with $V(\pm1)\le V(0)+\log2$, there is no shift-invariant Gibbs measure & origin of the constant $\log2$ in this line of work; not used directly\\[3pt]
Beffara, Duminil-Copin \cite[Thm.~1]{BDC12} & the critical point of the random-cluster model on $\Z^2$ is $\sqrt Q/(1+\sqrt Q)$ for every real $Q\ge1$ & used in Lemma~\ref{ord:lem:perc}\\[3pt]
Hartman, Watson \cite[Thm.~1.3]{HartmanWatson1974} & $I_\nu(x)$ is a completely monotone function of $\nu^2$ & used in Lemma~\ref{lem:secdiff}\\
\end{longtable}}

\paragraph{The Villain weight and the cosine weight.} For the Villain weight a massless range up to couplings of order $q^2$, for large $q$ and with unspecified constants, follows from printed results: \cite[Theorem~C]{FS81} supplies the massless phase of the Villain rotator that \cite{EPS79} had to assume, and duality carries it to large couplings. The argument uses the
self-duality of the Villain clock model and the comparison with a height model that has a Gaussian potential. The cosine weight is not self-dual in this way, and its comparison with heights has to be established separately; this is the purpose of the convolution condition. In the works that we read we found no upper bound on $T_1$ of order $q^{-2}$ for the cosine weight, with or without explicit constants.

The theorem of Fr\"ohlich and Spencer~\cite{FS81} covers the cosine weight, and it says more about correlations than ours does, because it contains a power-law upper bound. It is stated at a fixed coupling, for large $q$. Read in the other direction it gives, at fixed large $q$, a massless phase up to a coupling that tends to infinity with $q$, at a rate that is not stated. We do not claim that their
method could not reach couplings of order $q^2$.
\space%
\section{Summary and open questions}\label{sec:conclusion}

We have shown that the ordering temperature $T_1(q)$ of the $q$-state cosine clock model on $\Z^2$ satisfies $16.5\le q^2T_1(q)\le65$ for every $q\ge11$. The lower bound holds for every $q\ge5$, and for even $q$ a stronger one is in print~\cite{PRS90}, which~\cite{Thresholds} raises slightly for $q=6$, $8$, $10$ and $12$. For $q\ge12$ and $T\ge65/q^2$ no Gibbs state is
magnetised, in any harmonic. Together with the results of~\cite{Q11} (the lower bound on correlations and, for $11\le q\le19$, the absence of a magnetisation) this gives, for every $q\ge11$, an interval of couplings $[2.0582154,K_{\mathrm{top}}(q)]$ in which no Gibbs state is magnetised and the two-point functions of the states with boundary condition $0$ and with free boundary condition do not decay exponentially, and the length of this interval grows like $q^2$. The order bound comes from a comparison with a
random-cluster model, the absence of magnetisation from a comparison with integer-valued heights in which, for $q\ge63$, every edge is split into $\lceil q/8\rceil$ parallel copies.

Neither transition is located. There is no power-law upper bound on correlations. For $5\le q\le10$ there is no statement on the absence of magnetisation at the couplings where the lower bound on correlations is known; for $q=5$ this includes the longer range $T<0.929093$ on which exponential decay is excluded by~\cite[Theorem~7.9]{Five}. The following questions seem natural to us.
\begin{itemize}
\item \emph{The sharp constant.} Does $q^2T_1(q)$ converge as $q\to\infty$, and to which value? The simulations collected in~\cite{Bor12} are fitted there with the limit $25.89(115)$, and $8\pi=25.13\ldots$ is the value expected by the authors. 
Our bounds leave the range from $16.5$ to $65$. For large $q$ the lower end can be replaced by any number below $t_*=19.4466\ldots$ (Corollary~\ref{ord:cor:limit}), and along even $q$ by any number below $\pi^2\,\TI=22.39\ldots$, by~\cite{PRS90}.
\item \emph{The constant $65$.} Can it be lowered, for all large $q$, towards $4\pi^2/\ln2=56.95\ldots$? It cannot be lowered further by the two conditions of our comparison, whatever the number of copies, the harmonics and the reference are (Proposition~\ref{prop:ceiling}, which extends~\cite[Proposition~6.4]{Q11} from one copy to $N$ copies). The tuned rows for $q\le62$ come as close as $57.4660$, at $q=61$.
\item \emph{Odd $q$ on the ordered side.} The comparison with the Ising model in~\cite{PRS90} is for even $q$. Is there a bound for odd $q$ with the same limit $\pi^2\,\TI$? 
Corollary~\ref{ord:cor:limit} has $t_*=19.4466\ldots$, and the criterion of Lemma~\ref{lem:criterion} alone gives no larger constant.
\item \emph{An upper bound on correlations.} In the interval $[2.0582154,K_{\mathrm{top}}(q)]$ the correlations tend to zero (Corollary~\ref{br:cor:decay}), but we have no rate. A power-law upper bound for the harmonic $l=1$ at an explicit $q$ would be the next step towards the expected picture. The theorem of~\cite{FS81} has such a bound for harmonics of order $q$, for $q$ large and not explicit.
\item \emph{Small $q$.} For $5\le q\le10$ no certificate of the kind used in~\cite{Q11} exists at any coupling $K\ge2.0582154$, by Proposition~6.4 there, and by Proposition~\ref{prop:ceiling} no row with $NK_1\ge2.0582154$ exists either, for any number $N$ of copies. This limits the method and says nothing about the phases of the model. For $q=5$, where~\cite[Theorem~7.9]{Five} excludes exponential decay for all $T<0.929093$, an upper bound on $T_1(5)$ below this value would show an interval of temperatures without magnetisation and without exponential decay. For these $q$ a different input seems to be needed.
\end{itemize}
\space%
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\paragraph{Use of AI systems.} The proofs presented in this paper, their verification and the text were produced by AI systems (Anthropic Claude models:
Claude Fable 5.2 as the directing agent, with Claude Fable, Opus and Sonnet sub-agents) under the direction of the author, who set the goal, the strategy and the scope of the work and takes
responsibility for it. The refereeing was done by AI systems, not by human referees; a part of it was done by a model of another family (OpenAI's \texttt{gpt-6.2-sol}).
The following were proposed in a referee report by another AI system (OpenAI's \texttt{gpt-6.3-astra}): that the number of parallel copies must grow in proportion to $q$, with a proof (Proposition~\ref{prop:growth}); the asymptotic bound on the ordered side and the form~\eqref{ord:eq:Qid} of the cluster weight (Corollary~\ref{ord:cor:limit}); the bound in total variation for one spin, given all spins outside a box (Corollary~\ref{br:cor:exterior}); the observation in Section~\ref{row:sub-large} that the saddle parameter is unique; and the box of imported statements in Section~\ref{br:sec}. In checking them we added the explicit constants in Proposition~\ref{prop:growth}, the converse in the last sentence of Corollary~\ref{ord:cor:limit}, the larger constants for $q\ge8$ in Remark~\ref{ord:rem:constant}, and the first, sharper bound in Corollary~\ref{br:cor:exterior}.
The author has not
independently verified every step of the proofs. Appendix~\ref{sec:howchecked} describes how the work was produced and checked, and what was not done; details are in the production record in the supplement.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement
Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under
Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility).
Any opinions, findings and conclusions or recommendations expressed in this material are those of the author(s) and do not
necessarily reflect the views of the National Science Foundation.
The computations for this work, including the certified computations of Appendix~\ref{row:app}, were carried out on the Big
Red~200 supercomputer at Indiana University. This research was supported in part by Lilly Endowment, Inc., through its support
for the Indiana University Pervasive Technology Institute.
Access to the OpenAI Codex tool used for the independent check described in Appendix~\ref{sec:howchecked} was provided by
Indiana University through its ChatGPT Edu licence.
The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.
\space%
\phantomsection
\space%
\appendix
\section{How this work was produced and checked}\label{sec:howchecked}

\paragraph{Verifying the computations.} The computer-assisted steps in the proof of Theorem~\ref{thm:main} are Propositions~\ref{row:four} and~\ref{row:finite}; Appendix~\ref{row:app} states every inequality, its domain and the precision.
The supplement, doi:\,10.5281/zenodo.25775494, has the programs: \texttt{run\_all.sh} repeats these computations in ball arithmetic; in \texttt{controls.sh} each program gets a wrong input and must fail.

\paragraph{Use of AI systems.} The work was initiated and directed by the author, who set its goal and decided its strategy and scope. The proofs and their verification were produced by AI
systems (Anthropic Claude models: Claude Fable 5.2 as the directing agent, with Claude Fable, Opus and Sonnet sub-agents) under that direction. The paper was drafted by them and revised at the author's direction. The author has not
independently verified every step of the proofs. The author takes responsibility for this work and for its presentation.

The checks were readings by fresh AI agents that saw only the paper, copies with planted errors, AI refereeing of Theorem~\ref{thm:row}, a second derivation of Proposition~\ref{prop:bridge},
readings of parts by a model of another family (OpenAI's \texttt{gpt-6.2-sol}), independent programs, exact tests on small cases, comparison of citations with the sources, and literature searches.
``Refereed'', ``reader'' and ``verifier'' always mean AI systems, not peer review by a journal.

Not every part had a second reader of the same kind. Results quoted from the literature and from the author's earlier preprints are used as stated.
The literature searches have limits, and for some works the journal pages were not compared.
The complete list of what was not done, with counts and dates, is in the production record in the supplement.
\space%
\section{Proofs for the ordered side}\label{ord:app}

This appendix contains the three longer proofs of Section~\ref{ord:sec}: the injection lemma, the estimate for one bond given the others, and the verification of the order criterion at $K = q^2/16.5$. The notation is that of Section~\ref{ord:sec}.

\subsection{The injection lemma}\label{ord:app:inj}

This section contains the proof of Lemma~\ref{ord:lem:inj}. The construction is that of \cite[proof of Lemma~2.4]{AFS15}, where $b = 0$. We have to produce, for $|b|_q < |a|_q$, an injective map from the compatible configurations with $\sigma_x = a$ to those with $\sigma_x = b$.
The map reflects some of the spins in the axis that exchanges $a$ and $b$. There are two points to check: the reflected set does not reach the pinned vertices, and the reflected set can be recognised from the image.

\begin{proof}[Proof of Lemma~\ref{ord:lem:inj}]
\emph{The reflection.} Let $a, b$ be represented by integers in $\{0, \dots, q-1\}$, with $|b|_q < |a|_q$. Put $Rc := a + b - c$ for $c \in \Z_q$. Then $Ra = b$, $Rb = a$, $R$ is its own inverse, and $W(Rc - Rd) = W(c - d)$ because $W$ is even.
On the circle, $R$ is the reflection in the axis through the angle $\pi(a+b)/q$. The function
\[
  s(c) := \sin\Bigl(\frac{2\pi c}{q} - \frac{\pi(a + b)}{q}\Bigr), \qquad c \in \Z_q ,
\]
tells on which side of the axis $c$ lies. We claim that for all $c, d \in \Z_q$
\begin{equation}\label{ord:eq:side}
  W(c - Rd) < W(c - d) \quad\Longrightarrow\quad s(c)\,s(d) > 0 .
\end{equation}
Write $X$ and $Y$ for the arguments of the sine in $s(c)$ and $s(d)$. The angle of $c - d$ is $X - Y$ and that of $c - Rd$ is $X + Y$, modulo $2\pi$, and
\begin{equation}\label{ord:eq:cosid}
  \cos(X + Y) - \cos(X - Y) = -2\, s(c)\, s(d) .
\end{equation}
The distance $|e|_q$ is a decreasing function of $\cos(2\pi e/q)$, and $W$ is non-increasing in $|e|_q$. So $W(c - Rd) < W(c - d)$ implies $|c - Rd|_q > |c - d|_q$, hence $\cos(X + Y) < \cos(X - Y)$, and \eqref{ord:eq:cosid} gives \eqref{ord:eq:side}.

\emph{The value $0$ is on the side of $b$.} We have $s(a) = \sin(\pi(a - b)/q) \ne 0$, since $a \ne b$. Apply \eqref{ord:eq:cosid} with $c = 0$ and $d = a$, so that $Rd = b$. The left side is $\cos(2\pi b/q) - \cos(2\pi a/q)$, which is positive because $|b|_q < |a|_q$. Hence $s(0)\,s(a) < 0$.

\emph{The construction.} Let $\sigma \in L(\omega)$ with $\sigma_x = a$. Put $A_0 := \{x\}$ and
\[
  A_{j+1} := A_j \cup \bigl\{u \notin A_j : W(\sigma_u - R\sigma_v) < \omega_{e} \text{ for some bond } e = uv \text{ with } v \in A_j\bigr\}, \qquad A := \bigcup_{j \ge 0} A_j .
\]
Let $F\sigma$ be the configuration with $(F\sigma)_u = R\sigma_u$ for $u \in A$ and $(F\sigma)_u = \sigma_u$ for $u \notin A$. The set $A_{j+1} \setminus A_j$ consists of the vertices at which a conflict with a level arises when the spins of $A_j$ are reflected.

\emph{The pinned vertices are not reached.} We show by induction on $j$ that $s(\sigma_u)\,s(a) > 0$ for every $u \in A_j$. For $j = 0$ this holds because $\sigma_x = a$. Let $u \in A_{j+1} \setminus A_j$, with the bond $e = uv$, $v \in A_j$, as in the definition. Then $W(\sigma_u - R\sigma_v) < \omega_e \le W(\sigma_u - \sigma_v)$, because $\sigma$ is compatible with $\omega$. So
$s(\sigma_u)\,s(\sigma_v) > 0$ by \eqref{ord:eq:side}, and $s(\sigma_v)\,s(a) > 0$ by the induction hypothesis. Hence $s(\sigma_u)\,s(a) > 0$. A vertex of $U$ has spin $0$, and $s(0)\,s(a) < 0$. So $A \cap U = \emptyset$, and $F\sigma = 0$ on $U$. Also $(F\sigma)_x = Ra = b$.

\emph{$F\sigma$ is compatible with $\omega$.} Let $e = uv$ be a bond. If both ends are in $A$, then $W(R\sigma_u - R\sigma_v) = W(\sigma_u - \sigma_v) \ge \omega_e$. If neither is in $A$, nothing has changed. If $v \in A$ and $u \notin A$, then $W(\sigma_u - R\sigma_v) \ge \omega_e$, since otherwise $u$ would have been added to $A$.

\emph{$F$ is injective.} Let $\sigma \ne \sigma'$ be two configurations in $L(\omega)$ with value $a$ at $x$, with sets $A_j, A$ and $A'_j, A'$. If $A = A'$, then $F\sigma$ and $F\sigma'$ differ wherever $\sigma$ and $\sigma'$ do. Let $A \ne A'$, and let $j \ge 1$ be the smallest index with $A_j \ne A'_j$. If $\sigma$ and $\sigma'$ differ at some
$u \in A_{j-1} = A'_{j-1}$, then $(F\sigma)_u = R\sigma_u \ne R\sigma'_u = (F\sigma')_u$. Otherwise $\sigma = \sigma'$ on $A_{j-1}$. By symmetry we may take a vertex $u \in A_j \setminus A'_j$. Whether $u$ is added at step $j$ depends only on $\sigma_u$ and on $\sigma$ on $A_{j-1}$, so $\sigma_u \ne \sigma'_u$. If $u \in A'$, then again
$(F\sigma)_u = R\sigma_u \ne R\sigma'_u = (F\sigma')_u$. If $u \notin A'$, let $e = uv$ with $v \in A_{j-1}$ be a bond with $W(\sigma_u - R\sigma_v) < \omega_e$. Applying $R$ to both arguments, we get
\[
  W\bigl((F\sigma)_u - \sigma_v\bigr) = W(R\sigma_u - \sigma_v) = W(\sigma_u - R\sigma_v) < \omega_e .
\]
On the other hand $(F\sigma')_u = \sigma'_u$ and $\sigma'_v = \sigma_v$, so $W((F\sigma')_u - \sigma_v) = W(\sigma'_u - \sigma'_v) \ge \omega_e$ by compatibility. Hence $(F\sigma)_u \ne (F\sigma')_u$ in this case too.

So $N(a) \le N(b)$. The map $\sigma \mapsto -\sigma$ maps $L(\omega)$ onto itself, since $W$ is even and the pinned value is $0$; this gives $N(-a) = N(a)$. The remaining statements follow by taking $|b|_q = |a|_q - 1$ repeatedly.
\end{proof}
\steps{}

\subsection{One bond given the others}\label{ord:app:edge}

This section contains the proof of Lemma~\ref{ord:lem:edge}, following \cite[(32)--(42)]{AFS15}. The conditional probability is a ratio of weighted numbers of compatible configurations. Their injection lemma fixes one spin and pins the boundary; here we need it for the difference of two spins. To get it, we unpin the boundary, tie its vertices together by bonds of level $1$, and
pin $y$ instead.

\begin{proof}[Proof of Lemma~\ref{ord:lem:edge}]
For $0 \le j \le k$ let $M_j$ be the number of $\sigma \in \Z_q^V$ with $\sigma = 0$ on $U$ that are compatible with $\omega'$ off $e$ and satisfy $W(\sigma_x - \sigma_y) = t_j$. If $e$ is given the level $t_i$, the compatible configurations are those with $W(\sigma_x - \sigma_y) \ge t_i$, and there are $\sum_{j \ge i} M_j$ of them. By Lemma~\ref{ord:lem:es},
\begin{equation}\label{ord:eq:alpha}
  \frac1\alpha = \frac{\sum_{i=0}^k r_i\sum_{j \ge i} M_j}{r_k\, M_k} = \frac{\sum_{j=0}^k t_j\, M_j}{r_k\, M_k} ,
\end{equation}
because $r_0 + \dots + r_j = t_j$. Here $r_k = 1 - W_1$, and $M_k \ge 1$ because $\sigma = 0$ is counted in it.

If $x$ and $y$ are joined by open bonds of $\omega'$, with the vertices of $U$ counted as joined, then $\sigma_x = \sigma_y$ in every configuration counted. So $M_j = 0$ for $j < k$, and $\alpha = r_k = 1 - W_1$. Since $\sum_d W(d) \ge 1$, this is at least $\gamma_W$.

Suppose now that $x$ and $y$ are not joined in this sense. Add to $E \setminus \{e\}$ a bond of level $1$ between any two different vertices of $U$, and let $\widetilde E$ and $\widetilde\omega$ be the resulting set of bonds and level configuration. Let $\widetilde S$ be the set of all $s \in \Z_q^V$ compatible with $\widetilde\omega$, with no spin pinned. Every $s \in \widetilde S$ is constant on $U$.
The map $(\sigma, c) \mapsto \sigma + c$ is a bijection between pairs of a configuration $\sigma$ with $\sigma = 0$ on $U$, compatible with $\omega'$, and an element $c \in \Z_q$, and the set $\widetilde S$; the inverse takes for $c$ the common value of $s$ on $U$. It does not change $\sigma_x - \sigma_y$. Let $P(c, d)$ be the number of $s \in \widetilde S$ with $s_x = c$, $s_y = d$. Then
\[
  q\, M_j = \sum_{(c, d)\, :\, W(c - d) = t_j} P(c, d), \qquad 0 \le j \le k .
\]
Subtracting $d$ from all spins shows $P(c, d) = P(c - d, 0)$. Lemma~\ref{ord:lem:inj}, applied to the pinned graph $(V, \widetilde E, \{y\})$, the level configuration $\widetilde\omega$ and the vertex $x$, gives $P(c - d, 0) \le P(0, 0)$. So $P(c, d) \le P(0, 0)$ for all $c, d$, with equality for $c = d$. The pairs with $W(c - d) = 1$ are the $q$ pairs with $c = d$, so $M_k = P(0, 0)$. For the other $j$ let
$n_j$ be the number of pairs $(c, d)$ with $W(c - d) = t_j$; then $q\, M_j \le n_j\, M_k$. Inserting this into \eqref{ord:eq:alpha}, we obtain
\[
  \frac1\alpha \;\le\; \frac{\sum_j t_j\,n_j}{q\, r_k} \;=\; \frac{\sum_{(c,d) \in \Z_q^2} W(c - d)}{q\,(1 - W_1)} \;=\; \frac{\sum_{d \in \Z_q} W(d)}{1 - W_1} \;=\; \frac1{\gamma_W} . \qedhere
\]
\end{proof}
\steps{}

\subsection{The criterion at \texorpdfstring{$K = q^2/16.5$}{K = q\textasciicircum 2/16.5}}\label{ord:app:margin}

This section contains the proof of Lemma~\ref{ord:lem:margin}. Throughout, $q \ge 5$ and $K = q^2/16.5 = 2q^2/33$, and $w(d) = w_K(d)$ is given by \eqref{ord:eq:wq}; recall $W_1 = w(1)$ and $\Sigma = \sum_{d \in \Z_q} w(d)$. The proof replaces each weight by a slightly larger fraction. Three cases are distinguished.
For $q = 5$ and $q = 6$ the sines are known algebraic numbers, and the sum $\Sigma$ has two and three different terms besides $w(0) = 1$. For $q \ge 7$ we bound $W_1$ by its value at $q = 7$ and compare the rest of $\Sigma$ with a geometric series, which gives one bound for all $q$. Every displayed relation between numbers is exact arithmetic with fractions.

\paragraph{Upper bounds suffice.} Let $0 < W_1 < \bar w < 1$ and $0 < \Sigma < \bar S$. Then
\begin{equation}\label{ord:eq:upper}
  \gamma - W_1 = \frac{1 - W_1}{\Sigma} - W_1 \;>\; \frac{1 - \bar w}{\bar S} - \bar w .
\end{equation}
Indeed, the left side becomes smaller when $W_1$, where it stands outside $\Sigma$, is replaced by $\bar w$, and smaller again when $\Sigma$ is replaced by $\bar S$, because $1 - \bar w > 0$. It does no harm that $\Sigma$ contains $W_1$, since $\bar S$ is a bound for the whole sum.

\paragraph{Nine exponentials.} For $x > 0$ and $n \ge 0$ put $\Theta_n(x) := \sum_{i=0}^{n} x^i/i!$. All terms of the exponential series are positive, so $e^x > \Theta_n(x)$; if $\Theta_n(x) > 1/r$, then $e^{-x} < r$. Table~\ref{ord:tab:exp} lists the nine bounds $e^{-x} < r$ that we use, with the order $n$ and a decimal
number $\delta$ such that $\Theta_n(x) > \delta > 1/r$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llllll@{}}
\toprule
used for & $x$ & $r$ & $n$ & $\delta$ & $1/r$ \\
\midrule
$q = 5$, $w(1)$ & $921/880$ & $44/125$ & $5$ & $2.84578$ & $125/44$ \\
$q = 5$, $w(2)$ & $603/220$ & $13/200$ & $7$ & $15.38929$ & $200/13$ \\
$q = 6$, $w(1)$ & $12/11$ & $42/125$ & $6$ & $2.97655$ & $125/42$ \\
$q = 6$, $w(2)$ & $36/11$ & $1/26$ & $8$ & $26.20991$ & $26$ \\
$q = 6$, $w(3)$ & $48/11$ & $1/78$ & $10$ & $78.12113$ & $78$ \\
$q \ge 7$, $w(1)$ & $49/44$ & $33/100$ & $5$ & $3.04227$ & $100/33$ \\
$q \ge 7$, $d = 2$ & $64/33$ & $1/6$ & $3$ & $6.03577$ & $6$ \\
$q \ge 7$, $d = 3$ & $48/11$ & $1/75$ & $8$ & $75.85054$ & $75$ \\
$q \ge 7$, ratio & $112/33$ & $1/25$ & $5$ & $25.95018$ & $25$ \\
\bottomrule
\end{tabular}
\caption{Nine bounds $e^{-x} < r$. In each row $\Theta_n(x) > \delta > 1/r$.}\label{ord:tab:exp}
\end{table}

\paragraph{The number $q\sin(\pi/q)$.} This number enters $W_1$ through \eqref{ord:eq:wq}.

\begin{lemma}[$q\sin(\pi/q)$ increases]\label{ord:lem:sine}
The function $t \mapsto t\sin(\pi/t)$ is strictly increasing on $[2, \infty)$. Moreover $(7\sin(\pi/7))^2 > \frac{147}{16}$, and therefore $(q\sin(\pi/q))^2 > \frac{147}{16}$ for every $q \ge 7$.
\end{lemma}
\steps{}

\begin{proof}
With $u = \pi/t \in (0, \pi/2]$ the derivative of $t\sin(\pi/t)$ is $\sin u - u\cos u$. It vanishes at $u = 0$ and its derivative in $u$ is $u\sin u > 0$. So it is positive.

For the bound at $7$ let $x := 2\cos(2\pi/7) = z + z^{-1}$ with $z = e^{2\pi i/7}$. Dividing $1 + z + \dots + z^6 = 0$ by $z^3$, we get $(z^3 + z^{-3}) + (z^2 + z^{-2}) + (z + z^{-1}) + 1 = 0$, that is, $(x^3 - 3x) + (x^2 - 2) + x + 1 = 0$. So $x$ is a zero of $f(y) := y^3 + y^2 - 2y - 1$.
Since $\frac{2}{7} < \frac{1}{3}$,
we have $x > 2\cos(\pi/3) = 1$. On $[1, \infty)$ the function $f$ is strictly increasing, because $f'(y) = 3y^2 + 2y - 2 \ge 3$. The value
\begin{equation*}
  \left(\tfrac{5}{4}\right)^3 + \left(\tfrac{5}{4}\right)^2 - 2 \cdot \tfrac{5}{4} - 1 = \tfrac{1}{64} > 0
\end{equation*}
of $f$ at $\frac54$ is positive, so $x < \frac54$. Finally $\sin^2(\pi/7) = (1 - \cos(2\pi/7))/2 = (2 - x)/4$, and
\begin{equation*}
  49\sin^2\frac\pi7 = \frac{49(2 - x)}{4} > \frac{49\,(2 - \frac54)}{4} = \frac{147}{16} . \qedhere
\end{equation*}
\end{proof}
\steps{}

\begin{proof}[Proof of Lemma~\ref{ord:lem:margin}]
\emph{The case $q = 5$.} We have $\sin^2(\pi/5) = (5 - \sqrt5)/8$ and $\sin^2(2\pi/5) = (5 + \sqrt5)/8$. By \eqref{ord:eq:wq} the exponents of $w(1)$ and $w(2)$ are $\frac{100}{33}$ times these numbers, that is, $\frac{25}{66}(5 - \sqrt5)$ and $\frac{25}{66}(5 + \sqrt5)$. From
\begin{equation*}
  2.236^2 < 5 < 2.237^2
\end{equation*}
we get $2.236 < \sqrt5 < 2.237$, so the two exponents are larger than
\begin{gather*}
  \tfrac{25}{66}(5 - 2.237) = \tfrac{921}{880} , \\
  \tfrac{25}{66}(5 + 2.236) = \tfrac{603}{220} ,
\end{gather*}
respectively. By Table~\ref{ord:tab:exp}, $W_1 < \frac{44}{125}$ and $w(2) < \frac{13}{200}$. The classes of $\Z_5$ are $0, \pm1, \pm2$, so $\Sigma = 1 + 2w(1) + 2w(2)$ is smaller than
\begin{equation*}
  1 + 2 \cdot \tfrac{44}{125} + 2 \cdot \tfrac{13}{200} = \tfrac{917}{500} ,
\end{equation*}
and by \eqref{ord:eq:upper} the difference $\gamma - W_1$ is larger than
\begin{equation*}
  \frac{1 - \frac{44}{125}}{\frac{917}{500}} - \tfrac{44}{125} = \tfrac{152}{114625} > 0.0013 .
\end{equation*}

\emph{The case $q = 6$.} Here $\sin^2(\pi d/6) = \frac14, \frac34, 1$ for $d = 1, 2, 3$, and $\frac4{33}q^2 = \frac{48}{11}$. So the exponents of $w(1)$ and $w(2)$ are
\begin{gather*}
  \tfrac{48}{11} \cdot \tfrac{1}{4} = \tfrac{12}{11} , \\
  \tfrac{48}{11} \cdot \tfrac{3}{4} = \tfrac{36}{11} ,
\end{gather*}
and that of $w(3)$ is $\frac{48}{11}$. By Table~\ref{ord:tab:exp}, $W_1 < \frac{42}{125}$, $w(2) < \frac1{26}$ and $w(3) < \frac1{78}$. The classes of $\Z_6$ are $0, \pm1, \pm2$ and $3$, where $3$ occurs once. So $\Sigma = 1 + 2w(1) + 2w(2) + w(3)$ is smaller than
\begin{equation*}
  1 + 2 \cdot \tfrac{42}{125} + 2 \cdot \tfrac{1}{26} + \tfrac{1}{78} = \tfrac{17177}{9750} ,
\end{equation*}
and $\gamma - W_1$ is larger than
\begin{equation*}
  \frac{1 - \frac{42}{125}}{\frac{17177}{9750}} - \tfrac{42}{125} = \tfrac{87816}{2147125} > 0.0408 .
\end{equation*}

\emph{The case $q \ge 7$: the weight $W_1$.} By Lemma~\ref{ord:lem:sine} the exponent $\frac4{33}(q\sin(\pi/q))^2$ of $W_1$ is larger than
\begin{equation*}
  \tfrac{4}{33} \cdot \tfrac{147}{16} = \tfrac{49}{44} ,
\end{equation*}
so $W_1 < \frac{33}{100}$ by Table~\ref{ord:tab:exp}.

\emph{The case $q \ge 7$: the other weights.} Every class of $\Z_q$ has exactly one representative $a$ with $-q/2 < a \le q/2$. Since the sine is concave on $[0, \pi/2]$, we have $\sin u \ge 2u/\pi$ there. With $u = \pi|a|/q \le \pi/2$ this gives $q\sin(\pi|a|/q) \ge 2|a|$, and by \eqref{ord:eq:wq}
\[
  w(a) \le e^{-16a^2/33} \qquad\text{for } |a| \le q/2 .
\]
A given value $|a| \ge 2$ is taken by at most two classes. Adding the terms with $a > q/2$, which are positive, we obtain
\[
  \Sigma \le 1 + 2W_1 + 2\sum_{a \ge 2} e^{-16a^2/33} .
\]
The exponent of the term $a = 2$ is
\begin{equation*}
  \tfrac{16}{33} \cdot 2^2 = \tfrac{64}{33} ,
\end{equation*}
so this term is smaller than $\frac16$. For $a = 3 + j$ with an integer $j \ge 0$ we have $a^2 = 9 + 6j + j^2 \ge 9 + 7j$. With
\begin{gather*}
  \tfrac{16}{33} \cdot 3^2 = \tfrac{48}{11} , \\
  \tfrac{16}{33} \cdot 7 = \tfrac{112}{33} ,
\end{gather*}
the term is at most $e^{-48/11}\,(e^{-112/33})^j < \frac1{75}\,\bigl(\frac1{25}\bigr)^j$, again by Table~\ref{ord:tab:exp} (for $j = 0$ the last factor is $1$). Summing the geometric series, we find that $\Sigma$ is smaller than
\begin{equation*}
  1 + 2 \cdot \tfrac{33}{100} + 2 \cdot \tfrac{1}{6} + 2 \cdot \frac{\frac{1}{75}}{1 - \frac{1}{25}} = \tfrac{1819}{900} ,
\end{equation*}
and by \eqref{ord:eq:upper} the difference $\gamma - W_1$ is larger than
\begin{equation*}
  \frac{1 - \frac{33}{100}}{\frac{1819}{900}} - \tfrac{33}{100} = \tfrac{273}{181900} > 0.0015 .
\end{equation*}
This bound is the same for all $q \ge 7$.
\end{proof}
\steps{}
\space%
\section{The uniform row: estimates, certificates and tables}
\label{row:app}

This appendix completes Section~\ref{row:sec}. Sections~\ref{row:app-identity} to~\ref{row:app-sum} contain the proof of the convolution condition for $q\ge6000$, in the order of Table~\ref{row:tab-stages}. Section~\ref{row:app-finite} describes the computations for $q\le5999$ and contains the table of the rows for $12\le q\le62$. In the first four sections the notation is that of Section~\ref{row:sub-large}: $x_0\in[0,\pi]$ is fixed, $\varphi$ is given by \eqref{row:x0}, and $c$, $s$, $C$, $S$, $D$ are the numbers \eqref{row:abbr}.

\subsection{The exact identity}\label{row:app-identity}

This section contains the proof of Proposition~\ref{row:identity}. The idea is to write the sum over $m$ by the residue theorem as an integral over two paths in the $\nu$-plane, one above and one below the real axis, and then to deform these paths by an amount $\sigma(x)$ that depends on $\theta=x$. This needs care, because the poles lie on the real axis between the two paths; what makes it possible is that for each $x$ only one of the two paths is needed. In a second step the variable $\theta$ is shifted, and we check that the right side does not change. The only delicate point is convergence near the points $\nu=\pm L$, where the half-line integrals converge slowly; there we use the closed forms \eqref{row:half}.

\begin{proof}[Proof of Proposition~\ref{row:identity}]
\emph{The sum as a path integral.} Let $X$ be the point with $\sigma(X)=0$, that is, $X=x_0+2s$. The function $J_+(\cdot,X)$, defined by the first expression in \eqref{row:half}, is meromorphic in $\nu$, with poles at most at the integers. At $\nu=m$ the factor $1-e^{2\pi i\nu}$ vanishes with derivative $-2\pi i$, and $F(m,\cdot)$ has period $2\pi$; so the residue is $-\frac1{2\pi i}\int_{-\pi}^\pi F(m,\theta)\,d\theta$. Since $F(\nu,\theta+2\pi)=e^{-2\pi i\nu}F(\nu,\theta)$, moreover, $J_-(\nu,X)=-J_+(\nu,X)$. Let $Y=\frac{13}{10}K$ and consider the rectangle with the vertical sides $\operatorname{Re}\nu=\pm L$ and the horizontal sides $\operatorname{Im}\nu=\pm Y$. Its boundary contains no integer, because $L$ is a half-integer, and it encloses the integers $m$ with $|m|\le M$. The residue theorem gives
\begin{equation}\label{row:paths}
 \sum_{|m|\le M}\int_{-\pi}^\pi F(m,\theta)\,d\theta=\int_{\mathrm{up}}J_+(\nu,X)\,d\nu+\int_{\mathrm{low}}J_-(\nu,X)\,d\nu ,
\end{equation}
where ``up'' is the path $-L\to-L+iY\to L+iY\to L$ and ``low'' is the path $-L\to-L-iY\to L-iY\to L$. On the vertical sides $e^{\pm2\pi i\nu}=-e^{-2\pi|\operatorname{Im}\nu|}$ for $\pm\operatorname{Im}\nu\ge0$, so the denominators in \eqref{row:half} are $1+e^{-2\pi|\operatorname{Im}\nu|}\ge1$, and the closed forms are bounded there.

\emph{The shift of $\nu$.} For real $x$ let $\Gamma(x)$ be the path $-L\to-L+i\sigma(x)\to L+i\sigma(x)\to L$. We claim that the right side of \eqref{row:paths} equals
\[
 \mathcal I^0+\mathcal E^0_--\mathcal E^0_+ ,
\]
the expressions of the proposition with $\eta$ replaced by $0$. Consider the upper path. Let $x_1$ be a point with $\sigma(x)=Y$ for $x\le x_1$. By the definition of $J_+$, $J_+(\nu,X)=J_+(\nu,x_1)+\int_{x_1}^XF(\nu,x)\,dx$. In the first summand we keep the path: on the horizontal piece $\operatorname{Im}\nu=Y$ the double integral over $t$ and $x<x_1$ converges absolutely, and it is the part $x<x_1$ of $\mathcal I^0$; on the vertical pieces the closed form is kept. In the second summand $x$ runs over a compact interval, so Fubini's theorem applies. For fixed $x\in[x_1,X]$ the function $\nu\mapsto F(\nu,x)$ is entire, and by Cauchy's theorem the upper path may be replaced by $\Gamma(x)$. The horizontal pieces of $\Gamma(x)$ give the part $x_1<x<X$ of $\mathcal I^0$. The vertical pieces give, at $\operatorname{Re}\nu=\pm L$ and height $y\in(0,Y)$, the integral of $F(\pm L+iy,x)$ over those $x\in(x_1,X)$ with $\sigma(x)>y$, that is, over $(x_1,\xi(y))$. Together with $J_+(\pm L+iy,x_1)$ this is $J_+(\pm L+iy,\xi(y))$. So the upper path gives the part $x<X$ of $\mathcal I^0$ and the terms with $J_+$ in $\mathcal E^0_--\mathcal E^0_+$; the sign is $+$ on the left side, where $\nu$ goes up, and $-$ on the right side. In the same way the lower path gives the part $x>X$ and the terms with $J_-$. This proves the claim.

\emph{The shift of $\theta$.} For $0\le\omega\le1$ replace $\eta$ by $\omega\eta$ in the definitions, and call the resulting expressions $\mathcal I(\omega)$ and $\mathcal E_\pm(\omega)$. We show that $\mathcal I(\omega)+\mathcal E_-(\omega)-\mathcal E_+(\omega)$ does not depend on $\omega$. Let $F$ and its partial derivatives $F_\nu$, $F_\theta$ be taken at $(t+i\sigma(x),\,x-i\omega\eta(t))$. Then $\frac{d}{dx}F=F_\theta+i\sigma'F_\nu$ and $\frac d{dt}F=F_\nu-i\omega\eta'F_\theta$, and therefore
\[
 \frac{d}{d\omega}\bigl[F\,(1-\omega\eta'\sigma')\bigr]
 =-i\eta F_\theta(1-\omega\eta'\sigma')-F\eta'\sigma'
 =\frac{d}{dx}\bigl(-i\eta F\bigr)-\sigma'(x)\frac{d}{dt}\bigl(\eta F\bigr)
\]
at every $x$ where the piecewise linear function $\sigma$ is differentiable. As $|x|\to\infty$, $|F|$ decays exponentially, uniformly in $t\in[-L,L]$ and $\omega$, because $\sigma(x)=\pm Y$ there. So the first term on the right integrates to $0$, and
\[
 \mathcal I'(\omega)=-\int_\R\sigma'(x)\bigl[\eta F\bigr]_{t=-L}^{t=L}\,dx .
\]
In the part with $t=L$ we substitute $y=\sigma(x)$, which decreases from $Y$ to $-Y$, and obtain
\[
 \eta_L\int_{-Y}^{Y}F\bigl(L+iy,\ \xi(y)-i\omega\eta_L\bigr)\,dy .
\]
On the other hand the first expressions in \eqref{row:half} and the quasi-periodicity of $F$ give $\partial_\zeta J_+(\nu,\zeta)=F(\nu,\zeta)$ and $\partial_\zeta J_-(\nu,\zeta)=-F(\nu,\zeta)$. Hence $\frac{d}{d\omega}J_\pm(L+iy,\xi(y)-i\omega\eta_L)=\mp i\eta_LF(L+iy,\xi(y)-i\omega\eta_L)$, and $\mathcal E_+'(\omega)$ is equal to the last display. In the same way, with $\eta(-L)=-\eta_L$, the part of $\mathcal I'$ with $t=-L$ is $-\mathcal E_-'(\omega)$. So $\mathcal I'+\mathcal E_-'-\mathcal E_+'=0$. At $\omega=0$ we have the claim of the previous step, at $\omega=1$ the identity \eqref{row:id}. The formula \eqref{row:id2} follows by taking real parts, since $\int_{-\pi}^\pi F(m,\theta)\,d\theta=2\pi I_m(K)e^{-b\cos(2\pi m/q)}e^{im\varphi}$.
\steps{}
\end{proof}

\subsection{The exponent near the saddle}\label{row:app-exponent}

We compute the exponent of $F$ on the shifted surface. The result is the formula \eqref{row:R} for its real part, and on the near box an expansion $H=Q+C_3+E$ in which $Q$ is quadratic, $C_3$ is odd and cubic, and $E$ is bounded by an explicit polynomial.

\paragraph{The real part.} Put $\nu=K(v+i\varsigma)$ and $\theta=x_0+u-i\operatorname{asinh}v$ with real $u$, $v$, $\varsigma$. We have $2\pi\nu/q=h(v+i\varsigma)$, $b=\tau K$ and $\varphi-\theta=-D-u+i\operatorname{asinh}v$. The real parts of $\cos\theta$, of $\cos(h(v+i\varsigma))$ and of $i(v+i\varsigma)(\varphi-\theta)$ are
\[
 \cos(x_0+u)\sqrt{1+v^2},\qquad\cos(hv)\cosh(h\varsigma),\qquad-v\operatorname{asinh}v+\varsigma(D+u).
\]
Subtracting $E_0/K=c-\tau C+sD$ we get
\begin{equation}\label{row:modulus}
 \bigl|F\bigl(K(v+i\varsigma),\,x_0+u-i\operatorname{asinh}v\bigr)\bigr|\,e^{-E_0}=e^{K\mathcal R(x_0;u,v,\varsigma)}
\end{equation}
with $\mathcal R$ as in \eqref{row:R}. This function is even in $v$. For $\varsigma=\psi(u)$ it is $\operatorname{Re}H(u,v)$. The Jacobian factor is $1-\eta'(t)\sigma'(x)$ with $\eta'(t)=1/(K\sqrt{1+v^2})$ and $\sigma'(x)=-\frac K2$ or $0$; this gives $\mathcal J$ and \eqref{row:I}.

\paragraph{The expansion.} Let $|s-\frac u2|\le\frac{13}{10}$, so that $\psi(u)=s-\frac u2$. Put
\[
 p=u-i\operatorname{asinh}v,\qquad p_0=u-iv,\qquad w=v-\tfrac i2u .
\]
Then $\theta=x_0+p$ and $\nu/K=is+w$, and
\[
 H=\cos(x_0+p)-c+sp-\tau\bigl[\cos(h(is+w))-C\bigr]-iDw-iwp .
\]
Since $\cos(h(is+w))=C\cos(hw)-iS\sin(hw)$ and $D=\tau hS$, the terms linear in $w$ cancel; this is the reason for the choice \eqref{row:x0}. Expanding, and replacing $p$ by $p_0$ in the terms of degree two and three, we obtain $H=Q+C_3+E$ with
\begin{equation}\label{row:QC}
 Q=-\frac c2p_0^2+\frac{AC}2w^2-iwp_0,\qquad C_3=\frac s6p_0^3-\frac i6AhS\,w^3,
\end{equation}
\begin{equation}\label{row:E}
\begin{aligned}
 E={}&-(p-p_0)\Bigl[\frac c2(p+p_0)+iw\Bigr]+\frac s6(p^3-p_0^3)
 +c\Bigl(\cos p-1+\frac{p^2}2\Bigr)-s\Bigl(\sin p-p+\frac{p^3}6\Bigr)\\
 &-\tau\Bigl[C\Bigl(\cos(hw)-1+\frac{h^2w^2}2\Bigr)-iS\Bigl(\sin(hw)-hw+\frac{h^3w^3}6\Bigr)\Bigr].
\end{aligned}
\end{equation}
Multiplying out $Q$ gives \eqref{row:Q}, and $4d_ud_v+e^2=\frac94(1-AcC)$ is an identity in $c$ and $AC$. The cubic part $C_3$ is odd under $(u,v)\mapsto(-u,-v)$.

The numbers $d_u$, $d_v$ and $1-AcC$ are positive. For $d_u$ this follows from $c\ge-1$. For the other two we use that $\cosh(hs)$ is a convex function of $s^2$ and that $\cosh h<1.3143$, so $C\le1+0.3143\,s^2$, while $c\le1-\frac12s^2$. Since $A<0.8778$, this gives $c+AC\le1+A<2$, hence $d_v>0$; and if $c>0$, then $cC\le1$ and $AcC\le A<1$, while for $c\le0$ there is nothing to show.
Since $1-AcC$ is the derivative of the right side of \eqref{row:x0}, this also shows that $x_0$ is determined by $\varphi$. With $d_ud_v>0$ the integral in \eqref{row:main} converges, and its value is
\[
 \frac32K\cdot\frac{\pi}{K\sqrt{d_ud_v+e^2/4}}=\frac{3\pi}{\sqrt{4d_ud_v+e^2}}=\frac{2\pi}{\sqrt{1-AcC}} .
\]

\begin{lemma}[The remainder on the near box]\label{row:remainder}
Let $r^2=\frac4{25}+\frac14$ and put
\[
 \delta_4=\frac{1/24}{1-r^2/30},\quad\delta_5=\frac{1/120}{1-r^2/42},\quad
 \Theta=\frac{29}{100}h^2,\quad\delta_4'=\frac{Ah^2C/24}{1-\Theta/30},\quad\delta_5'=\frac{Ah^3S/120}{1-\Theta/42},
\]
$a_4=|c|\delta_4+s\,\delta_5r$ and $b_4=\delta_4'+\delta_5'r$. Then on $\mathcal B$
\begin{equation}\label{row:E4}
 |E|\le E_4(u,v):=e_{40}u^4+e_{22}u^2v^2+e_{13}|u||v|^3+e_{04}v^4,
\end{equation}
\begin{equation}\label{row:ecoef}
 e_{40}=a_4+\frac{b_4}{16},\quad e_{22}=2a_4+\frac{b_4}2,\quad
 e_{13}=\frac{|c+\frac12|}6+\frac{sr}{12},\quad e_{04}=\frac{1-c}6+\frac{|c|}{288}+\frac{sr}{12}+a_4+b_4,
\end{equation}
and, with $X=\frac s6$ and $Z=\frac{AhS}6$,
\begin{equation}\label{row:C3}
 |C_3|^2\le(X^2+XZ)(u^2+v^2)^3+(Z^2+XZ)\Bigl(v^2+\frac{u^2}4\Bigr)^3 .
\end{equation}
\steps{}
\end{lemma}

\begin{proof}
On $\mathcal B$ we have $|s-\frac u2|\le\frac65<\frac{13}{10}$, so the expansion applies. Put $\rho^2=u^2+v^2\le r^2$. Then $|p|$, $|p_0|$ and $|w|$ are at most $\rho$, $|w|^2=v^2+\frac{u^2}4\le\frac14+\frac1{25}=\frac{29}{100}$, and $|p-p_0|=|v-\operatorname{asinh}v|\le\frac{|v|^3}6$. We go through the terms of \eqref{row:E}.

For the first one we write $\frac c2(p+p_0)+iw=(cp_0+iw)+\frac c2(p-p_0)$ and $cp_0+iw=(c+\frac12)u+i(1-c)v$. So it is at most
\[
 \frac{|v|^3}6\Bigl(\bigl|c+\tfrac12\bigr||u|+(1-c)|v|\Bigr)+\frac{|c|}{72}v^6,\qquad\text{and}\qquad\frac{|c|}{72}v^6\le\frac{|c|}{288}v^4 .
\]
The second term is at most $\frac s6|p-p_0|\cdot3\rho^2\le\frac s{12}|v|^3\rho^2\le\frac{sr}{12}|v|^3(|u|+|v|)$. For the next two we use the power series with positive terms: $|\cos p-1+\frac{p^2}2|\le\delta_4|p|^4$ and $|\sin p-p+\frac{p^3}6|\le\delta_5|p|^5$, because consecutive terms have quotients at most $r^2/30$ and $r^2/42$. Together they contribute at most $a_4\rho^4$. In the same way, since $|hw|^2\le\Theta$ and $\tau h^2=A$, the last bracket contributes at most $\delta_4'|w|^4+\delta_5'|w|^5\le b_4|w|^4$. Expanding $\rho^4=(u^2+v^2)^2$ and $|w|^4=(v^2+\frac{u^2}4)^2$ and collecting the coefficients gives \eqref{row:E4} and \eqref{row:ecoef}.

Finally $|C_3|\le X\rho^3+Z|w|^3$, and $2XZ\rho^3|w|^3\le XZ(\rho^6+|w|^6)$ gives \eqref{row:C3}.
\steps{}
\end{proof}

\subsection{The four inequalities in a form that can be checked}\label{row:app-checks}

The inequalities (2) and (3) of Proposition~\ref{row:four} have room to spare: their left sides are bounded away from $0$, and one evaluates \eqref{row:R} on small boxes. The near inequality has no room at the origin, where both sides vanish to second order. We first remove the factors $u^2$ and $v^2$.

\paragraph{The near inequality.} On $\mathcal B$ insert $\varsigma=s-\frac u2$ in \eqref{row:R} and write $\mu=\mu(x_0)$. For $v=0$, by the addition theorems and $D=\tau hS$,
\[
 \mathcal R\bigl(x_0;u,0,s-\tfrac u2\bigr)=-u^2\bigl(X_1(u)+\mu d_u\bigr),
\]
\[
 X_1(u)=\frac{c(1-\cos u)-s(u-\sin u)}{u^2}+\frac12+\frac{\tau}{u^2}\Bigl[C\bigl(\cosh\tfrac{hu}2-1\bigr)-S\bigl(\sinh\tfrac{hu}2-\tfrac{hu}2\bigr)\Bigr]-\mu d_u .
\]
The part that depends on $v$ is $v^2\bigl(Y_0(v)+u\,Y_1(u,v)\bigr)$ with
\begin{align*}
 Y_0(v)&=\frac c{1+\sqrt{1+v^2}}-\frac{\operatorname{asinh}v}v+AC\,\frac{1-\cos hv}{(hv)^2},\\
 u\,Y_1(u,v)&=\frac{\cos(x_0+u)-c}{1+\sqrt{1+v^2}}+A\Bigl(\cosh\bigl(h(s-\tfrac u2)\bigr)-C\Bigr)\frac{1-\cos hv}{(hv)^2}.
\end{align*}
All quotients extend analytically to $u=0$ and $v=0$. Hence
\[
 \operatorname{Re}H+\mu\bigl(d_uu^2+d_vv^2\bigr)=-X_1u^2+v^2\bigl(Y_0+\mu d_v\bigr)+uv^2Y_1 .
\]
If $X_1>0$, then $-X_1u^2+uv^2Y_1\le v^4Y_1^2/(4X_1)$. So \eqref{row:near} follows from
\begin{equation}\label{row:nearcheck}
 X_1(u)>0\qquad\text{and}\qquad Y_0(v)+\mu\,d_v+\frac{v^2\,Y_1(u,v)^2}{4\,X_1(u)}<0\qquad\text{on }\mathcal B,
\end{equation}
and these are strict inequalities without a degenerate point.

\paragraph{The step function.} Let $\pi_+=3.1415927>\pi$. On the interval $\frac{i\pi_+}{128}\le x_0\le\frac{(i+1)\pi_+}{128}$, $0\le i\le127$, the value of $\mu$ is the $i$-th number of Table~\ref{row:tab-mu}. At a common end point of two intervals either value may be taken. How these numbers were found plays no part in the proof.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{r@{\quad}cccccccc@{\qquad}r@{\quad}cccccccc}
\toprule
0: & 0.83 & 0.82 & 0.80 & 0.79 & 0.78 & 0.76 & 0.75 & 0.74 & 64: & 0.59 & 0.60 & 0.60 & 0.60 & 0.60 & 0.60 & 0.60 & 0.61\\
8: & 0.73 & 0.72 & 0.70 & 0.69 & 0.68 & 0.67 & 0.66 & 0.66 & 72: & 0.61 & 0.61 & 0.61 & 0.61 & 0.62 & 0.62 & 0.62 & 0.62\\
16: & 0.65 & 0.64 & 0.63 & 0.63 & 0.62 & 0.61 & 0.61 & 0.60 & 80: & 0.62 & 0.63 & 0.63 & 0.63 & 0.63 & 0.64 & 0.64 & 0.64\\
24: & 0.60 & 0.60 & 0.59 & 0.59 & 0.59 & 0.58 & 0.58 & 0.58 & 88: & 0.64 & 0.65 & 0.65 & 0.65 & 0.65 & 0.66 & 0.66 & 0.66\\
32: & 0.58 & 0.57 & 0.57 & 0.57 & 0.57 & 0.57 & 0.57 & 0.57 & 96: & 0.67 & 0.67 & 0.68 & 0.68 & 0.69 & 0.69 & 0.70 & 0.70\\
40: & 0.57 & 0.57 & 0.57 & 0.57 & 0.57 & 0.57 & 0.57 & 0.57 & 104: & 0.71 & 0.71 & 0.72 & 0.73 & 0.74 & 0.75 & 0.76 & 0.77\\
48: & 0.57 & 0.57 & 0.57 & 0.57 & 0.58 & 0.58 & 0.58 & 0.58 & 112: & 0.78 & 0.79 & 0.80 & 0.81 & 0.81 & 0.82 & 0.82 & 0.83\\
56: & 0.58 & 0.58 & 0.58 & 0.59 & 0.59 & 0.59 & 0.59 & 0.59 & 120: & 0.83 & 0.83 & 0.84 & 0.84 & 0.85 & 0.85 & 0.86 & 0.86\\
\bottomrule
\end{tabular}
\caption{The step function $\mu$ of the near inequality. The entry $i$ at the beginning of a group is the index of the first of the eight intervals of the group.}
\label{row:tab-mu}
\end{table}

\paragraph{What is certified.} The following strict inequalities are verified in ball arithmetic (library python-flint \cite{PythonFlint}, an interface to FLINT \cite{Flint}, whose ball arithmetic is Arb \cite{Arb}), with a working precision of $64$ bits, by adaptive bisection of the domain of the real variables; on every box of the final subdivision the ball that encloses the left side has the required sign. In all of them $\lambda$ and $\beta$ are balls that contain the whole intervals \eqref{row:balls}, $h$, $\tau$, $A$ are computed from them, $v_L$ is the ball $[\frac12,\frac12+\frac1{12000}]/\lambda$, and $x_0$ runs over $[0,\pi_+]$.
\begin{enumerate}
\item[(1)] The two inequalities \eqref{row:nearcheck}, with $x_0$ in each of the $128$ intervals of Table~\ref{row:tab-mu}, $|u|\le\frac25$ and $0\le v\le\frac12$.
\item[(2)] The two inequalities \eqref{row:far}, with $v\ge0$. The function \eqref{row:R} with $\varsigma=\psi(u)$ is evaluated directly or in mean-value form with its explicit gradient.
\item[(3)] The two inequalities \eqref{row:end}, in the variables $x_0$, $\varsigma\in[0,\frac{13}{10}]$ and the position in the window of length $2\pi$; and \eqref{row:tail}, in the variable $x_0$ alone.
\item[(4)] The inequality \eqref{row:total}, on $16$ equal parts of each of the $128$ intervals, with the seven terms \eqref{row:err} at $K=K_{\min}$. The largest value of $\mathrm{Err}/\mathrm{Main}$ found is below $0.441$.
\end{enumerate}
Since \eqref{row:R} is even in $v$, the restriction to $v\ge0$ loses nothing. This shows Proposition~\ref{row:four}. The same program with $60$ in place of $65$ in \eqref{row:choice} does not certify the inequalities, and its value in (4) is then larger than $1$.
\steps{}

The four inequalities were also certified by a second ball-arithmetic program, written separately and with its own step function, and by a third one that uses floating-point intervals with outward rounding; the supplement contains the first two.
\steps{}

\subsection{Adding up}\label{row:app-sum}

This section contains the proof of Proposition~\ref{row:large}. We multiply \eqref{row:id2} by $e^{-E_0}$ and compare the right side with $\mathrm{Main}(x_0)$. The surface is divided into the near box, the ring around it, the outer region $|u|\le8$, and the far region $|u|>8$; to these come the end terms and the tail. For $i,j\ge0$ let
\begin{equation}\label{row:M}
 M_{ij}:=K\int_{\R^2}|u|^i|v|^je^{-K\mu(d_uu^2+d_vv^2)}\,du\,dv
 =K\,\frac{\Gamma(\frac{i+1}2)}{(K\mu d_u)^{(i+1)/2}}\,\frac{\Gamma(\frac{j+1}2)}{(K\mu d_v)^{(j+1)/2}} .
\end{equation}
Write $e_{ij}$ for the coefficients \eqref{row:ecoef}, and $g_{60},g_{42},g_{24},g_{06}$ for the coefficients of $u^6$, $u^4v^2$, $u^2v^4$, $v^6$ in the polynomial on the right side of \eqref{row:C3}. Put
\begin{equation}\label{row:Omega}
 \Omega=2+\tau C+\tau\cosh\bigl(\tfrac{13}{10}h\bigr)+2.3\,D .
\end{equation}
The error is $\mathrm{Err}(x_0)=\mathrm{Err}_1+\dots+\mathrm{Err}_7$ with
\begin{equation}\label{row:err}
\begin{aligned}
 \mathrm{Err}_1&=\frac32\Bigl[K\sum_{(i,j)}e_{ij}M_{ij}+K^2\Bigl(\frac34\sum_{(i,j)}g_{ij}M_{ij}+\frac32\sum_{(i,j),(k,l)}e_{ij}e_{kl}M_{i+k,\,j+l}\Bigr)\Bigr]+\frac14M_{02},\\
 \mathrm{Err}_2&=\frac{3\pi}{2\sqrt{d_ud_v}}\Bigl(e^{-4Kd_u/25}+e^{-Kd_v/4}\Bigr),\\
 \mathrm{Err}_3&=1.32\,K\,e^{-0.013K},\qquad
 \mathrm{Err}_4=48\,v_L\,K\,e^{-0.019K},\qquad
 \mathrm{Err}_5=\frac{60}{13}\,v_L\,e^{-K(10.4-\Omega)},\\
 \mathrm{Err}_6&=10.4\,\pi\,K\,e^{-0.4K},\qquad
 \mathrm{Err}_7=4\pi\,e^{-0.4K}.
\end{aligned}
\end{equation}

\begin{proof}[Proof of Proposition~\ref{row:large}]
We show first that, for every $K\ge K_{\min}$, the right side of \eqref{row:id2} times $e^{-E_0}$ differs from $\mathrm{Main}(x_0)$ by at most $\mathrm{Err}(x_0)$, evaluated at this $K$.

\emph{Near box.} On $\mathcal B$ we compare $e^{KH}\mathcal J$ with $\frac32e^{KQ}(1+KC_3)$. We have $0\le\frac32-\mathcal J=\frac12(1-(1+v^2)^{-1/2})\le\frac{v^2}4$. For complex $z$, $|e^z-1-z|\le\frac{|z|^2}2\max(1,e^{\operatorname{Re}z})$; with $z=K(H-Q)=K(C_3+E)$ this gives
\[
 \bigl|e^{KH}\mathcal J-\tfrac32e^{KQ}(1+KC_3)\bigr|
 \le\frac{v^2}4e^{K\operatorname{Re}H}+\frac32e^{K\max(\operatorname{Re}H,\operatorname{Re}Q)}\Bigl[KE_4+\frac{K^2}2\bigl(|C_3|+E_4\bigr)^2\Bigr].
\]
By \eqref{row:near}, and since $\operatorname{Re}Q=-d_uu^2-d_vv^2$ with $d_u,d_v>0$ and $\mu\le1$, both exponents are at most $-K\mu(d_uu^2+d_vv^2)$. We use $\frac12(|C_3|+E_4)^2\le\frac34|C_3|^2+\frac32E_4^2$, insert \eqref{row:E4} and \eqref{row:C3}, extend the integration to $\R^2$, and use \eqref{row:M}. After multiplication by the factor $K$ in \eqref{row:I} this is $\mathrm{Err}_1$. The term $KC_3e^{KQ}$ integrates to $0$ over $\mathcal B$, since $\mathcal B$ and $Q$ are symmetric under $(u,v)\mapsto(-u,-v)$ and $C_3$ is odd.

\emph{Completing the Gaussian.} We replace $\frac32K\int_{\mathcal B}e^{KQ}$ by the integral over $\R^2$, which is $\mathrm{Main}(x_0)$ by \eqref{row:main}. The error is at most $\frac32K$ times the integral of $e^{K\operatorname{Re}Q}$ over $\{|u|>\frac25\}\cup\{|v|>\frac12\}$. Since $\int_{|y|>y_0}e^{-\kappa y^2}dy\le\sqrt{\pi/\kappa}\,e^{-\kappa y_0^2}$, this is at most $\mathrm{Err}_2$.

\emph{Ring and outer region.} Here $\mathcal J\le\frac32$. The ring in \eqref{row:far} has the area $\frac65\cdot\frac75-\frac45=0.88$, and the outer region has an area of at most $32v_L$. By \eqref{row:far} the contributions are at most $\frac32K\cdot0.88\,e^{-0.013K}=\mathrm{Err}_3$ and $\frac32K\cdot32v_L\,e^{-0.019K}=\mathrm{Err}_4$.

\emph{Far region.} For $|u|>8$ we have $\psi(u)=-\frac{13}{10}\operatorname{sgn}u$ and $\mathcal J=1$. The function $\sqrt{1+v^2}-v\operatorname{asinh}v$ has the derivative $-\operatorname{asinh}v$, so it is at most $1$. With $|\psi(u)-s|\le2.3$ we get from \eqref{row:R} that $\operatorname{Re}H\le\Omega-\frac{13}{10}|u|$. Hence the contribution is at most
\[
 K\cdot2v_L\cdot2\int_8^\infty e^{K(\Omega-\frac{13}{10}u)}\,du=\frac{40}{13}\,v_L\,e^{-K(10.4-\Omega)}\le\mathrm{Err}_5 .
\]

\emph{End terms.} On the lines $\operatorname{Re}\nu=\pm L$ the denominators in \eqref{row:half} are at least $1$, so $|J_\pm|$ is at most the integral of $|F|$ over one window of length $2\pi$. For $y=K\varsigma>0$ this window is $x_0+u$ with $2(s-\varsigma)-2\pi\le u\le2(s-\varsigma)$, because $\xi(y)=x_0+2(s-\varsigma)$; for $y=-K\varsigma<0$ it is $2(s+\varsigma)\le u\le2(s+\varsigma)+2\pi$. By \eqref{row:modulus}, the evenness in $v$ and \eqref{row:end}, $|F|e^{-E_0}\le e^{-0.4K}$ there. There are four such integrals, each over a $y$-interval of length $\frac{13}{10}K$; together they are at most $4\cdot\frac{13}{10}K\cdot2\pi e^{-0.4K}=\mathrm{Err}_6$.

\emph{Tail.} The series $e^{K\cosh\eta_L}=\sum_mI_m(K)e^{m\eta_L}$ has positive terms, so $I_m(K)\le e^{K\cosh\eta_L-m\eta_L}$. Moreover
\[
 \sum_{m\ge M+1}e^{-m\eta_L}=\frac{e^{-L\eta_L}}{2\sinh(\eta_L/2)}\le e^{-L\eta_L},
\]
because $\sinh\eta_L=v_L>4.06$ implies $2\sinh(\eta_L/2)>1$. With $e^{-b\cos(2\pi m/q)}\le e^b=e^{\tau K}$ the tail in \eqref{row:id2}, times $e^{-E_0}$, is at most
\[
 4\pi\exp\Bigl(K\bigl[\sqrt{1+v_L^2}-v_L\operatorname{asinh}v_L+\tau-c+\tau C-sD\bigr]\Bigr)\le4\pi e^{-0.4K}=\mathrm{Err}_7
\]
by \eqref{row:tail}.

\emph{Passage to all $K\ge K_{\min}$.} Fix $x_0$, $\lambda$, $\beta$ and $v_L$, and let $K$ vary. By \eqref{row:M}, $M_{ij}$ is a constant times $K^{-(i+j)/2}$. So the terms of $\mathrm{Err}_1$ are constants $\ge0$ times $K^{-1}$ (from $KM_{ij}$ with $i+j=4$, from $K^2M_{ij}$ with $i+j=6$, and from $M_{02}$) and times $K^{-2}$ (from $K^2M_{i+k,j+l}$, of degree $8$). $\mathrm{Err}_2$ and $\mathrm{Err}_7$ are decreasing exponentials. The function $Ke^{-\kappa K}$ decreases for $K\ge1/\kappa$; for $\kappa=0.013$, $0.019$ and $0.4$ this covers all $K\ge K_{\min}$, and so $\mathrm{Err}_3$, $\mathrm{Err}_4$ and $\mathrm{Err}_6$ decrease.
Finally $\mathrm{Err}_5$ decreases because $\Omega<10.4$: on \eqref{row:balls} we have $\tau<1.4695$ and $h<0.7734$, and with $0\le s\le1$ this gives $\Omega<8.44$. As $\mathrm{Main}(x_0)$ does not depend on $K$, the inequality \eqref{row:total} at $K_{\min}$ gives $\mathrm{Err}(x_0)\le0.441\,\mathrm{Main}(x_0)$ for every $K\ge K_{\min}$, in particular for the $K$ of every $q\ge6000$, by \eqref{row:Kmin}.

Therefore $2\pi\mathcal G(\varphi)e^{-E_0}\ge(1-0.441)\,\mathrm{Main}(x_0)>0$. Every $\varphi\in[0,\pi]$ is of the form \eqref{row:x0}, so \eqref{row:Gpos} holds, and $c_n=q\,\mathcal G(2\pi n/q)>0$ for $0\le n\le q/2$ and hence for all $n$.
\steps{}
\end{proof}

\subsection{The computations for \texorpdfstring{$q\le5999$}{q at most 5999}, and the table}\label{row:app-finite}

\paragraph{The values $63\le q\le5999$.} For each of these $5937$ values of $q$, with $N$, $b$, $K_1$ as in \eqref{row:choice}, the numbers $W_{K_1,0}(d)$ are computed as balls, their discrete Fourier transform is multiplied by $e^{-b\cos(2\pi k/q)}$, and a second discrete Fourier transform gives balls that contain the numbers $c_n$. The working precision is $\lfloor 13q/10\rfloor+200$ bits. For every $q$ and every $n$ with $0\le n\le q/2$ the ball is certified to be non-negative. The second-difference condition needs no computation here, by Lemma~\ref{lem:secdiff}(b). A second program, which shares no code with the first one, found all these $c_n$ to be positive for all $5937$ values of $q$. A third program replays the whole range with the stricter test that the lower endpoint of every ball is positive, a ball that contains zero counting as a failure; it reports no failure at this precision.
\steps{}

\paragraph{The values $12\le q\le62$.} Table~\ref{row:tab-rows} gives $N$, $b$ and $K_1$, and Table~\ref{row:tab-harm} the harmonics; harmonics that are not listed are $0$. All entries are exact decimals and must not be rounded: for some rows the condition fails when a harmonic is changed by one unit of its last digit. For each row all $c_n$ are certified to be non-negative, and \eqref{row:slope} is certified by evaluating $I_1(b)/I_0(b)$ as a ball, both with a working precision of $600$ bits. The couplings $K_1$ are close to the largest possible ones for the given harmonics: in every row some $c_n$ is certified to be negative when $K_1$ is raised by $10^{-5}$ (for $q=12$, by $5\cdot10^{-4}$) and $b$ and $a$ are kept.
\steps{}

{\small
\begin{longtable}{rrrrrr}
\caption{The rows for $12\le q\le62$. The first four columns are data; $NK_1$ is exact, and $q^2/(NK_1)$ is rounded up.}\label{row:tab-rows}\\
\toprule
$q$ & $N$ & $b$ & $K_1$ & $NK_1$ & $q^2/(NK_1)$\\
\midrule
\endfirsthead
\toprule
$q$ & $N$ & $b$ & $K_1$ & $NK_1$ & $q^2/(NK_1)$\\
\midrule
\endhead
\bottomrule
\endfoot
12 & 2 & 3.496035 & 1.2101 & 2.4202 & 59.4993\\
13 & 2 & 3.496035 & 1.4368 & 2.8736 & 58.8113\\
14 & 2 & 3.496035 & 1.6725 & 3.3450 & 58.5950\\
15 & 2 & 3.496035 & 1.9209 & 3.8418 & 58.5663\\
16 & 2 & 3.496035 & 2.1833 & 4.3666 & 58.6269\\
17 & 2 & 3.496035 & 2.4580 & 4.9160 & 58.7877\\
18 & 2 & 3.496035 & 2.7479 & 5.4958 & 58.9542\\
19 & 3 & 4.895367 & 2.0449 & 6.1347 & 58.8456\\
20 & 3 & 4.895367 & 2.2811 & 6.8433 & 58.4514\\
21 & 3 & 4.895367 & 2.5276 & 7.5828 & 58.1580\\
22 & 3 & 4.895367 & 2.7837 & 8.3511 & 57.9565\\
23 & 3 & 4.895367 & 3.0497 & 9.1491 & 57.8199\\
24 & 3 & 4.895367 & 3.3259 & 9.9777 & 57.7288\\
25 & 3 & 4.895367 & 3.6084 & 10.8252 & 57.7357\\
26 & 3 & 4.895367 & 3.8943 & 11.6829 & 57.8624\\
27 & 3 & 4.895367 & 4.1875 & 12.5625 & 58.0299\\
28 & 4 & 6.315882 & 3.3742 & 13.4968 & 58.0879\\
29 & 4 & 6.315882 & 3.6339 & 14.5356 & 57.8580\\
30 & 4 & 6.315882 & 3.9013 & 15.6052 & 57.6731\\
31 & 4 & 6.315882 & 4.1730 & 16.6920 & 57.5725\\
32 & 4 & 6.315882 & 4.4479 & 17.7916 & 57.5553\\
33 & 4 & 6.315882 & 4.7300 & 18.9200 & 57.5582\\
34 & 4 & 6.315882 & 5.0191 & 20.0764 & 57.5801\\
35 & 4 & 6.315882 & 5.3151 & 21.2604 & 57.6189\\
36 & 4 & 6.315882 & 5.6161 & 22.4644 & 57.6913\\
37 & 5 & 7.747385 & 4.7457 & 23.7285 & 57.6944\\
38 & 5 & 7.747385 & 5.0119 & 25.0595 & 57.6229\\
39 & 5 & 7.747385 & 5.2838 & 26.4190 & 57.5723\\
40 & 5 & 7.747385 & 5.5618 & 27.8090 & 57.5354\\
41 & 5 & 7.747385 & 5.8459 & 29.2295 & 57.5104\\
42 & 5 & 7.747385 & 6.1353 & 30.6765 & 57.5034\\
43 & 5 & 7.747385 & 6.4299 & 32.1495 & 57.5126\\
44 & 5 & 7.747385 & 6.7303 & 33.6515 & 57.5309\\
45 & 5 & 7.747385 & 7.0359 & 35.1795 & 57.5620\\
46 & 5 & 7.747385 & 7.3478 & 36.7390 & 57.5955\\
47 & 6 & 9.183469 & 6.3953 & 38.3718 & 57.5684\\
48 & 6 & 9.183469 & 6.6753 & 40.0518 & 57.5256\\
49 & 6 & 9.183469 & 6.9587 & 41.7522 & 57.5060\\
50 & 6 & 9.183469 & 7.2480 & 43.4880 & 57.4872\\
51 & 6 & 9.183469 & 7.5424 & 45.2544 & 57.4751\\
52 & 6 & 9.183469 & 7.8405 & 47.0430 & 57.4794\\
53 & 6 & 9.183469 & 8.1407 & 48.8442 & 57.5094\\
54 & 6 & 9.183469 & 8.4490 & 50.6940 & 57.5217\\
55 & 6 & 9.183469 & 8.7653 & 52.5918 & 57.5185\\
56 & 7 & 10.621759 & 7.7866 & 54.5062 & 57.5348\\
57 & 7 & 10.621759 & 8.0693 & 56.4851 & 57.5196\\
58 & 7 & 10.621759 & 8.3533 & 58.4731 & 57.5308\\
59 & 8 & 12.061291 & 7.5218 & 60.1744 & 57.8486\\
60 & 8 & 12.061291 & 7.7909 & 62.3272 & 57.7597\\
61 & 7 & 10.621759 & 9.2502 & 64.7514 & 57.4660\\
62 & 7 & 10.621759 & 9.5556 & 66.8892 & 57.4682\\
\end{longtable}
}

{\footnotesize
\begin{longtable}{r>{\raggedright\arraybackslash}p{14.4cm}}
\caption{The harmonics of the rows of Table~\ref{row:tab-rows}. An entry $j\colon x\,\mathrm{e}{-}n$ means $a_j=x\cdot10^{-n}$, exactly.}\label{row:tab-harm}\\
\toprule
$q$ & harmonics $a_j$\\
\midrule
\endfirsthead
\toprule
$q$ & harmonics $a_j$\\
\midrule
\endhead
\bottomrule
\endfoot
12 & 4:~1.92947424539e$-6$; 5:~9.16332818642e$-4$; 6:~3.22562948056e$-4$\\
13 & 5:~1.06591929668e$-3$; 6:~5.21677300547e$-4$\\
14 & 4:~5.92296103473e$-5$; 5:~1.26052006380e$-3$; 6:~7.48662658170e$-4$; 7:~2.48143267543e$-5$\\
15 & 5:~1.75918254802e$-3$; 6:~6.67896545349e$-4$; 7:~2.47492407022e$-4$\\
16 & 4:~9.49178093417e$-5$; 5:~2.06369525735e$-3$; 6:~9.60971020902e$-4$; 8:~2.85174933375e$-4$\\
17 & 5:~2.80500186920e$-3$; 6:~9.52069470507e$-4$; 7:~6.38026659132e$-5$; 8:~4.01843108852e$-4$\\
18 & 5:~3.02234194659e$-3$; 6:~1.51971326388e$-3$; 8:~2.11471852517e$-4$; 9:~2.72949566735e$-4$\\
19 & 5:~2.66539419302e$-5$; 6:~2.53449923133e$-4$; 7:~5.84623196716e$-5$; 9:~3.17467786286e$-5$\\
20 & 6:~3.82038348982e$-4$; 7:~5.03146938658e$-5$; 9:~3.19618019988e$-5$; 10:~1.03437027041e$-5$\\
21 & 6:~5.00482732715e$-4$; 7:~5.97889142312e$-5$; 9:~2.92575172592e$-5$; 10:~2.18704549103e$-5$\\
22 & 6:~6.85323908822e$-4$; 7:~1.79189811910e$-5$; 8:~3.61962915919e$-5$; 9:~6.92987975055e$-6$; 10:~4.13647710730e$-5$\\
23 & 6:~8.78142774752e$-4$; 7:~3.80355688657e$-5$; 9:~3.95975446199e$-5$; 10:~2.59802909929e$-5$; 11:~1.47131740321e$-5$\\
24 & 6:~1.11890143948e$-3$; 7:~5.81698650663e$-6$; 8:~4.28672971327e$-5$; 10:~6.01115091804e$-5$; 12:~1.18708836276e$-5$\\
25 & 6:~1.45358002201e$-3$; 9:~2.32920407334e$-5$; 10:~6.55077863974e$-5$; 12:~1.85335098219e$-5$\\
26 & 5:~5.65029064313e$-4$; 6:~1.49028229818e$-3$; 8:~3.68488661806e$-5$; 9:~2.35080089864e$-6$; 10:~7.85693795794e$-5$; 11:~7.00481213475e$-6$; 12:~6.33010590142e$-6$; 13:~1.49236625136e$-5$\\
27 & 4:~2.19618415417e$-4$; 5:~9.38171039472e$-4$; 6:~1.69564780285e$-3$; 9:~3.66804217027e$-5$; 10:~8.19280537190e$-5$; 12:~1.76861026720e$-5$; 13:~1.66253147567e$-5$\\
28 & 6:~1.31280392170e$-4$; 7:~1.23867864702e$-4$; 9:~1.57554253548e$-6$; 11:~6.01211559461e$-6$; 13:~6.84052686662e$-7$; 14:~8.24252848480e$-7$\\
29 & 6:~1.73695670659e$-4$; 7:~1.56214032594e$-4$; 11:~7.47876043358e$-6$; 13:~6.86712207785e$-7$; 14:~1.20899192216e$-6$\\
30 & 6:~2.28338632586e$-4$; 7:~1.88916973184e$-4$; 11:~8.17504211061e$-6$; 12:~8.75918907408e$-7$; 14:~1.97433188736e$-6$\\
31 & 6:~3.62561405528e$-4$; 7:~1.94821965976e$-4$; 11:~1.09706057731e$-5$; 13:~1.04912984935e$-7$; 14:~2.16222838425e$-6$; 15:~4.22114929543e$-7$\\
32 & 6:~6.11237838429e$-4$; 7:~1.61263079905e$-4$; 10:~4.16602006693e$-6$; 11:~1.09503964072e$-5$; 13:~2.94068328532e$-7$; 14:~2.23551101633e$-6$; 15:~4.81027663365e$-7$; 16:~4.22709405912e$-7$\\
33 & 6:~9.29447811900e$-4$; 7:~1.03253313847e$-4$; 10:~9.85532702796e$-6$; 11:~1.11549904135e$-5$; 14:~2.98498359751e$-6$; 16:~1.05466620619e$-6$\\
34 & 6:~1.27231406934e$-3$; 7:~4.95278249101e$-5$; 10:~1.60540854020e$-5$; 11:~1.10703145887e$-5$; 14:~3.45887047588e$-6$; 16:~8.93858622935e$-7$; 17:~5.04882993779e$-7$\\
35 & 6:~1.65207838365e$-3$; 10:~1.82141482567e$-5$; 11:~1.40974784700e$-5$; 14:~3.37772877888e$-6$; 15:~3.07235491963e$-7$; 16:~9.81086137588e$-7$; 17:~7.92110991131e$-7$\\
36 & 3:~2.13831671918e$-4$; 5:~1.75391346508e$-4$; 6:~1.88670925634e$-3$; 10:~2.14017150228e$-5$; 11:~1.65699980088e$-5$; 14:~3.16027104831e$-6$; 15:~1.39228658960e$-6$; 17:~1.59025881402e$-6$; 18:~4.58119551745e$-8$\\
37 & 5:~5.23265765774e$-5$; 7:~1.92378080891e$-4$; 11:~7.08089535246e$-7$; 12:~1.51312612952e$-6$; 15:~1.38761266184e$-7$; 16:~1.10692424586e$-7$; 18:~6.38308337499e$-8$\\
38 & 5:~7.99293875526e$-5$; 6:~9.13346506892e$-5$; 7:~2.00124810211e$-4$; 11:~1.17933933405e$-6$; 12:~1.69909849832e$-6$; 15:~1.54742869497e$-7$; 16:~1.27162536163e$-7$; 18:~6.93736344728e$-8$; 19:~1.78414303289e$-8$\\
39 & 6:~3.09052171702e$-4$; 7:~1.76698960694e$-4$; 11:~2.42037306424e$-6$; 12:~1.58874476393e$-6$; 15:~2.26739927449e$-7$; 16:~1.10209294347e$-7$; 18:~8.42738207290e$-8$; 19:~3.37761062966e$-8$\\
40 & 6:~4.73762955922e$-4$; 7:~1.72288247292e$-4$; 11:~3.49730323773e$-6$; 12:~1.64947513382e$-6$; 15:~2.65178750440e$-7$; 16:~1.27251421283e$-7$; 18:~7.62749999266e$-8$; 19:~5.56387116492e$-8$; 20:~1.04461185531e$-8$\\
41 & 6:~6.34125753691e$-4$; 7:~1.81800639528e$-4$; 11:~4.19993696745e$-6$; 12:~1.96351860117e$-6$; 15:~2.77133327031e$-7$; 16:~1.69138405605e$-7$; 18:~7.20191238781e$-8$; 19:~5.67304318809e$-8$; 20:~3.64461346119e$-8$\\
42 & 6:~8.47276843156e$-4$; 7:~1.73353988820e$-4$; 11:~6.13851817345e$-6$; 12:~1.73869521905e$-6$; 14:~4.20573127882e$-8$; 15:~3.52286937746e$-7$; 16:~1.57824066852e$-7$; 18:~1.10034770520e$-7$; 19:~1.17108375519e$-8$; 20:~8.27194550980e$-8$\\
43 & 6:~1.12456393398e$-3$; 7:~1.46962715858e$-4$; 11:~9.17174900652e$-6$; 12:~9.44917854616e$-7$; 14:~3.49343613767e$-7$; 15:~1.62914978210e$-7$; 16:~3.01076170363e$-7$; 18:~4.43861093629e$-8$; 19:~1.10087354561e$-7$; 21:~5.66301134531e$-8$\\
44 & 6:~1.46493866721e$-3$; 7:~1.03848103279e$-4$; 11:~1.30932762095e$-5$; 14:~2.28950837502e$-7$; 15:~6.29483519849e$-7$; 17:~1.47116022519e$-7$; 18:~1.63724101666e$-8$; 19:~1.16022239852e$-7$; 21:~7.34685239358e$-8$; 22:~6.67724639538e$-9$\\
45 & 6:~1.82465883496e$-3$; 7:~5.63849490048e$-5$; 10:~3.80885106817e$-6$; 11:~1.36826544096e$-5$; 12:~4.16153080927e$-7$; 14:~5.85720138934e$-9$; 15:~9.59366261577e$-7$; 18:~2.03261717597e$-7$; 19:~2.04435099381e$-9$; 20:~5.77051713063e$-8$; 21:~5.23060455702e$-8$; 22:~3.33926262944e$-8$\\
46 & 6:~2.23396518320e$-3$; 10:~7.09982042350e$-6$; 11:~1.58904314490e$-5$; 14:~2.13080929834e$-7$; 15:~9.24218027941e$-7$; 16:~9.87086296769e$-8$; 18:~1.81796225766e$-7$; 19:~2.52660058095e$-8$; 20:~8.00733269178e$-8$; 21:~1.17764466567e$-8$; 22:~7.63452825796e$-8$\\
47 & 6:~2.10771315526e$-4$; 7:~2.07774499918e$-4$; 12:~1.46278848402e$-6$; 13:~5.69375359011e$-8$; 16:~5.18954078608e$-8$; 17:~1.44443428797e$-8$; 19:~5.88966065861e$-9$; 20:~6.46899271704e$-9$; 21:~2.23924764114e$-10$; 22:~3.98256274528e$-9$; 23:~1.87439219344e$-9$\\
48 & 3:~1.58377633016e$-4$; 6:~3.01319839235e$-4$; 7:~2.25374315712e$-4$; 9:~4.71593041771e$-8$; 12:~1.89175745300e$-6$; 16:~7.14777291907e$-8$; 17:~3.49142204442e$-9$; 18:~1.16255295123e$-8$; 20:~8.63379050804e$-9$; 21:~1.93064156202e$-9$; 22:~1.53158140134e$-9$; 23:~4.29921856019e$-9$; 24:~5.88409580770e$-11$\\
49 & 6:~5.41282180801e$-4$; 7:~1.86746797810e$-4$; 11:~2.08098940575e$-6$; 12:~1.29299154856e$-6$; 15:~8.60709163650e$-8$; 16:~4.44548259659e$-8$; 18:~2.19235371276e$-8$; 20:~5.24120410133e$-9$; 21:~5.94054715666e$-9$; 23:~4.11599542179e$-9$; 24:~1.68358541199e$-9$\\
50 & 6:~6.89242682971e$-4$; 7:~1.94925689591e$-4$; 10:~2.11123638680e$-6$; 11:~2.29768639815e$-7$; 12:~2.39713433780e$-6$; 16:~1.01736235308e$-7$; 17:~1.69788402065e$-8$; 19:~8.06280522628e$-9$; 20:~9.58351838710e$-9$; 21:~4.15695780632e$-10$; 22:~4.92958461379e$-9$; 23:~7.35215153655e$-10$; 24:~4.27475812177e$-9$\\
51 & 6:~8.92721466669e$-4$; 7:~1.93091831199e$-4$; 11:~2.91730906233e$-6$; 12:~2.02647487045e$-6$; 15:~4.98554013785e$-8$; 16:~8.54518140600e$-8$; 17:~3.09401625509e$-8$; 18:~3.87821447625e$-9$; 19:~2.09522858945e$-10$; 20:~1.68614747289e$-8$; 22:~1.86306741174e$-9$; 23:~5.53807847720e$-9$; 24:~1.24741146377e$-10$; 25:~2.90761166745e$-9$\\
52 & 6:~1.20115179532e$-3$; 7:~1.41270784016e$-4$; 11:~6.51291414843e$-6$; 12:~8.02927186572e$-7$; 14:~8.73729700321e$-8$; 15:~1.40458852507e$-7$; 16:~4.91507268100e$-8$; 17:~3.65055132855e$-8$; 18:~8.72435290824e$-9$; 19:~4.56591756531e$-9$; 20:~1.27395675784e$-8$; 21:~3.95664586627e$-9$; 22:~5.33256044403e$-10$; 23:~6.14848232846e$-9$; 25:~3.65418898069e$-9$; 26:~4.60758499366e$-10$\\
53 & 6:~1.49506437500e$-3$; 7:~1.16199363251e$-4$; 11:~9.05409160237e$-6$; 14:~3.90862975673e$-7$; 16:~9.86464553860e$-8$; 17:~3.55337752432e$-8$; 18:~1.58005807471e$-8$; 19:~9.62570084237e$-10$; 20:~1.74848686951e$-8$; 22:~6.83775940722e$-9$; 23:~1.48641742667e$-10$; 24:~5.19049726738e$-9$; 25:~3.39059314243e$-10$; 26:~2.74378831649e$-9$\\
54 & 6:~1.92033317707e$-3$; 7:~1.85073350757e$-5$; 10:~4.66853259854e$-6$; 11:~9.81619844843e$-6$; 15:~4.47943828428e$-7$; 17:~9.92192332425e$-10$; 18:~4.49891378500e$-8$; 19:~3.30632848604e$-9$; 20:~1.57912508263e$-8$; 21:~2.35851469497e$-10$; 22:~6.75389592496e$-9$; 23:~2.76670600485e$-9$; 24:~2.78291980350e$-9$; 25:~1.56264154268e$-9$; 26:~3.39439045972e$-9$; 27:~2.40613055540e$-10$\\
55 & 6:~2.05420676313e$-3$; 7:~9.55441761132e$-5$; 11:~1.19600546749e$-5$; 12:~9.16766832819e$-7$; 15:~2.57402583732e$-7$; 16:~1.66161405583e$-7$; 17:~8.10496394285e$-9$; 19:~3.35818545991e$-8$; 20:~8.51554563072e$-9$; 21:~1.40108579768e$-9$; 22:~9.48586614477e$-9$; 24:~5.62635917439e$-9$; 25:~1.39625549669e$-10$; 26:~3.62871584662e$-9$; 27:~1.47933228646e$-9$\\
56 & 6:~2.75636345259e$-4$; 7:~2.28613385565e$-4$; 12:~9.85743296703e$-7$; 13:~1.79164198991e$-7$; 17:~2.10715672724e$-8$; 19:~6.41615216741e$-10$; 21:~1.83820164922e$-9$; 23:~6.24983140371e$-13$; 24:~5.25115904252e$-10$; 26:~1.35145479359e$-10$; 27:~1.95746271866e$-10$; 28:~1.11125569416e$-11$\\
57 & 6:~5.08421838896e$-4$; 7:~1.66092445548e$-4$; 8:~1.24254147410e$-5$; 12:~1.52757235193e$-6$; 16:~3.12079909316e$-8$; 17:~7.62855744569e$-9$; 18:~8.85421998083e$-10$; 19:~2.62302364998e$-9$; 21:~1.62532818113e$-9$; 22:~2.27828001907e$-11$; 23:~3.52801714713e$-10$; 24:~1.83348446246e$-10$; 25:~2.77596656604e$-10$; 26:~7.64356676605e$-12$; 27:~2.21745563987e$-10$; 28:~8.23049913756e$-11$\\
58 & 6:~8.51979550373e$-4$; 7:~7.43595052428e$-5$; 9:~9.18045681206e$-6$; 10:~2.02882593134e$-6$; 11:~7.83340261271e$-7$; 12:~1.70189388750e$-7$; 13:~4.60863399955e$-7$; 15:~2.68747577627e$-8$; 16:~4.14669294182e$-9$; 17:~1.82757372129e$-8$; 19:~3.53549867905e$-9$; 20:~9.44412431933e$-10$; 21:~1.71984746955e$-10$; 22:~1.20858461436e$-9$; 24:~2.29626539452e$-10$; 25:~3.27918589001e$-10$; 27:~2.55798622298e$-10$; 28:~1.47602254318e$-12$; 29:~1.13748248105e$-10$\\
59 & 7:~1.16362355082e$-4$; 8:~1.45426367120e$-5$; 13:~1.49793892798e$-7$; 14:~7.37506269830e$-9$; 17:~1.25082940825e$-9$; 18:~1.23671336852e$-9$; 20:~1.80887601127e$-10$; 22:~9.98615299598e$-11$; 24:~3.33521587752e$-11$; 26:~2.11109454210e$-11$; 28:~1.19554280974e$-11$; 29:~5.05598268161e$-12$\\
60 & 7:~1.53176506645e$-4$; 8:~1.12554983581e$-5$; 13:~2.03139348374e$-7$; 14:~1.57683990173e$-9$; 17:~9.17235661742e$-10$; 18:~2.02935030466e$-9$; 20:~1.10452564887e$-10$; 22:~1.46035943376e$-10$; 23:~3.87745105605e$-12$; 24:~1.19685595844e$-11$; 25:~2.79628573364e$-11$; 26:~8.68870413775e$-13$; 27:~1.69302477480e$-11$; 29:~1.35613715038e$-11$\\
61 & 6:~1.24721096901e$-3$; 7:~1.66178319129e$-4$; 10:~8.01556472150e$-7$; 11:~3.38200115031e$-6$; 12:~1.63372378003e$-6$; 16:~9.75205886974e$-8$; 17:~2.61995214292e$-10$; 18:~3.31283738294e$-9$; 20:~6.36600583453e$-9$; 21:~7.50267874580e$-12$; 22:~1.64570148290e$-10$; 23:~1.18669215093e$-9$; 25:~3.04743619245e$-10$; 26:~2.79771650466e$-10$; 27:~4.66227720497e$-12$; 28:~2.69452330113e$-10$; 29:~2.08846004511e$-11$; 30:~1.42945121983e$-10$\\
62 & 6:~1.51125257245e$-3$; 7:~1.29665002854e$-4$; 9:~4.27346864503e$-6$; 10:~6.13633415437e$-7$; 11:~4.27707396737e$-6$; 12:~1.55360219122e$-6$; 15:~7.72241822679e$-8$; 16:~7.59126258780e$-8$; 19:~1.22447269379e$-8$; 20:~1.10807713901e$-10$; 21:~1.84236389983e$-10$; 22:~2.30771191943e$-9$; 24:~4.38595724036e$-10$; 25:~2.41303126963e$-10$; 26:~3.36946708776e$-10$; 28:~2.78491007230e$-10$; 29:~2.68480123405e$-12$; 30:~2.14129013280e$-10$; 31:~3.25471860882e$-12$\\
\end{longtable}
}
\space%
\section{Proofs for the passage from heights to the clock model}\label{br:app}

This appendix contains the proofs of the two approximation lemmas of Section~\ref{br:sec} and of the statement that correlations tend to zero. All limits are taken in a fixed finite graph.

\subsection{References close to the Bessel weight}

The proof has two steps. We lower the parameter $b$ to some $b'<b$. The numbers in the convolution condition for $b'$ are combinations, with positive coefficients, of those for $b$, and this makes
them strictly positive. Then we multiply by a Villain factor and a Poisson factor with a small parameter $\varepsilon$. The condition consists of finitely many strict inequalities, so it survives if
$\varepsilon$ is small.

\begin{proof}[Proof of Lemma~\ref{br:lem:approx}]
For a positive even $2\pi$-periodic function $R$ and $m\in\Z_q$ put
\[
  c_m(R)=\sum_{k\in\Z_q}\frac{\widehat W_{K_1,a}(k)}{R(2\pi k/q)}\cos\frac{2\pi mk}{q} .
\]
The convolution condition for $(q,K_1,a;R)$ says that $c_m(R)\ge0$ for all $m$. We write $c_m(\beta)$ for $c_m(e^{\beta\cos\varphi})$, $\beta>0$. By hypothesis $c_m(b)\ge0$ for all $m$.

\emph{A smaller parameter makes the condition strict.} Let $0<b'<b$ and $\delta=b-b'$. We insert $e^{-b'\cos\varphi}=e^{-b\cos\varphi}e^{\delta\cos\varphi}$ and the absolutely convergent series
$e^{\delta\cos\varphi}=\sum_{j\in\Z}I_j(\delta)\cos j\varphi$ at $\varphi=2\pi k/q$. With
$2\cos\frac{2\pi mk}q\cos\frac{2\pi jk}q=\cos\frac{2\pi(m+j)k}q+\cos\frac{2\pi(m-j)k}q$ and $I_{-j}=I_j$ this gives
\begin{equation}\label{br:eq:cmix}
  c_m(b')=\sum_{j\in\Z}I_j(\delta)\,c_{m-j}(b)\qquad(m\in\Z_q).
\end{equation}
All $I_j(\delta)$ are positive, because $\delta>0$ and every term of the power series of $I_j$ is positive, and no $c_n(b)$ is negative. Moreover not all $c_n(b)$ are $0$, because
\[
  \sum_{n\in\Z_q}c_n(b)=q\,\widehat W_{K_1,a}(0)\,e^{-b}>0 .
\]
As $j$ runs through $\Z$, $m-j$ meets every residue class. So the sum in \eqref{br:eq:cmix} has a positive term, and $c_m(b')>0$ for every $m\in\Z_q$.

\emph{Inserting the two missing factors.} For $n\ge1$ put $b_n=\frac{n}{n+1}\,b$, so that $0<b_n<b$ and $b_n\to b$. For $0<\varepsilon\le\frac18$ consider
$R_{n,\varepsilon}(\varphi)=v_\varepsilon(\varphi)\,e^{b_n\cos\varphi}\,P_\varepsilon(\varphi)$. This is a function of the class \eqref{br:eq:class}, with $\beta=\varepsilon$, $x=b_n$, $p=1$ and $s_1=\varepsilon$. From
the two cosine series,
\[
  \sup_\varphi|v_\varepsilon(\varphi)-1|\le2\sum_{k\ge1}e^{-k^2/(2\varepsilon)},\qquad\sup_\varphi|P_\varepsilon(\varphi)-1|\le2\sum_{k\ge1}\varepsilon^k=\frac{2\varepsilon}{1-\varepsilon} ,
\]
and both bounds tend to $0$ with $\varepsilon$. So for fixed $n$, $R_{n,\varepsilon}\to e^{b_n\cos\varphi}$ uniformly as $\varepsilon\to0$. The limit is bounded below by $e^{-b_n}>0$; hence
$c_m(R_{n,\varepsilon})\to c_m(b_n)>0$ for each of the $q$ values of $m$. We choose $\varepsilon_n\le\min\{\frac18,\frac1n\}$ so small that $c_m(R_{n,\varepsilon_n})>0$ for all $m\in\Z_q$, and put
$R_n=R_{n,\varepsilon_n}$. This is (a).

\emph{The coefficients.} The coefficients of $R_n$ are the convolution on $\Z$ of the three positive even sequences $G_n(k)=e^{-k^2/(2\varepsilon_n)}$, $g_n(k)=\varepsilon_n^{|k|}$ and $I_k(b_n)$. Since
$G_n(0)=g_n(0)=1$, the convolution contains the term $I_k(b_n)$, and all other terms are positive. In particular $r_n(k)>0$ and $r_n(0)\ge I_0(b_n)\ge1$, the last because the power series of $I_0$ has the constant term $1$ and no negative term. The other terms contain $I_i(b_n)\le I_0(b_n)\le I_0(b)$, so
\[
  0\le r_n(k)-I_k(b_n)\le I_0(b)\Bigl(\sum_iG_n(i)\sum_jg_n(j)-1\Bigr)\longrightarrow0\qquad(n\to\infty),
\]
because both sums tend to $1$. Since $I_k(b_n)\to I_k(b)$, this shows (b).

It remains to bound $r_n(k)$. As $r_n$ is positive and even, $2^{|k|}r_n(k)$ is one term of the series $\sum_j2^jr_n(j)$ of positive terms, and this series is the product of the corresponding series for the three factors. For
the Bessel factor it is
\[
  \sum_j2^jI_j(b_n)=\exp\Bigl(\frac{b_n}2\Bigl(2+\frac12\Bigr)\Bigr)\le e^{5b/4} .
\]
For the Poisson factor it is $\frac1{1-2\varepsilon_n}+\frac{\varepsilon_n/2}{1-\varepsilon_n/2}<2$. For the Villain factor we use $1/(2\varepsilon_n)\ge4$ and $k^2\ge k$ for $k\ge1$ and get at most
$1+2\sum_{k\ge1}(2e^{-4})^k<2$. The product is at most $4e^{5b/4}=C$, which is (c).
\end{proof}
\steps{}

\subsection{Convergence of the height laws}

In a finite connected graph a height function that vanishes at $g$ is determined by its increments along a spanning tree. So a bound that decays geometrically in these increments is summable, and it dominates all the
laws at once.

\begin{proof}[Proof of Lemma~\ref{br:lem:limit}]
Let $t$ be a spanning tree of $\Gamma$; it has $|\mathcal V|-1$ edges. For $h:\mathcal V\to\Z$ with $h(g)=0$ let $w_n(h)$ be the weight in the law of $\E_n$ and $w_\infty(h)$ the one in the law of
$\E_\infty$. The bound $r_n(k)\le C2^{-|k|}$ holds also for the limit $r$. We use it on the edges of $t$, and $r_n(k)\le C$, $r(k)\le C$ on the other edges. For $1\le n\le\infty$ this gives
\[
  0<w_n(h)\le S(h):=C^{|\mathcal E|}\prod_{xy\in t}2^{-|h(x)-h(y)|} .
\]
The map that sends $h$ to its increments along the edges of $t$, each with a fixed orientation, is a bijection from $\{h:\mathcal V\to\Z,\ h(g)=0\}$ to $\Z^t$. Since $\sum_{k\in\Z}2^{-|k|}=3$,
\[
  \sum_{h:\,h(g)=0}S(h)=C^{|\mathcal E|}\,3^{|\mathcal V|-1}<\infty .
\]
So the normalising constants $Z_n=\sum_hw_n(h)$, $1\le n\le\infty$, are finite. For $n<\infty$ they are at least the term of $h=0$, which is $r_n(0)^{|\mathcal E|}\ge1$; the same holds for $n=\infty$, because
$r(0)=\lim r_n(0)\ge1$. The weight $w_n(h)$ is a finite product, so $w_n(h)\to w_\infty(h)$ for every $h$. For a bounded function $F$, dominated convergence with the summable functions $S$ and $S\sup|F|$ gives
$Z_n\to Z_\infty$ and $\sum_hF(h)w_n(h)\to\sum_hF(h)w_\infty(h)$. As $Z_\infty\ge1$, the quotients converge.
\end{proof}
\steps{}

\subsection{Correlations tend to zero}

A spin in the middle of a box has a small mean for every boundary condition, because the boundary condition $0$ gives the largest one. 
A second spin outside the box, or any function of the spins outside, is part of the boundary condition. The proof is that of
\cite[Corollary~4.5]{Q11}, with $\overline K$ in the place of $K_{\mathrm{hi}}(q)$.

\begin{proof}[Proof of Corollary~\ref{br:cor:decay}]
Write $\Lambda_r=\{-r,\dots,r\}^2$. The function $\cos(l\theta_0)$ belongs to the class to which Ginibre's inequalities~\cite{Gin70} apply. By \cite[Proposition~E.4(d)]{Q17}, $\rho_r$ is non-increasing in $r$, and its limit is
$m^{(l)}(\overline K)=0$.

Let $0<K\le\overline K$, let $\mu$ be a Gibbs state at $K$, let $x$ be a site, and put $\Lambda=x+\Lambda_r$. For a configuration $\theta'$ let $\langle\,\cdot\,\rangle_\Lambda^{\theta'}$ be the
expectation at the coupling $K$ in $\Lambda$ with the spins off $\Lambda$ fixed to $\theta'$. It has the same couplings as the expectation with boundary condition $0$; a term $K\cos(\theta_u-\theta'_w)$ with $u\in\Lambda$, $w\notin\Lambda$ differs
from the term $K\cos\theta_u$ by a phase only.
Phases cannot raise the mean of a cosine: by \cite[Lemma~E.6]{Q17} (for rotators \cite[Proposition~1]{MMSP78}; see also \cite[Lemma~3.1]{Pfi82}), for every real $\alpha$,
\[
  \langle\cos(l\theta_x-\alpha)\rangle_\Lambda^{\theta'}\le\langle\cos(l\theta_x)\rangle_\Lambda^0\le\rho_r .
\]
The second inequality holds because by translation the middle term is the value for the box $\Lambda_r$ and the site $0$ at the coupling $K$, and this value is non-decreasing in the coupling
\cite[Proposition~E.4(b)]{Q17}. If we take for $\alpha$ the argument of the complex number $\langle e^{il\theta_x}\rangle_\Lambda^{\theta'}$ (any $\alpha$ if this number is $0$), we get
$|\langle e^{il\theta_x}\rangle_\Lambda^{\theta'}|\le\rho_r$ for every $\theta'$. 
If $F$ is a measurable function of the spins off $\Lambda$ with $|F|\le1$, the DLR equation for $\Lambda$ gives
\[
  \bigl|\mu\bigl(e^{il\theta_x}F\bigr)\bigr|=\Bigl|\int\mu(d\theta')\,F(\theta')\,\langle e^{il\theta_x}\rangle_\Lambda^{\theta'}\Bigr|\le\rho_r .
\]
If $|x-y|_\infty>r$, then $y\notin\Lambda$, and $F=e^{-il\theta_y}$ gives the bound for the two-point function.
\end{proof}
\steps{}
\space%
\end{document}